\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Tcon}{T_{\mathrm{con}}}
\newcommand{\Tunc}{T_{\mathrm{unc}}}
\newcommand{\Teq}{T_{\mathrm{eq}}}
\newcommand{\Tc}{T^{\mathrm c}}
\newcommand{\fix}{\mathrm{fix}}
\newcommand{\Gen}{\mathcal{G}}
\newcommand{\Lop}{\mathcal{L}}
\newcommand{\Dir}{\mathcal{E}}
\newcommand{\Coal}{\mathcal{C}}
\newcommand{\hit}{\operatorname{hit}}
\newcommand{\eps}{\varepsilon}
\newcommand{\lc}{\lceil}
\newcommand{\rc}{\rceil}
\newcommand{\lf}{\lfloor}
\newcommand{\rf}{\rfloor}
\newcommand{\one}{\mathbf 1}

\title{Graphs that beat the complete graph:\\
fixation times of the Birth--death Moran process}
\author{Zackary Loevseth\\[2pt]
\small Independent researcher, Los Angeles, CA, USA}
\date{December 2026}

\hypersetup{pdftitle={Graphs that beat the complete graph: fixation times of the Birth-death Moran process},pdfauthor={Zackary Loevseth}}
\begin{document}
\maketitle

\begin{abstract}
In the Birth--death Moran process on a connected graph a mutant of relative
fitness $r$ starts at a uniformly random vertex, and its lineage either takes
over the graph or dies out.  Among all connected undirected graphs on $N$
vertices, is the complete graph $K_N$ the one on which this takes the fewest
steps on average?  Computations for all graphs with eight, nine and ten vertices
suggested so, but recently Wu and Peng found a graph with $160$ vertices that is
faster at $r=1.0001$, and Senge showed that at $r=1$ a graph made of layers of
$1,2,4,8,\dots$ vertices needs only $O(N(\log N)^3)$ steps.  We show that for every
fixed $r\ge1$ and all large $N$ the
answer is no, both for the mean time conditional on fixation and for the mean
absorption time.  At $r=1$ the smallest conditional time has order
$N(\log N)^3/(\log\log N)^2$, against $(N-1)^2$ for $K_N$; this settles the order,
which Senge left open.  For every fixed
$r\ge1$ the smallest absorption time has order $N$, against $N\log N$ for $K_N$.
For every fixed $r>1$ some graph beats $K_N$ in the conditional time by a small
constant factor when $N$ is large, and by any given factor, from every starting
vertex, if $r$ is close enough to $1$.  A graph with $59$ vertices has smaller
conditional and absorption times than $K_{59}$ for every $r$ from $1$ to $1.01$.
In the other direction, $K_N$ is the fastest regular
graph for all $N$ and $r$, by an argument of Haslegrave and Puljiz.  At $r=1$ a
graph that amplifies weak selection cannot be more than about twice as fast as
$K_N$ in the conditional time, and we conjecture that it is never faster.
The results on the absorption time, on $r$ close to $1$, on the graph with $59$
vertices, on regular graphs and on amplifiers have formal proofs in Lean.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The question}

Let $G$ be a connected graph with $N\ge2$ vertices, undirected, unweighted and
without loops or multiple edges.  In the \emph{Birth--death process} on $G$,
the Moran process of Lieberman, Hauert and Nowak \cite{LHN05}, every vertex
carries an individual, which is a mutant of relative fitness $r>0$ or a
resident of fitness $1$.  In each step an individual is chosen for
reproduction with probability proportional to its fitness, then one of its
neighbours is chosen uniformly at random, and this neighbour is replaced by a
copy of the reproducing individual.  The process starts with a single mutant.
It ends after a random number $T$ of steps, when the mutants have taken over
(\emph{fixation}) or have died out (\emph{extinction}).  We write $\P_v,\E_v$
when the first mutant is at the vertex $v$, and $\P,\E$ when it is at a
uniformly random vertex.  The \emph{absorption time} (or unconditional
fixation time) and the \emph{conditional fixation time} of $G$ are
\[
 \Tunc(G,r)=\E[T],\qquad
 \Tcon(G,r)=\E[T\mid\fix]=\frac{\sum_v\E_v[T;\fix]}{\sum_v\P_v(\fix)} .
\]
In $\Tcon$ the starting vertices are weighted by their fixation
probabilities.  Some authors condition at every starting vertex and then
average \cite{HT14,WP26}, which gives the \emph{equal-site mean}
$\Teq(G,r)=\frac1N\sum_v\E_v[T\mid\fix]$.  The two averages can be very
different on an irregular graph, so we always say which one is meant.
Statements about $\E_v[T\mid\fix]$ for every $v$ cover both.

The complete graph $K_N$ is the unstructured, well-mixed population.  Is it
the fastest graph?  That is, among all connected graphs on $N$ vertices,
\begin{enumerate}[label=(Q\arabic*),leftmargin=3em,itemsep=1pt,topsep=3pt]
\item does $K_N$ have the smallest conditional fixation time for all $r>1$ and
all $N$?
\item does it at $r=1$?
\item does it have the smallest absorption time, for a given $r\ge1$ and all $N$?
\end{enumerate}

\subsection{The answers in brief}\label{sec:brief}

For large $N$ all three answers are no.
\begin{itemize}[itemsep=2pt,topsep=3pt]
\item \emph{(Q1), conditional time for $r>1$.}  For every fixed $r>1$ some graph has a smaller $\Tcon$
than $K_N$ once $N$ is large enough (Theorem~\ref{thm:every}).  The gain that we
prove is a tiny constant factor, and the $N$ for which we prove it is
astronomically large.  For $r$ close to $1$ the gain can be any given factor, and
from every starting vertex (Theorem~\ref{thm:near}).  In simulations there are clear gains
for much smaller $N$: at $r=1.03$, $1.05$ and $1.1$ we have graphs with $100\,000$, $339\,200$ and
$1\,991\,200$ vertices that need about $16$, $9$ and $2$ per cent fewer steps than $K_N$
(Table~\ref{tab:larger}).
\item \emph{(Q2), conditional time for $r=1$.}  The complete graph needs $(N-1)^2$ steps, but
the smallest $\Tcon$ has order $N(\ln N)^3/(\ln\ln N)^2$, and no graph does better
than this order (Theorem~\ref{thm:neutral}).  For example, take $1023$ vertices in layers of
$1,2,4,\dots,512$, make every layer a clique and join consecutive layers completely.  In
simulations this graph needs about $58$ per cent fewer steps than $K_{1023}$ (Table~\ref{tab:HN}).
That $K_N$ is not the fastest graph at $r=1$ for large $N$ was first shown by Senge
\cite{Sen26}, with these layered graphs and the bound $CN(\ln N)^3$; see Section~\ref{sec:history}.
\item \emph{(Q3), absorption time.}  For every fixed $r\ge1$ the complete graph needs order
$N\ln N$ steps, but the smallest $\Tunc$ has order $N$ (Theorem~\ref{thm:unc}).  In
simulations graphs with about $165\,000$ vertices need about $47$ per cent fewer steps than
$K_N$ at $r=1.5$ and $22$ per cent fewer at $r=2$ (Table~\ref{tab:larger}).
\item \emph{A small example.}  Divide $59$ vertices into layers of $1$, $4$, $7$,
$15$ and $32$, join consecutive layers completely, and make the last layer a
clique.  For every $r$ from $1$ to $1.01$ this graph has a smaller $\Tcon$ and a
smaller $\Tunc$ than $K_{59}$ (Theorem~\ref{thm:small}).
\item \emph{Where $K_N$ does win.}  It is the fastest regular graph for all $N$ and
$r$, by an argument of Haslegrave and Puljiz \cite{HP17}
(Theorem~\ref{thm:regular}), and at $r=1$ it has the smallest $\Tcon$ among all
connected graphs with at most ten vertices (Proposition~\ref{prop:ten}).
\end{itemize}
The answer no to each of the three questions is also proved formally, in Lean~4: to (Q3)
for every $r\ge1$ and all large $N$, to (Q2) for all $N\ge2^{35}$ and for $N=59$, and to
(Q1) for every fixed $r>1$ that is close enough to $1$ and all large $N$, and for $N=59$ and
all $r$ up to $1.01$.
Theorem~\ref{thm:regular} and Proposition~\ref{prop:speed} have formal proofs as well.  The
first counterexample to (Q1) is due to Wu and Peng \cite{WP26}, and the first proof
that the answer to (Q2) is no for large $N$ is due to Senge \cite{Sen26}, see
Section~\ref{sec:history}.  Table~\ref{tab:status} says how each statement is
established.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{0.585\textwidth}p{0.365\textwidth}@{}}
\toprule
statement & how we know it\\
\midrule
Theorems~\ref{thm:neutral} and~\ref{thm:every}: the conditional time for large $N$, at
 $r=1$ and at every fixed $r>1$ & proofs, Sections~\ref{sec:neutral} and~\ref{sec:every}\\[2pt]
Theorem~\ref{thm:near}: the same for $r$ close to $1$, by any factor and from every start &
 proof, Section~\ref{sec:near}, and formal proof in Lean~4 by another argument\\[2pt]
Theorem~\ref{thm:unc}: the absorption time, all $r\ge1$ &
 proof, Section~\ref{sec:unc}, and formal proof in Lean~4\\[2pt]
Theorem~\ref{thm:HN}: the graphs $H_N$ with layers of $1,2,4,8,\dots$ vertices
 need at most $CN(\ln N)^5$ steps at $r=1$ &
 proof, and formal proof in Lean~4 with explicit constants; the better bound
 $CN(\ln N)^3$ is due to Senge \cite{Sen26}\\[2pt]
Theorem~\ref{thm:small}: the graph with $59$ vertices, all $r$ from $1$ to $1.01$ &
 formal proof in Lean~4; the bounds in Table~\ref{tab:59} by a computation in exact
 integer arithmetic\\[2pt]
Theorem~\ref{thm:regular}: regular graphs & proof, after \cite{HP17}, and formal proof
 in Lean~4\\[2pt]
Proposition~\ref{prop:ten}: all connected graphs with at most ten vertices,
 $\Tcon$ at $r=1$ & computation in exact integer arithmetic\\[2pt]
Section~\ref{sec:exhaustive}: all connected graphs with at most nine vertices, all
 three times, several $r\ge1$ & floating-point computation, not a proof\\[2pt]
Table~\ref{tab:HN}, Figure~\ref{fig:main}(c): the times on $H_N$ for given $N$ &
 simulation, not a proof\\[2pt]
Table~\ref{tab:larger}: explicit graphs that beat $K_N$ at single values of $r$ up to $1.1$
 ($\Tcon$) and up to $2$ ($\Tunc$) & simulation, not a proof\\[2pt]
Remark~\ref{rem:gain}: the size of the gain in Theorem~\ref{thm:every} & heuristic
 computation, not a proof\\[2pt]
Proposition~\ref{prop:speed}: speed and amplification at $r=1$ & proof, and formal
 proof in Lean~4\\[2pt]
Conjecture~\ref{conj:speed}: the same with the best possible constant &
 open; true for at most ten vertices (exact computation) and for two families
 (proof, Appendix~\ref{sec:families})\\
\bottomrule
\end{tabular}
\caption{What is proved, what is computed, and what is only observed.}\label{tab:status}
\end{table}

\subsection{What was known}\label{sec:history}

Hindersin's thesis \cite[Question~1]{Hin13} asks whether the fixation time is
larger on every undirected graph other than the complete graph, and finds that this
is so for four vertices.  Tkadlec, Pavlogiannis, Chatterjee and Nowak \cite{TPCN19}
solved the process numerically on all connected graphs with eight and with nine
vertices at $r=1.1$, and the complete graph had the smallest $\Tcon$.  They asked
whether an amplifier of selection can be faster than the well-mixed population of
the same size, and whether some family of graphs has asymptotically shorter
fixation times.  M\"oller, Hindersin and Traulsen \cite{MHT19} computed the mean
conditional times on all connected graphs with ten vertices at $r=1.25$; these are
equal-site means, as Wu and Peng \cite{WP26} point out.  The complete graph had the
smallest one, and they wrote that a proof that it is the global minimum for every
$N$ is still an open challenge.  Gao, Liu and Wu \cite{GLW24} computed the times of a
neutral mutant, placed uniformly at random, on all $112$ connected graphs with six
vertices.  Under death--Birth updating $31$ of these graphs were faster than the
complete graph, and the star was the fastest; under Birth--death updating the
complete graph was the fastest.

Wu and Peng \cite{WP26} gave the first counterexample that I know of, with a
certificate: the graph that consists of two cliques with $30$ and $140$
vertices which share $10$ vertices has a smaller equal-site mean than $K_{160}$
at $r=1.0001$ and at $r=1.005$, and a smaller $\Tcon$ at $r=1.0001$.  At $r=1.01$
its equal-site mean is larger.  Their figure also has a numerical value at $r=1$,
where the equal-site mean is smaller too.  By our certificates the graph beats
$K_{160}$ at $r=1$ in $\Tcon$, $\Teq$ and $\Tunc$ (Section~\ref{sec:small}).

For $r=1$ and large $N$, Senge \cite{Sen26} was the first to prove that the complete
graph is not the fastest.  He puts the vertices into layers of $1,2,4,8,\dots$
vertices, joins two vertices if their layers are equal or consecutive, and shows that
on this graph the mean number of steps until one type is left, when all vertices
start with different types, is at most $CN(\log N)^3$.  At $r=1$ this number is
$\Tcon$ (Lemma~\ref{lem:dual}).  He also proves that it is at least
$(d_{\min}/d_{\mathrm{av}})N^2/4$ on every connected graph with least degree
$d_{\min}$ and average degree $d_{\mathrm{av}}$, and he states as open what the
order of the smallest time is, between $N\log N$ and $N(\log N)^3$.  His graphs are the
graphs $H_N$ of Section~\ref{sec:HN}, up to the size of the last layer.  The results
of the present paper were obtained independently and at about the same time, but his
note was public first, and his bound for $H_N$ is better than that of
Theorem~\ref{thm:HN}.  Theorem~\ref{thm:neutral} answers his question: the order is
$N(\ln N)^3/(\ln\ln N)^2$.

If the edges may have directions or weights, three vertices are enough for a
smaller $\Tcon$ than on $K_3$.  Tkadlec et al.\ \cite{TPCN19} have a directed example
and Correia \cite{Cor26a} has a weighted one, both at $r=4$.

In this paper we answer all three questions for large $N$, and we find the
order of the smallest $\Tcon$ and of the smallest $\Tunc$ for every fixed $r\ge1$.

\subsection{Results}

The first result concerns neutral evolution.

\begin{theorem}\label{thm:neutral}
There are absolute constants $0<c<C$ such that for every $N\ge16$ and $r=1$:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=3pt]
\item every connected graph $G$ on $N$ vertices has
$\Tcon(G,1)\ge c\,N(\ln N)^3/(\ln\ln N)^2$ and
$\Teq(G,1)\ge c\,N(\ln N)^3/(\ln\ln N)^2$;
\item some connected graph on $N$ vertices has
$\E_v[T\mid\fix]\le C\,N(\ln N)^3/(\ln\ln N)^2$ for every starting vertex $v$.
\end{enumerate}
On $K_N$ the conditional time is $(N-1)^2$ for every starting vertex.
\end{theorem}

At $r=1$ the number $\Tcon(G,1)$ is also the mean number of steps until only
one type is left when all $N$ vertices start with different types
(\cite[Appendix~E\,8]{Cho26}, see Lemma~\ref{lem:dual}).  Brewster et al.\ \cite{BSRCTN25} studied this
\emph{diversity time}, proved the lower bound $\Omega(N\log N)$ for every
graph and noted that no matching example is known under Birth--death updating.
Senge \cite{Sen26} proved the upper bound $CN(\log N)^3$ for the smallest diversity
time and asked for its order.
Theorem~\ref{thm:neutral} shows that no example matches the lower bound
$\Omega(N\log N)$, and gives the right order.

\begin{theorem}\label{thm:unc}
For every $r_0\ge1$ there is a constant $C$ such that for every $N\ge2$ some
connected graph $G$ on $N$ vertices has $\Tunc(G,r)\le CN$ for all
$1\le r\le r_0$.  On the other hand, for every $r\ge1$,
\[
 \Tunc(G,r)\ge\frac N{r+1}\ \text{ for every connected graph $G$ on $N$
 vertices, and}\quad
 \Tunc(K_N,r)\ge\frac{N-1}{2r}\,\ln\frac N2 .
\]
\end{theorem}

For the conditional time at a fixed $r>1$ the picture is different.  Correia
\cite{Cor26a} showed that every graph needs at least $(\frac2r-o(1))N\ln N$
steps, and we give a short proof that covers every starting vertex, with an error
term that does not depend on $r$ (Proposition~\ref{prop:lower}).  Since
$\Tcon(K_N,r)=(\frac{r+1}{r-1}+o(1))N\ln N$, only the constant can be improved.
It can be improved at every $r>1$.  If $r$ is close enough to $1$, a graph can
win by any given factor, and from every starting vertex.

\begin{theorem}\label{thm:near}
For every $\eps>0$ there is $r_\eps>1$ such that the following holds for every
fixed $r\in(1,r_\eps)$ and all sufficiently large $N$.  There is a connected
graph on $N$ vertices with
$\max_v\E_v[T\mid\fix]\le\eps\,\Tcon(K_N,r)$.
\end{theorem}

\begin{theorem}\label{thm:every}
For every $r>1$ there are $c(r)>0$ and $N(r)$ such that for every $N\ge N(r)$
some connected graph $G$ on $N$ vertices has
$\Tcon(G,r)\le(1-c(r))\,\Tcon(K_N,r)$.
\end{theorem}

In particular there is no value of $r$ above which $K_N$ is the fastest for
all $N$.  Theorem~\ref{thm:every} is about the average $\Tcon$ only.  Its
constant $c(r)$ is tiny and its $N(r)$ is astronomically large.  By a heuristic
computation, graphs like those of the proof can gain about one per cent.  If $r$
is close to $1$, similar graphs whose layers also grow in size should do much better, and
in simulations some of them do so already for $N$ between $5\cdot10^4$ and $2\cdot10^6$
(Remark~\ref{rem:gain} and Table~\ref{tab:larger}).  For the second
question of \cite{TPCN19} this means that at a fixed $r>1$ a family of graphs can
have a smaller constant in front of $N\ln N$ in $\Tcon$ but not a smaller order,
while the order of $\Tunc$ can drop from $N\ln N$ to $N$.
Table~\ref{tab:orders} summarizes the orders.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
 & complete graph $K_N$ & smallest over connected graphs\\
\midrule
$\Tcon$ at $r=1$ & $(N-1)^2$ &
 $\Theta\big(N(\ln N)^3/(\ln\ln N)^2\big)$\\
$\Tunc$ at $r=1$ & $(N-1)\sum_{k<N}1/k$ & $\Theta(N)$\\
$\Tcon$ at a fixed $r>1$ & $(\frac{r+1}{r-1}+o(1))N\ln N$ &
 at least $(\frac2r-o(1))N\ln N$ \cite{Cor26a},\\
 & & at most $(1-c(r))\,\Tcon(K_N,r)$\\
$\Tunc$ at a fixed $r>1$ & $\Theta(N\ln N)$ & $\Theta(N)$\\
\bottomrule
\end{tabular}
\caption{Orders of the times as $N\to\infty$.  The order in the first row is also
that of the smallest $\Teq$.}\label{tab:orders}
\end{table}

\paragraph{Steps and real time.}  We count steps, as is usual.  Kopfov\'a and Tkadlec
\cite{KT25} propose to measure the real duration instead: every individual
reproduces at a rate equal to its fitness, so that a step takes the time $1/F$ on
average if the total fitness is $F$.  For $r\ge1$ we have $N\le F\le rN$.  So on
every graph the mean number of steps is between $N$ and $rN$ times the mean
duration, and this is also true for the means over the runs that end with
fixation, see \eqref{eq:time}.  Hence Theorems~\ref{thm:neutral}, \ref{thm:unc} and
\ref{thm:near} remain true for the duration, with all orders divided by $N$ and with
$r\eps$ in place of $\eps$ in Theorem~\ref{thm:near}.  Theorem~\ref{thm:every} is
different.  Its proof uses that a population of mutants makes more steps per unit of
time than a population of residents, and I do not know whether the theorem holds for
the duration.

The graphs in Theorems~\ref{thm:neutral}--\ref{thm:every} are large.  A search among graphs that are built
from a few layers found much smaller examples.  Let $G_{59}$ be the graph
whose vertices are divided into layers of $1$, $4$, $7$, $15$ and $32$
vertices, in which consecutive layers are completely joined, the layer of
$32$ vertices is a clique, and there are no other edges.

\begin{theorem}\label{thm:small}
For every $r$ with $1\le r\le1.01$ the graph $G_{59}$ has a smaller
conditional fixation time $\Tcon$, a smaller equal-site mean $\Teq$ and a
smaller absorption time $\Tunc$ than $K_{59}$.
\end{theorem}

The proof is a computation with integers, and Lean has checked all of it.
Section~\ref{sec:small} describes it and has the numbers for $r=1$, $1.001$, $1.005$
and $1.01$.  The theorem is about means over the starting vertex:
at each of these four values of $r$ the conditional time of $G_{59}$ is smaller
than that of $K_{59}$ from the $12$ vertices in the first three layers, and larger
from the other $47$.  Figure~\ref{fig:main} shows the graph, how its times compare with
those of $K_{59}$ when $r$ varies, and how the times of the graphs $H_N$ of
Section~\ref{sec:HN} compare with those of $K_N$ at $r=1$.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig1.pdf}
\caption{Graphs that are faster than the complete graph.  (a)~The graph
$G_{59}$.  Neighbouring layers are completely joined, and the layer of $32$
vertices is a clique.  (b)~The times on $G_{59}$ divided by the times on
$K_{59}$, in double precision.  The dots on a curve mark the values of $r$ at
which we certify, one by one, that $G_{59}$ is faster in the sense of this curve;
Theorem~\ref{thm:small} covers all $r$ from $1$ to $1.01$.  (c)~The
times on $H_N$ divided by the times on $K_N$ at $r=1$, for
$N=7,15,31,\dots,2^{20}-1$, from simulations.  For these $N$ the graph $H_N$ has
layers of $1,2,4,8,\dots$ vertices, with no remainder.  Neighbouring layers are
completely joined, and every layer is a clique.  The standard errors are smaller
than the symbols.}\label{fig:main}
\end{figure}

For very small graphs the complete graph does win.
We solved the process on every connected graph with three to nine vertices, for
several values of $r\ge1$ and in double precision, and $K_N$ was the strict
minimum for all three times in every case.  For $\Tcon$ at $r=1$ and $N\le10$ we
have a proof by exact computation (Section~\ref{sec:exhaustive}).

It also wins among regular graphs, whatever $N$ and $r$ are.

\begin{theorem}[after Haslegrave and Puljiz \cite{HP17}]\label{thm:regular}
Let $G$ be a connected regular graph on $N\ge3$ vertices other than $K_N$.
Then for every $r>0$ and every starting vertex each of the times $\E_v[T]$,
$\E_v[T\mid\fix]$ and $\E_v[T\mid\text{extinction}]$ is strictly larger on
$G$ than on $K_N$.
\end{theorem}

Haslegrave and Puljiz \cite[Theorem~2]{HP17} proved the corresponding statement
for the mean time to consensus in a closely related process with two strategies, in
which each step picks a random edge, and thereby a conjecture of Donnelly and Welsh
\cite{DW83} on the voter model.  Their argument needs only small changes here,
and I claim no priority for Theorem~\ref{thm:regular}.

Finally we relate speed to amplification.  Let $\rho_G(r)=\P(\fix)$ be the
fixation probability for a uniformly random start, and $\rho'_G(1)$ its
derivative at $r=1$.  Since $\rho'_{K_N}(1)=(N-1)/(2N)$, a graph with
$\rho_G'(1)>(N-1)/(2N)$ amplifies weak selection.

\begin{proposition}\label{prop:speed}
Every connected graph $G$ on $N$ vertices satisfies
$\Tcon(G,1)\ge N^2\rho_G'(1)$.
\end{proposition}

So at $r=1$ a graph that amplifies weak selection can be faster than $K_N$ by a
factor of at most $2(N-1)/N$, if it can be faster at all, and a graph that is
much faster than $K_N$ has a derivative $\rho_G'(1)$ that is much smaller than
that of $K_N$.  I believe that the bound can be improved by the factor
$2(N-1)/N$.

\begin{conjecture}\label{conj:speed}
Every connected graph $G$ on $N$ vertices satisfies
$\Tcon(G,1)\ge2N(N-1)\,\rho_G'(1)$, with equality only for $K_N$.
\end{conjecture}

This would imply that at $r=1$ no graph that amplifies weak selection is
faster than $K_N$, and so answer the neutral version of the first question of
\cite{TPCN19}.  Section~\ref{sec:speed} has the evidence.

\subsection{How a graph can be faster}\label{sec:idea}

This section is a heuristic description; the proofs do not use it.  At $r=1$, a
vertex $u$ passes its type to a given neighbour $v$ at rate $1/d_u$, where $d_u$
is the degree.  So across an edge types flow mostly from the end with the smaller
degree to the end with the larger degree.  Most of our large graphs are built
from layers in which the degree grows geometrically with the distance from a
small \emph{root}.  A vertex outside the root is soon overwritten from the side of
the root, so whatever happens in the root soon happens everywhere.  Most of the
vertices are in the layers far from the root, called the \emph{bulk}, and a mutant
that starts there is very likely to be lost.  This is why such a graph can be fast.

In the neutral case the root can be a single vertex, and the time is the time in
which $N$ coalescing random walks, which drift towards the root, meet.  (In the
graph that attains the order in Theorem~\ref{thm:neutral} the layers form a tree,
and many single vertices at its leaves take the place of the root.)  For the
absorption time the graph gets, in addition, a small layer of very large
degree beyond the bulk, in which the bulk vertices waste nearly all of their
offspring.  A mutant in the bulk then leaves few descendants and is itself
overwritten from the side of the root, so its lineage dies out after a number
of steps of order $N$.  For $r>1$ and the conditional time we use a root that
grows with $N$, so that a mutant lineage can establish itself there.  If $r$ is
close to $1$, a root of size about $N^\gamma$ with a small $\gamma$ makes the graph
fast: in our bound for $\E_v[T\mid\fix]/(N\ln N)$ the leading contribution of order
$1/(r-1)$ comes from the takeover of the root, see \eqref{eq:SigmaKlim}, and it is
proportional to the logarithm of the size of the root.  For larger $r$ this bound is too weak, and we use another effect, namely that
a step is not a unit of time.  If every
individual reproduces at a rate equal to its fitness, a population of mutants
makes $r$ times as many steps in a unit of time as a population of residents.
A long chain of small layers between the root and the bulk delays the takeover
of the bulk.  In our bound this saves more steps in the early phase than a slightly
later end can cost.

\subsection{Related work}

Most rigorous work on the time concerns upper bounds, that is, how slow a graph
can be.  D\'iaz et al.\ \cite{DGMRSS14} proved polynomial bounds for all
undirected graphs.  For $r>1$ and regular graphs, D\'iaz et al.\
\cite{DGRS16} showed that the absorption time is at least
$\frac{r-1}{r^2}N\sum_{k<N}1/k$ and at most of order $N^2$ if the degree is
bounded.  Goldberg, Lapinskas and Richerby \cite{GLR20} proved a bound
$N^{3+o(1)}$ for all graphs at every fixed $r\ne1$, with examples that need
order $N^3$.  At $r=1$ the largest possible order of $\Tcon$ is $N^4$, see Schubr
\cite{Sch26}, who states it for the diversity time.
In the limit $r\to\infty$, in which only mutants reproduce, Kopfov\'a and Tkadlec
\cite{KT25} proved upper bounds for the time on all graphs and showed that the
shortest possible time has order $N\log N$, the order on $K_N$.
Hindersin and Traulsen \cite{HT14} found that an amplifier of selection can
slow down fixation.  Tkadlec et al.\ \cite{TPCN19,TPCN21} studied the tradeoff
between the fixation probability and the time, and proved for every fixed $r>1$
that the absorption time is at least $\frac{\rho_G(r)}rN\sum_{k<N}1/k$, where
$\rho_G(r)=\P(\fix)$.  So at a fixed $r>1$ a graph can have $\Tunc$ of order $N$
only if its fixation probability is of order at most $1/\ln N$.  The first
undirected graphs whose fixation probability at a fixed $r>1$ tends to $0$ are due
to Giakkoupis \cite{Gia16}; stronger ones are in \cite{GLR20,Cor26b}.  I am not
aware of time bounds for these suppressors that bear on (Q1)--(Q3).

At $r=1$ the conditional time is governed by coalescing random walks, by the
duality for the voter model \cite{HL75,DW83,Cox89}; see Allen and McAvoy
\cite{AM24} for general neutral models and Chowdhury \cite{Cho26} for the
conditional time.  Here the walk jumps from $v$ to a neighbour $u$ at rate $1/d_u$,
and not at rate $1/d_v$ as in the usual voter model.  For the coalescence time of
the usual walk see \cite{CEOR13,Oli12,KMS23}.  Under death--Birth updating the
star has a short diversity time \cite{BSRCTN25}, and Correia \cite{Cor26c} proved
a lower bound for the neutral absorption time from a single mutant in terms of
$\rho_G'(1)$, which is similar to Proposition~\ref{prop:speed}, and determined the
smallest such time asymptotically.

\subsection{Conventions}

Logarithms are natural unless a base is given.  $N$ is the number of vertices,
$d_v$ the degree of $v$, and $u\sim v$ means that $u$ and $v$ are adjacent.
The letters $c,C$ stand for positive constants that can change from line to
line; in each section we say what they depend on.  A few letters
($A$, $B$, $L$, $M$, $q$, $w$, $\kappa$, \dots) are used for different
quantities in Sections~\ref{sec:neutral}, \ref{sec:unc}, \ref{sec:near} and
\ref{sec:every}.  We write $\E[X;A]$ for $\E[X\one_A]$.

\section{Preliminaries}\label{sec:prelim}

\subsection{Discrete and continuous time}

The state of the process is the set $X\subseteq V$ of mutants.  Put $s=r-1$
and $F(X)=N+s|X|$, the total fitness.  It is convenient to let every mutant
reproduce at rate $r$ and every resident at rate $1$, at the times of
independent Poisson processes.  The sequence of states at the successive
reproduction events is then the process of the introduction, and given this
sequence, the time between the $k$th state $X_k$ and the next event has mean
$1/F(X_k)$.  We write $\Tc$ for the absorption time in continuous time.
Hence, for $A=\{\fix\}$ or $A$ the sure event,
\begin{equation}\label{eq:time}
 \E[T;A]=\E\Big[\int_0^{\Tc}F(X_t)\,dt;A\Big],
\end{equation}
and $N\,\E[\Tc;A]\le\E[T;A]\le rN\,\E[\Tc;A]$ if $r\ge1$.

From now on, $r\ge1$, except in Section~\ref{sec:regular}.  We write
$\tau_v=\sum_{u\sim v}1/d_u$ for the \emph{temperature} of $v$, the rate at
which $v$ is replaced when all individuals have fitness $1$.  Note that
$\sum_v\tau_v=N$.  For a function $h\ge0$ on $V$ and $S\subseteq V$ let
$h(S)=\sum_{v\in S}h(v)$, let $\Gen$ be the generator of the
continuous-time process, and put
\[
 (\Lop_rh)(u)=\frac r{d_u}\sum_{v\sim u}h(v)-\tau_u\,h(u).
\]

\begin{lemma}\label{lem:linear}
Let $h\ge0$, $r\ge1$, and let $X$ be a state with complement $Y$.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=3pt]
\item $\Gen[h(X)]\le\sum_{u\in X}(\Lop_rh)(u)$.
\item $\Gen[h(Y)]=\sum_{u\in Y}(\Lop_1h)(u)
-s\sum_{u\in Y}h(u)\sum_{v\sim u,\,v\in X}\frac1{d_v}
\le\sum_{u\in Y}(\Lop_1h)(u)$.
\end{enumerate}
\end{lemma}

\begin{proof}
A mutant $u$ replaces a given resident neighbour $v$ at rate $r/d_u$, and $v$
replaces $u$ at rate $1/d_v$.  Therefore
\[
 \Gen[h(X)]=\sum_{u\in X}\Big[\frac r{d_u}\sum_{v\sim u,\,v\notin X}h(v)
 -h(u)\sum_{v\sim u,\,v\notin X}\frac1{d_v}\Big].
\]
The right side of (a) has in addition the terms $\frac r{d_u}h(v)-
\frac1{d_v}h(u)$ for all ordered pairs of neighbours $u,v\in X$.  Exchanging
the names of $u$ and $v$ in the second term we see that they add up to
$(r-1)\sum h(v)/d_u\ge0$.  In the same way
\[
 \Gen[h(Y)]=\sum_{u\in Y}\Big[\frac1{d_u}\sum_{v\sim u,\,v\in X}h(v)
 -r\,h(u)\sum_{v\sim u,\,v\in X}\frac1{d_v}\Big].
\]
Write $r=1+s$.  In the part without $s$ we may add the pairs $u,v\in Y$,
whose contributions cancel exactly.  This gives (b).
\end{proof}

Let $\varphi(S)=\sum_{v\in S}1/d_v$, and let $d_{\min}$ be the smallest
degree.  Part (b) of the next lemma is due to Goldberg, Lapinskas and Richerby
\cite{GLR20}, after Giakkoupis \cite{Gia16}; we include the short proof.

\begin{lemma}\label{lem:phi}
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=3pt]
\item For $r\ge1$, $\varphi(X_t)$ is a submartingale, and a martingale if
$r=1$.  So $\P_v(\fix)\ge(1/d_v)/\varphi(V)$, with equality if $r=1$.
\item For $r>1$, $\P_X(\text{extinction})\le r^{-d_{\min}\varphi(X)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $uv$ be an edge with $u\in X$ and $v\notin X$.  At rate $r/d_u$ the vertex
$v$ joins $X$ and $\varphi$ grows by $1/d_v$; at rate $1/d_v$ the vertex $u$
leaves and $\varphi$ falls by $1/d_u$.  The edge contributes
$s/(d_ud_v)\ge0$ to the drift of $\varphi(X)$, and (a) follows by optional
stopping.  For (b) let $a=d_{\min}\ln r$.  The edge contributes
$e^{-a\varphi(X)}\big[\frac r{d_u}(e^{-a/d_v}-1)+\frac1{d_v}(e^{a/d_u}-1)
\big]$ to $\Gen e^{-a\varphi(X)}$.  With $x=a/d_u$ and $y=a/d_v$, both in
$(0,\ln r]$, the bracket is at most $0$ if and only if
$r(1-e^{-y})/y\ge(e^x-1)/x$.  The left side decreases in $y$, the right side
increases in $x$, and at $x=y=\ln r$ both are $(r-1)/\ln r$.  So
$e^{-a\varphi(X_t)}$ is a bounded supermartingale, and it equals $1$ at
extinction.
\end{proof}

\paragraph{Monotonicity.}  For $r\ge1$ let every ordered pair $(u,v)$ of
neighbours have two Poisson clocks.  When the first rings, at rate $1/d_u$,
the vertex $v$ takes the type of $u$.  When the second rings, at rate $s/d_u$,
the vertex $v$ becomes a mutant if $u$ is one, and nothing happens otherwise.
This defines the process for all initial states on one probability space, and
$X_0\subseteq X_0'$ implies $X_t\subseteq X'_t$ for all $t$.  (A ring of the
second clock at a resident $u$ is not a reproduction event; steps are always
counted by \eqref{eq:time}.)

\subsection{The complete graph}\label{sec:complete}

Let $G=K_N$ and let $k$ be the number of mutants.  With $F_k=N+sk$, one step
takes $k$ to $k+1$ with probability $\frac{rk(N-k)}{(N-1)F_k}$ and to $k-1$
with probability $\frac{k(N-k)}{(N-1)F_k}$.  So $k$ changes after
$\frac{(N-1)F_k}{(r+1)k(N-k)}$ steps on average, and the changes are $+1$ with
probability $r/(r+1)$ and $-1$ otherwise.  By the formulas for this random
walk, the expected number of visits to $k$ from the start $1$ is
\[
 U_k=\frac{1+r}r\cdot\frac{1-r^{-(N-k)}}{1-r^{-N}},
\]
and it is $U_k\,\frac{1-r^{-k}}{1-r^{-1}}$ under the condition of fixation (at
$r=1$ take limits).  Since $\frac{F_k}{k(N-k)}=\frac1k+\frac r{N-k}$, we get
\begin{equation}\label{eq:KNcon}
 \Tcon(K_N,r)=\frac{N-1}{s}\sum_{k=1}^{N-1}\Big(\frac1k+\frac r{N-k}\Big)
 \frac{(1-r^{-k})(1-r^{-(N-k)})}{1-r^{-N}}
 =\frac{r+1}{r-1}\,N\ln N+O(N)
\end{equation}
for fixed $r>1$, and $\Tcon(K_N,1)=(N-1)^2$,
$\Tunc(K_N,1)=(N-1)\sum_{k<N}1/k$.  Furthermore, for all $r\ge1$,
\begin{equation}\label{eq:KNunc}
 \Tunc(K_N,r)\ge\frac{N-1}{2r}\ln\frac N2 .
\end{equation}
Indeed, for $k\le N/2$ we have
$U_k\ge\frac{1+r}r\cdot\frac{1-r^{-N/2}}{1-r^{-N}}\ge\frac{1+r}{2r}$, a visit
lasts at least $\frac{N-1}{(r+1)k}$ steps on average because
$F_k\ge N\ge N-k$, and $\sum_{k\le N/2}1/k\ge\ln(N/2)$.

\subsection{Neutral evolution and coalescing lineages}\label{sec:dual}

Let $r=1$.  Every vertex $u$ reproduces at rate $1$, so $v$ takes the type of
a given neighbour $u$ at rate $1/d_u$.  Following types backwards in time we
get \emph{lineages}: a lineage at $v$ jumps to each neighbour $u$ at rate
$1/d_u$.  This walk is reversible with respect to $\pi(v)=1/d_v$, since
$\pi(v)\cdot\frac1{d_u}$ is symmetric.  Put
\[
 M=\sum_v\frac1{d_v},\qquad\hat\pi=\pi/M .
\]
Note that $M>1$, that $\pi(v)\le1$, and that a lineage leaves $x$ at the total
rate $\tau_x\le d_x$.  Start one lineage at every vertex; let the lineages
move independently until they meet, and let lineages that have met move
together.  Let $\Coal$ be the time at which all lineages have met.  The first claim of
the next lemma is known: Chowdhury \cite[Appendix~E\,8]{Cho26} observed that for a
uniformly random starting vertex the absorption time $\Tc$ in continuous time has,
given fixation, the law of $\Coal$, also on weighted graphs.  We need
in addition the version \eqref{eq:identity} for a fixed starting vertex.

\begin{lemma}\label{lem:dual}
Let $r=1$.  Then $\Tcon(G,1)=N\,\E[\Coal]$, and this is the mean number of steps
until all vertices have the same type when they start with $N$ different
types.  Moreover, let $Y$ be the lineage that starts at a random vertex $x_0$
with law $\hat\pi$, chosen independently of all jumps.  Then for every vertex
$v$
\begin{equation}\label{eq:identity}
 \E_v[T\mid\fix]=N\int_0^\infty\P(\Coal>t\mid Y_t=v)\,dt .
\end{equation}
\end{lemma}

\begin{proof}
Give all vertices different types at time $0$, let $D$ be the time at which
only one type is left, and let $W_v$ be the event that this is the type of
$v$.  The set of vertices with the type of $v$ is the process started from
$\{v\}$.  It fixates if and only if $W_v$ happens, and then it is absorbed at
time $D$.  Since $F=N$ is constant, \eqref{eq:time} gives
$\E_v[T;\fix]=N\,\E[D;W_v]$.  Now fix $t$.  Draw an arrow from $u$ to $v$
whenever $v$ takes the type of $u$, and follow the arrows of $[0,t]$ backwards
from each vertex at time $t$.  The $N$ paths are lineages as above, run for
the time $t$, and the path from $x$ ends at the vertex whose type $x$ has at
time $t$.  So $\{D\le t\}\cap W_v$ is the event that all paths end at $v$, and
\[
 \P(D\le t,\,W_v)=\P(\text{all lineages are at $v$ at time $t$})
 =\P(\Coal\le t,\,Y_t=v).
\]
Summing over $v$ we see that $D$ and $\Coal$ have the same law, and
$\Tcon(G,1)=\sum_v\E_v[T;\fix]=N\,\E[\Coal]$, because the fixation probabilities
add up to $1$.  By Lemma~\ref{lem:phi}(a), $\P(W_v)=\hat\pi(v)$, and
$\P(Y_t=v)=\hat\pi(v)$ because $\hat\pi$ is invariant.  Hence
$\P(D>t,\,W_v)=\P(\Coal>t,\,Y_t=v)=\hat\pi(v)\,\P(\Coal>t\mid Y_t=v)$.  Integrate over
$t$ and divide by $\hat\pi(v)$.
\end{proof}

We often build lineages from independent walks.  Take one independent walk for
each lineage and rank the walks.  When two lineages meet, from then on both
follow the walk with the higher rank and the other walk is discarded for good.
A walk that has met no other walk is never discarded, so it carries its own
lineage.

\subsection{A lower bound for every graph}\label{sec:lowerall}

For the mean $\Tcon$ and a fixed $r>1$ the next result is due to Correia
\cite{Cor26a}, up to the form of the error term.  The proof below has the same two
stages, and it works for every starting vertex.

\begin{proposition}\label{prop:lower}
There is a constant $C$ such that for all $N\ge3$ and $r\ge1$, every connected graph
on $N$ vertices and every starting vertex $v$,
\[
 \E_v[T\mid\fix]\ge\frac2r\Big(1-\frac{C\ln\ln N}{\ln N}\Big)N\ln N .
\]
\end{proposition}

\begin{proof}
We may assume that $N$ is large, because for bounded $N$ the right side is negative if
$C$ is large.  How large $N$ has to be will not depend on $r$, on the graph or on $v$.
Let $\alpha=4(\ln\ln N)/\ln N<1$, so that $N^{-(1-\alpha)}=(\ln N)^4/N$, and let
$k=\lc N/\ln N\rc$ and $t=(1-\alpha)(\ln N)/r$.  Let $\sigma$ be
the first time at which there are at least $k$ mutants.  The number of mutants
grows by one at a rate of at most $r|X|$, so until $\sigma$ it is dominated by a
pure birth process in which every individual splits at rate $r$.  Hence
\[
 \P_v(\sigma\le t)\le(1-e^{-rt})^{k-1}\le\exp\big(-(k-1)N^{-(1-\alpha)}\big).
\]
At time $\sigma$ there are $N-k$ residents.  For fixation each of them has to be
replaced after $\sigma$, so at least one clock of the monotone construction in
Section~\ref{sec:prelim} that points at it has to ring.  These clocks have the
total rate $r\tau_w$ at the vertex $w$, and different vertices have different
clocks.  So the probability that all of them are hit within a further time $t$ is
at most
\[
 \prod_w(1-e^{-r\tau_wt})\le\exp\Big(-\sum_we^{-r\tau_wt}\Big)
 \le\exp\Big(-(N-k)\,e^{-rtN/(N-k)}\Big),
\]
where $w$ runs over the residents at time $\sigma$ and the last step uses
$\sum_w\tau_w\le N$ and convexity.  Since $rtN/(N-k)\le(1-\alpha)\ln N+O(1)$, the
two bounds are at most $\exp(-c(\ln N)^3)$ and $\exp(-c(\ln N)^4)$, and so
$\P_v(\fix,\,\Tc\le2t)\le2\exp(-c(\ln N)^3)$.  By Lemma~\ref{lem:phi}(a),
$\P_v(\fix)\ge1/N^2$.  Hence $\P_v(\Tc\le2t\mid\fix)\le1/N$ for large $N$, and
\eqref{eq:time} gives
$\E_v[T\mid\fix]\ge N\,\E_v[\Tc\mid\fix]\ge(1-\frac1N)\,2tN
=(1-\frac1N)(1-\alpha)\,\frac2r\,N\ln N$.
\end{proof}

\section{Where the complete graph is the fastest}\label{sec:fastest}

\subsection{Regular graphs}\label{sec:regular}

In this subsection $r>0$ is arbitrary.  Let $G$ be connected and $d$-regular,
$N\ge3$.  For a state $X$ let $c(X)$ be the number of edges between $X$ and its
complement divided by $d$, and put $\gamma_k=\frac{k(N-k)}{N-1}$.  On $K_N$ we
have $c(X)=\gamma_{|X|}$ for every $X$.

\begin{proof}[Proof of Theorem~\ref{thm:regular}]
Fix the starting vertex $v_0$.  In this proof $\P$ and $\E$ stand for $\P_{v_0}$ and
$\E_{v_0}$.  Let $uv$ be an edge with $u\in X$ and $v\notin X$.  In one step $v$ becomes a
mutant through this edge with probability $r/(dF(X))$, and $u$ becomes a
resident with probability $1/(dF(X))$.  Hence in each step the state changes
with probability $(1+r)c(X)/F(X)$, and given that it changes,
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item the edge at which this happens is uniformly distributed among the edges
between $X$ and its complement, and
\item independently of the edge, the number of mutants goes up with
probability $r/(1+r)$ and down with probability $1/(1+r)$.
\end{itemize}
Let $\xi=(\xi_1,\xi_2,\dots)$ be the directions, up or down, of the successive
changes, continued after absorption by fresh independent directions with the
same law.  So the $\xi_j$ are independent and identically distributed, and
their law does not depend on $G$.  Let $Z_j$ be the state after $j$ changes,
$k_j=|Z_j|$, and let $J$ be the first $j$ with $k_j\in\{0,N\}$.  Then the
$k_j$, $J$ and the events of fixation and extinction are functions of $\xi$.
(In particular the fixation probability is the same as on $K_N$, which is the
isothermal theorem of \cite{LHN05} for regular graphs.)  Given $\xi$ and the
states $Z_j$, the number of steps spent at $Z_j$ is geometric with mean
$F_{k_j}/((1+r)c(Z_j))$, where $F_k=N+(r-1)k$.  By Jensen's inequality
\begin{equation}\label{eq:jensen}
 \E[T\mid\xi]=\sum_{j<J}\frac{F_{k_j}}{1+r}\,
 \E\Big[\frac1{c(Z_j)}\,\Big|\,\xi\Big]
 \ge\sum_{j<J}\frac{F_{k_j}}{1+r}\cdot\frac1{\E[c(Z_j)\mid\xi]} .
\end{equation}
We claim that
\begin{equation}\label{eq:cutbound}
 \E[c(Z_j)\mid\xi]\le\gamma_{k_j}\qquad\text{for all }j<J .
\end{equation}
For $j=0$ both sides are $1$.  Suppose that the claim holds for $j$ and that
$j+1<J$.  Let $Z_j=X$, $|X|=k$, and let $\xi_{j+1}$ be ``up''; then $k\le N-2$.
For $v\notin X$ let $a_v$ be the number of neighbours of $v$ in $X$ divided by
$d$.  Given $\xi$ and $Z_j=X$, the vertex $v$ is the one that joins with
probability $a_v/c(X)$, and then the new cut is
$c(X)-a_v+(1-a_v)=c(X)+1-2a_v$.  Since $\sum_{v\notin X}a_v=c(X)$, the
Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:cs}
 \E[c(Z_{j+1})\mid Z_j=X,\xi]
 =c(X)+1-\frac2{c(X)}\sum_{v\notin X}a_v^2
 \le1+\Big(1-\frac2{N-k}\Big)c(X).
\end{equation}
The right side is a nondecreasing affine function of $c(X)$.  Taking the mean
over $Z_j$ and using the claim for $j$ we get
\[
 \E[c(Z_{j+1})\mid\xi]\le1+\Big(1-\frac2{N-k}\Big)\gamma_k
 =\frac{(k+1)(N-k-1)}{N-1}=\gamma_{k+1}.
\]
If $\xi_{j+1}$ is ``down'', then $k\ge2$, and the same argument with $X$ and
its complement exchanged gives $1+(1-\frac2k)\gamma_k=\gamma_{k-1}$.  This
proves \eqref{eq:cutbound}.

On $K_N$ both \eqref{eq:jensen} and \eqref{eq:cutbound} hold with equality.  So
$\E[T\mid\xi]$ is at least its value on $K_N$ for almost every $\xi$, and $\xi$
has the same law on both graphs.  Taking the mean over all $\xi$, over those with
fixation, or over those with extinction, we get the three inequalities.  They
are strict if $G\ne K_N$.  Indeed, then $d\le N-2$, and if $\xi_1$ is ``up'',
the mean of $c(Z_1)$ is $2-2/d<2-2/(N-1)=\gamma_2$.  Since $N\ge3$, the stage
$j=1$ comes before absorption, so the sum in \eqref{eq:jensen} is strictly
larger than on $K_N$ for almost all $\xi$ that begin with ``up'', and this event
has positive probability together with fixation and together with extinction.
\end{proof}

The proof is that of \cite[Theorem~2]{HP17}, with three changes.  The number
of steps per change depends on $r$ and on the number of mutants, the process
starts from a single vertex, and the time is also conditioned on the outcome.
The formal proof is a different one.  It compares the two graphs with one test
function of the form $g_{|X|}+b_{|X|}(\gamma_{|X|}-c(X))$ and does not condition on
the directions of the changes.
The same proof gives the inequalities (without the claim of strictness) when
an offspring of $u$ replaces $v$ with probability $w_{uv}$, for any irreducible
symmetric matrix $(w_{uv})$ with row sums $1$ and zero diagonal.

With conditioning on fixation the result can be read as one about random
walks.

\begin{corollary}\label{cor:walks}
Let one random walk start at every vertex of a connected regular graph on $N\ge2$
vertices.  Each walk jumps at rate $1$ to a uniformly random neighbour, and
walks that meet coalesce.  The mean time until one walk is left is at least
$(N-1)^2/N$, with equality only for $K_N$.
\end{corollary}

\begin{proof}
For a $d$-regular graph the walk of Section~\ref{sec:dual} jumps to each
neighbour at rate $1/d$.  So the mean time is $\Tcon(G,1)/N$ by
Lemma~\ref{lem:dual}, and $\Tcon(K_N,1)=(N-1)^2$.
\end{proof}

For irregular graphs the argument breaks down at once: at $r=1$ an edge $uv$
with $u\in X$, $v\notin X$ makes $v$ a mutant at rate $1/d_u$ and $u$ a
resident at rate $1/d_v$, so the direction of a change can depend on
the place where it happens.  In the process of Haslegrave and Puljiz each step picks
a uniformly random edge, and if its ends have different strategies, then the odds
between the two outcomes are the same for all edges.  They conjectured that for this
process $K_N$ is the fastest among all connected graphs.  As far as I know this is
open; see also Section~\ref{sec:speed}.

\subsection{All graphs with few vertices}\label{sec:exhaustive}

For every connected graph with three to nine vertices we solved the linear
equations for the fixation probabilities and for the times on all $2^N$
states, in double precision.  For $3\le N\le7$ ($2$, $6$, $21$, $112$ and $853$
graphs) we took $r=1$, $1.01$, $1.1$, $1.25$, $1.5$, $2$, $5$ and $20$; for
the $11\,117$ graphs with $N=8$ we took
$r=1$, $1.001$, $1.01$, $1.05$, $1.1$, $1.25$, $1.5$, $2$, $3$, $5$ and $20$;
and for the $261\,080$ graphs with $N=9$ we took $r=1$, $1.1$, $1.5$ and $3$.
In every case $K_N$ was strictly the fastest, for $\Tcon$, for $\Teq$ and for
$\Tunc$.  At $N=9$ the second fastest graph was $K_9$ minus an edge, and its
times were larger by the following factors.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
$N=9$ & $r=1$ & $r=1.1$ & $r=1.5$ & $r=3$\\
\midrule
$\Tcon$ & $1.0086$ & $1.0086$ & $1.0086$ & $1.0089$\\
$\Teq$ & $1.0085$ & $1.0086$ & $1.0085$ & $1.0090$\\
$\Tunc$ & $1.0071$ & $1.0072$ & $1.0076$ & $1.0086$\\
\bottomrule
\end{tabular}
\end{center}
Earlier, Hindersin \cite[Chapter~3]{Hin13} had compared the conditional times on the
six connected graphs with four vertices (see also \cite{HT14} for $r=1$), and Gao,
Liu and Wu \cite{GLW24} the times at $r=1$ on the $112$ connected graphs with six
vertices.  Tkadlec
et al.\ \cite{TPCN19} had computed $\Tcon$ at $r=1.1$ for all connected graphs with
eight and nine vertices, and M\"oller et al.\ \cite{MHT19} the mean conditional times
at $r=1.25$ for all connected graphs with ten vertices (these are equal-site means
according to \cite{WP26}).  In all of these comparisons the complete graph was the
fastest.  For five vertices and all $r>1$ Correia \cite{Cor26a} certified that each of
the $19$ connected graphs that are not regular has a larger $\Tcon$ than $K_5$; the
only other regular graph besides $K_5$ is the cycle $C_5$, see
Theorem~\ref{thm:regular}.

For $\Tcon$ at $r=1$ there is a faster method, which can also be made rigorous.
For a set $A$ of vertices let $T(A)$ be the mean time until lineages that start
at the vertices of $A$ have all met.  By Lemma~\ref{lem:dual},
$\Tcon(G,1)=N\,T(V)$, and $\rho'_G(1)$ is a weighted sum of the numbers
$T(\{u,v\})$ by \eqref{eq:slope} below.  When a lineage jumps, the number of
occupied vertices does not grow, so the linear equations for the $T(A)$ can be
solved for one size of $A$ after the other.  Let $t(A)$ be the numerical solution,
rounded to integer multiples of $2^{-30}$, with $t(A)=0$ if $|A|=1$, and put
\[
 R(A)=\sum_{v\in A}\sum_{u\sim v}\frac1{d_u}
 \Big(t(A)-t\big((A\setminus\{v\})\cup\{u\}\big)\Big),\qquad|A|\ge2 .
\]
For the exact solution $T$ in place of $t$ these numbers are $1$.  Let $L$ be the
least common multiple of $1,\dots,N-1$.  The numbers $2^{30}L\,R(A)$ are integers, and
we compute them exactly.  The matrix of the equations has a nonnegative inverse.  So if
$0<a\le R(A)\le b$ for all $A$ with $2\le|A|\le k$, then
\[
 t(A)/b\le T(A)\le t(A)/a\qquad\text{for these }A .
\]
Moreover, $T(V)\ge T(A)$ for every $A$, because the lineages that start in $A$ are
among those that start in $V$.  So lower bounds for $\Tcon(G,1)/(N-1)^2$ and for
$\Tcon(G,1)/(2N(N-1)\rho'_G(1))$ can be read off at every size $k$, and for most graphs
a small $k$ is enough.  For each graph other than $K_N$ we stop at the first $k<N$ at
which both lower bounds are larger than $2$ if $N\le8$, and larger than $1.05$ if $N=9$ or $10$.  If there is no
such $k$, we go on to $k=N$, where we also get upper bounds, and check that both lower
bounds are larger than $1$.  In this way we obtained the following.

\begin{proposition}\label{prop:ten}
Let $3\le N\le10$.  Every connected graph $G\ne K_N$ on $N$ vertices satisfies
$\Tcon(G,1)>(N-1)^2$ and $\Tcon(G,1)>2N(N-1)\,\rho'_G(1)$.
\end{proposition}

Up to isomorphism there are $11\,989\,762$ connected graphs with $3\le N\le10$
vertices, of which $11\,716\,571$ have ten.  We listed them with the program \texttt{geng} from the
package nauty \cite{MP14}.  By the second inequality Conjecture~\ref{conj:speed} is
true for these $N$.

\section{Neutral evolution}\label{sec:neutral}

Throughout this section $r=1$, $\Lambda=\ln N$, and $\pi$, $\hat\pi$, $M$, $\Coal$
are as in Section~\ref{sec:dual}.  The Dirichlet form of the walk is
\[
 \Dir(f)=\sum_{uv\in E}\frac{(f(u)-f(v))^2}{d_ud_v}
 =\langle f,-\Lop f\rangle_\pi,\qquad
 \|f\|^2=\sum_v\pi(v)f(v)^2,
\]
where $\Lop f(v)=\sum_{u\sim v}\frac1{d_u}\big(f(u)-f(v)\big)$ is the generator of
the walk of a lineage.  (It is not the operator $\Lop_1$ of
Section~\ref{sec:prelim}, unless $G$ is regular.)  We use the following standard facts
about a reversible chain in continuous time, see \cite{LP17}.  The return
probability $\P_x(X_t=x)$ is nonincreasing in $t$, with the stationary
probability of $x$ as its limit.  The mean time to go from $x$ to $y$ and back
is the total stationary measure times the effective resistance between $x$ and
$y$, where the conductance of a pair is the stationary measure times the rate.

\subsection{A simple example}\label{sec:HN}

Let $H_N$ be the graph with vertex set $\{1,\dots,N\}$ in which $x\ne y$ are
adjacent if and only if $\lf\log_2x\rf$ and $\lf\log_2y\rf$ differ by at most
$1$.

\begin{theorem}\label{thm:HN}
There is a constant $C$ such that $\E_v[T\mid\fix]\le CN(\ln N)^5$ on $H_N$ at
$r=1$, for every $N\ge3$ and every vertex $v$.
\end{theorem}

\begin{proof}
Let $J=\lf\log_2N\rf$ and let $B_j=\{x:\lf\log_2x\rf=j\}$, $0\le j\le J$, be the
blocks.  Their sizes are $n_j=2^j$ for $j<J$ and $1\le n_J\le2^J$, and all
vertices of $B_j$ have the degree $d_j=n_{j-1}+(n_j-1)+n_{j+1}$, with
$n_{-1}=n_{J+1}=0$.  Put $a_j=n_j/d_j=\pi(B_j)$.  A lineage in $B_j$ jumps to
$B_{j\pm1}$ at rate $a_{j\pm1}$.  So the block of a lineage is a
birth--and--death chain, reversible with respect to $(a_j)$ and with
conductances $a_{j-1}a_j$.  We have $a_j\ge\frac27$ for $j\le J-1$, because
$d_j\le\frac72\,2^j$, and $a_0\ge\frac12$; and $a_j\le1$ for $j\ge1$, because
$n_{j-1}\ge1$.  The mean time to go from $B_j$ to $B_{j-1}$ is
$\sum_{i\ge j}a_i/(a_{j-1}a_j)$.  This is at most $(J-j+1)(\frac72)^2$ for
$j\le J-1$, and $1/a_{J-1}\le\frac72$ for $j=J$.  Hence the mean time to reach
the vertex $1$ is at most $h:=\frac{49}8J(J+1)$ from every vertex.  Moreover
$\hat\pi(1)=a_0/\sum_ja_j\ge\frac1{2J+1}$.

By Markov's inequality a lineage visits the vertex $1$ before time $2h$ with
probability at least $\frac12$, and once it has been there it is there at any
later time with probability at least $\hat\pi(1)$.  So it is at the vertex $1$
at time $2h$ with probability at least $\hat\pi(1)/2$, and two independent
lineages are both there with probability at least
$b:=\hat\pi(1)^2/4\ge\frac1{4(2J+1)^2}$, from any two starting points.
Therefore they have not met by time $2hm$ with probability at most $(1-b)^m$.
All lineages have coalesced when each of them has met the lineage that started
at the vertex $1$, so
\[
 \P(\Coal>2hm)\le N(1-b)^m\le Ne^{-bm}\qquad(m=0,1,2,\dots).
\]
Now use \eqref{eq:identity}.  We have
$\P(\Coal>t\mid Y_t=v)\le\min(1,\P(\Coal>t)/\hat\pi(v))$, and
$\hat\pi(v)\ge\frac1{N(J+1)}\ge N^{-2}$.  With $m_0=\lc3\ln N/b\rc$ this gives
\[
 \E_v[T\mid\fix]\le N\Big(2hm_0+N^2\sum_{m\ge m_0}2h\,Ne^{-bm}\Big)
 \le2hN\Big(m_0+\frac1{1-e^{-b}}\Big)=O\big(N(\ln N)^5\big),
\]
because $h=O((\ln N)^2)$ and $1/b=O((\ln N)^2)$.
\end{proof}

Senge \cite{Sen26} proved the better bound $CN(\log N)^3$ for the diversity time of
these graphs, in which his last layer takes all remaining vertices.  We keep
Theorem~\ref{thm:HN} with its shorter proof because that is the statement with a formal
proof.  In simulations $\Tcon(H_N,1)$ looks like a multiple of $N(\ln N)^3$, and $H_N$ is
faster than $K_N$ in this sense already for $N=127$, with a ratio of about $0.97$;
at $N=1023$ the ratio is $0.42$, and at $N=2^{20}-1$ it is $0.004$
(Section~\ref{sec:small}).
Theorem~\ref{thm:HN} has a formal proof in Lean~4; for $N\ge12$ it gives the constants
$4800$ for a uniformly random starting vertex and $9600$ for every single one.  See the
section on programs at the end.

\begin{remark}[death--Birth updating]\label{rem:db}
The graph $H_N$ is not fast under death--Birth updating, where in each step a
uniformly random vertex dies and is replaced by a copy of a uniformly random
neighbour.  Let $r=1$, and compare the two rules by the mean number of steps until
one type is left when all vertices start with different types.  By the argument of
Lemma~\ref{lem:dual} this is $\Tcon$ for both rules, and it is $N$ times the mean
coalescence time of $N$ lineages.  Under death--Birth updating a lineage jumps at
rate $1$ to a uniformly random neighbour, and its stationary law is
$\pi_*(v)=d_v/\sum_ud_u$.  On $H_N$ we have $\pi_*(v)\le c/N$ with a constant $c$,
because $H_N$ contains a clique with at least $N/4$ vertices and no degree is
larger than $N$.  Let two independent lineages start with the law $\pi_*$.  They
start at the same vertex with probability $\sum_v\pi_*(v)^2\le c/N$, and one of
them jumps onto the other at the mean rate $2\sum_v\pi_*(v)^2\le2c/N$.  So they
have met by time $t$ with probability at most $(1+2t)c/N$, their mean meeting time
is at least of order $N$, and $\Tcon$ is at least of order $N^2$.  Hence in this
sense $H_N$ is faster under Birth--death than under death--Birth updating, by a
factor of at least $c'N/(\ln N)^5$ with a constant $c'>0$.

Brewster et al.\ \cite{BSRCTN25} observed in a computation that this never happens
on the connected graphs with eight vertices: on each of them death--Birth updating
is at least as fast in the same sense, and the two times are equal on regular
graphs.  With nine vertices there are exceptions.  We computed both times for all
$261\,080$ connected graphs, and Birth--death updating is faster on exactly four of
them; for these four we confirmed it in rational arithmetic.  The largest ratio of
the death--Birth time to the Birth--death time is about $1.0459$.  It belongs to the
graph that consists of two copies of $K_4$ and a ninth vertex, which is joined to
one vertex of each copy.
\end{remark}

\subsection{The lower bound}\label{sec:lower}

We prove part (a) of Theorem~\ref{thm:neutral}.  It is enough to treat large
$N$, because for each $N$ there are finitely many graphs and all times are
positive.  So in both proofs $N$ is as large as we need.  The idea is this.  Lineages meet quickly only where degrees are
small.  But if the total mass $M$ is not large, most vertices have degrees
close to $N$.  So the lineages have to come down from degree about $N$ to small
degrees, a distance $\ln N$ on the logarithmic scale, and the mass $M$ limits
how strongly they can be pulled down.  This takes about
$(\ln N/\ln\ln N)^2$ units of time for one lineage, and to bring down all $N$
of them takes a further factor $\ln N$.

\begin{proof}[Proof of Theorem~\ref{thm:neutral}\textup{(a)} for $\Tcon$]
By Lemma~\ref{lem:dual} we need a lower bound for $\E[\Coal]$.

\emph{Step 1: $\E[\Coal]\ge(M-2)/8$.}  Assume $M>2$.  Let $X,X'$ be independent
walks with initial law $\hat\pi$.  They stay independent with law $\hat\pi$ at
all times.  The probability that they start at the same vertex is
$\sum_v\hat\pi(v)^2\le1/M$.  The rate at which $X$ jumps onto the vertex of
$X'$ is on average
\[
 \sum_v\hat\pi(v)\,\frac1{d_v}\sum_{u\sim v}\hat\pi(u)
 \le\sum_v\hat\pi(v)\,\frac1{d_v}\,\frac{d_v}M=\frac1M,
\]
and the same holds for $X'$ and $X$.  So
\begin{equation}\label{eq:twowalks}
 \P(X\text{ and }X'\text{ have met by time }t)\le\frac{1+2t}M ,
\end{equation}
which is $\frac12$ for $t=(M-2)/4$.  The lineages from $X_0$ and $X'_0$ move as
independent walks until they meet.  Hence $\P(\Coal>t)\ge\frac12$ and
$\E[\Coal]\ge t/2$.

If $M\ge\Lambda^3$ we are done.  From now on $M\le\Lambda^3$.

\emph{Step 2: a test function that lives at high degrees.}  For $y\ge0$ let
\[
 A(y)=\sum_{v:\,\ln d_v\ge y}\frac1{d_v},\qquad
 B(y)=\sum_v\min\Big(\frac1{d_v},e^{-y}\Big).
\]
Then $B$ is continuous and nonincreasing, $B(0)=M$, $B\ge A$, and
\[
 B(y)-A(y)=e^{-y}\,\#\{v:\ln d_v<y\}=-B'(y)
\]
outside the finite set of the numbers $\ln d_v$.  Let $b=\ln(N/(2M))$.  Fewer
than $N/2$ vertices have $d_v<e^b$, since each of them contributes more than
$2M/N$ to $M$.  So $B(b)\ge A(b)\ge\frac N2\cdot\frac1{N-1}\ge\frac12$.

Fix $\eta\in\{\frac12,\frac7{10}\}$.  Cut the interval $[\eta\Lambda,b]$ into
$J=\lc4\ln(2M)\rc$ windows of equal length $\delta+1$.  Since
$b\ge\Lambda-3\ln\Lambda-\ln2$ and $J\le12\ln\Lambda+4$, we have
$\delta\ge c\Lambda/\ln\Lambda$.  In some window $[y_1,y_1+\delta+1]$ we have
$B(y_1+\delta+1)\ge\frac34B(y_1)$.  Otherwise
$M\ge B(\eta\Lambda)>(\frac43)^JB(b)\ge\frac12(\frac43)^J\ge\frac12\cdot2M$,
because $4\ln\frac43>1$ and $2M>1$, a contradiction.  Over the last unit
interval of this window $-B'$ integrates to at most $\frac14B(y_1)$, so there
is $y_2\in[y_1+\delta,y_1+\delta+1]$ with
$B(y_2)-A(y_2)=-B'(y_2)\le\frac14B(y_1)$, and therefore
$A(y_2)\ge\frac12B(y_1)$.  Let
\[
 f(v)=\min\Big(1,\frac{(\ln d_v-y_1)_+}{y_2-y_1}\Big).
\]
Then $\|f\|^2\ge A(y_2)\ge\frac12B(y_1)$.  To bound $\Dir(f)$ write each edge
as $uv$ with $d_u\le d_v$ and put $a_u=\max(\ln d_u,y_1)$.  Then
$0\le f(v)-f(u)\le(\ln d_v-a_u)_+/\delta$, and
\[
 \frac{(\ln d_v-a_u)_+^2}{d_v}\le e^{-a_u}\max_{x\ge1}\frac{(\ln x)^2}x
 =\frac4{e^2}\,e^{-a_u}.
\]
At most $d_u$ edges are assigned to $u$ in this way, so together they
contribute at most $\frac1{d_u}\cdot d_u\cdot\frac{4}{e^2\delta^2}e^{-a_u}
=\frac4{e^2\delta^2}\min(\frac1{d_u},e^{-y_1})$ to $\Dir(f)$.  Summing over $u$
we get $\Dir(f)\le\frac4{e^2\delta^2}B(y_1)$, and
\begin{equation}\label{eq:kappa}
 \frac{\Dir(f)}{\|f\|^2}\le\kappa:=\frac8{e^2\delta^2}
 \le\frac{(\ln\Lambda)^2}{c\,\Lambda^2}.
\end{equation}

\emph{Step 3: two of many lineages stay at high degrees for a long time.}
Let $\mathcal H=\{f>0\}=\{v:\ln d_v>y_1\}$, and let $P_t$ be the semigroup of
the walk killed when it leaves $\mathcal H$.  It is symmetric with respect to
$\pi$, and the Dirichlet form of its generator is $\Dir(f)$ at $f$, because
$f=0$ outside $\mathcal H$.  By the spectral theorem and Jensen's inequality
$\langle f,P_tf\rangle_\pi\ge\|f\|^2e^{-\kappa t}$.  Let $\nu=f\pi/Z$ with
$Z=\sum_vf(v)\pi(v)$.  Since $f\le1$ and $y_1\le b$,
\[
 Z\ge\|f\|^2\ge\tfrac12B(y_1)\ge\tfrac12B(b)\ge\tfrac14,\qquad
 Z\le A(y_1)\le B(y_1)\le2\|f\|^2 .
\]
So a walk with initial law $\nu$ stays in $\mathcal H$ during $[0,t]$ with
probability at least
\[
 \frac{\langle f,P_tf\rangle_\pi}Z\ge\tfrac12e^{-\kappa t}.
\]
Take $n=\lf e^{y_1/3}\rf$ independent walks with initial law $\nu$, and let
$t=(\frac{y_1}3-5)/\kappa$.
\begin{enumerate}[label=(\roman*),itemsep=1pt,topsep=3pt]
\item The number of walks that stay in $\mathcal H$ during $[0,t]$ is binomial
with mean at least $\frac12(e^{y_1/3}-1)e^{5-y_1/3}\ge70$.  So with
probability at least $0.9$ at least two of them do.
\item On $\mathcal H$ we have $\pi<e^{-y_1}$, hence $\nu\le4e^{-y_1}$.  Two
given walks start at the same vertex with probability at most $4e^{-y_1}$, and
at any time one of them jumps onto the vertex of the other, that vertex being
in $\mathcal H$, at rate at most $2e^{-y_1}$.  So the expected number of pairs
that meet in $\mathcal H$ during $[0,t]$ is at most
$\frac{n^2}2(4+2t)e^{-y_1}\le(2+t)e^{-y_1/3}$.  This tends to $0$, since
$y_1\ge\Lambda/2$ and $t\le\Lambda/(3\kappa)=e^2\delta^2\Lambda/24\le\Lambda^3$.
\end{enumerate}
For large $N$, with probability at least $\frac12$, two of the walks stay in
$\mathcal H$ during $[0,t]$ and no two of the $n$ walks meet in $\mathcal H$.
A walk that stays in $\mathcal H$ can meet others only in $\mathcal H$, so
these two walks have met nobody.  If we build the lineages from the $n$
starting points with these walks, as described at the end of
Section~\ref{sec:dual}, the two walks still carry two different lineages at
time $t$.  So $\P(\Coal>t)\ge\frac12$ and
\[
 \E[\Coal]\ge\frac t2\ge\frac\Lambda{14\kappa}\ge\frac{c\Lambda^3}{(\ln\Lambda)^2}.
 \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:neutral}\textup{(a)} for $\Teq$]
By \eqref{eq:identity} we need lower bounds for $\P(\Coal>t\mid Y_t=v)$.  We give
$Y$ the highest rank, so that a lineage that meets $Y$ follows $Y$, and given
the whole path of $Y$ the other lineages are independent walks until they meet
$Y$ or each other.  By reversibility, given $Y_t=v$ the reversed path
$u\mapsto Y_{t-u}$ is a walk that starts at $v$.  A jump of $Y$ onto $x$ is a
jump away from $x$ for the reversed walk.  So, given $Y_t=v$, the expected number
of jumps of $Y$ onto $x$ during $du$ is $\P(Y_u=x\mid Y_t=v)\,\tau_x\,du$, and
$\tau_x\le d_x$.

\emph{Case $M\ge\Lambda^3$.}  Let $X,X'$ be two more walks with initial law
$\hat\pi$, independent of each other and of $Y$.  If no two of the three walks
have met by time $t$, then $\Coal>t$.  For $X$ and $X'$ we use
\eqref{eq:twowalks}.  The same bound holds for $X$ and $Y$ given $Y_t=v$: they
start at the same vertex with probability at most $\max\hat\pi\le1/M$; $X$
jumps onto the vertex of $Y$ at rate
$\sum_x\P(Y_u=x\mid Y_t=v)\frac1{d_x}\sum_{y\sim x}\hat\pi(y)\le\frac1M$; and
$Y$ jumps onto the vertex of $X$ at rate
$\sum_x\P(Y_u=x\mid Y_t=v)\,\tau_x\,\hat\pi(x)\le\frac1M$.  So
$\P(\Coal>t\mid Y_t=v)\ge1-3(1+2t)/M\ge\frac12$ for $t\le(M-6)/12$, and
$\E_v[T\mid\fix]\ge N(M-6)/24$ for every $v$.

\emph{Case $M\le\Lambda^3$.}  Do Step 2 with $\eta=\frac7{10}$, and let $t$ and
the $n$ walks be as in Step 3, independent of $Y$.  Fix $h\in[0,t]$.  For every $v$
take the law of $Y$ conditioned on $Y_h=v$, and let $\P'$ be the mixture of these
laws in which every $v\in V$ has the weight $1/N$.  Since $1/N\le\pi(v)$ and the
reversed path is a walk that starts at $v$, we have
$\P'(Y_u=x)\le\sum_v\pi(v)p_{h-u}(v,x)=\pi(x)$ for every $u\le h$, where $p$ are the
transition probabilities.  In the same way each of the $n$ walks satisfies
$\P(X_u=x)\le4\pi(x)$, because $\nu\le4\pi$.  So under $\P'$ the expected number of meetings of one of these walks with
$Y$ at a vertex of $\mathcal H$ during $[0,h]$ is at most
\[
 4e^{-y_1}+te^{-y_1}+t\sum_{x\in\mathcal H}\frac1{d_x}\,\tau_x\,\frac4{d_x}
 \le(4+t)e^{-y_1}+4tNe^{-2y_1};
\]
the three terms are for a common starting point, for jumps of $X$ onto the
vertex of $Y$ and for jumps of $Y$ onto the vertex of $X$, and we used
$\sum_x\tau_x=N$.  Multiplied by $n\le e^{y_1/3}$ this is at most
$(4+t)N^{-7/15}+4tN^{-1/6}$, which tends to $0$.  Statements (i) and (ii) of
Step 3 hold with $h$ in place of $t$.  So for large $N$, with $\P'$-probability at
least $\frac12$, two of the $n$ walks stay in $\mathcal H$ during $[0,h]$ and
have met neither each other nor any of the other walks nor $Y$.  They carry two
different lineages at time $h$.  Hence
$\frac1N\sum_v\P(\Coal>h\mid Y_h=v)\ge\frac12$ for every $h\le t$, and by
\eqref{eq:identity}
\[
 \Teq(G,1)\ge\frac{Nt}2\ge\frac{cN\Lambda^3}{(\ln\Lambda)^2}.\qedhere
\]
\end{proof}

\subsection{The upper bound}\label{sec:upper}

We prove part (b) of Theorem~\ref{thm:neutral}.  Again we may assume that $N$
is large.

\paragraph{The graph.}  Let $k=\lf\frac18\log_2\Lambda\rf$, let $L$ be the
integer with $2^{L+2}\le N<2^{L+3}$, and let $\ell=\lf L/(k+1)\rf$.  Then
$k\ell\le L-\ell$, and for large $N$ we have $k\ge1$ and $\ell\ge k+3$, so that
$L-k\ell<\ell+k+1\le2\ell$.  Take a rooted tree of \emph{blocks}.  The root
block, which gets most of the vertices, is at level $L$.  A block at level $i\ge1$ has $\chi_i$ children at level
$i-1$, where $\chi_i=2$ if $i\in\{\ell,2\ell,\dots,k\ell\}$ and $\chi_i=1$
otherwise.  A block at level $i<L$ is a clique with $2^i$ vertices, the root
block is a clique with all the remaining vertices, and every block is
completely joined to its parent block and to its child blocks.  There are no
other edges.  (Level $0$ consists of $2^k$ single vertices of degree $2$.  With
$k=0$ we would get essentially $H_N$.  The doublings raise the total mass from
about $\ln N$ to a power of $\ln N$, spread over the levels in such a way that a
lineage above level $0$ is pulled towards level $0$, in the sense that the function
$h$ of Stage 1 decreases along it on average.)

There are at most $2^k$ blocks at each level.  The blocks below the root have
at most $2^L+2^{k+k\ell}\le\frac98\,2^L$ vertices in total, so the root block
has between $\frac{23}8\,2^L$ and $8\cdot2^L$.  Let $q_i$ be the number of
vertices of a block at level $i$ divided by their degree.  Counting neighbours,
\begin{gather*}
 q_0=\tfrac12,\qquad
 q_i=\frac1{3+\chi_i/2-2^{-i}}\in\big[\tfrac14,\tfrac13\big]
 \quad(1\le i\le L-2),\\
 \tfrac1{18}\le q_{L-1}\le\tfrac13,\qquad0.85\le q_L\le1 .
\end{gather*}
So $\frac1{18}\le q_i\le1$ and $q_{i-1}q_i\ge\frac1{72}$ for all $i$.  A lineage
in a block at level $i$ jumps to the parent block at rate $q_{i+1}$ and to each
child block at rate $q_{i-1}$.  So the block of a lineage is a reversible
Markov chain on the tree, with the measure $q_i$ on a block at level $i$ and
the conductance $q_{i-1}q_i$ on an edge between the levels $i-1$ and $i$.  The
total measure is $M\le2^k(L+1)$.

\paragraph{Stage 1: the mean number of lineages falls to $\Lambda^2$.}  Let
$\varrho=\frac32$.  For $1\le i\le L$ let $j$ be the \emph{segment} of $i$:
$j\ell<i\le(j+1)\ell$ with $0\le j<k$, or $j=k$ if $i>k\ell$.  Put
\[
 J_i=\frac{\varrho^j}\ell\Big(1-\frac{i-j\ell}{10\ell}\Big),\qquad
 J_{L+1}=0,\qquad h(0)=1,\qquad h(i)=h(i-1)+\frac{J_i}{q_{i-1}q_i}.
\]
Consider $h$ as a function of the level of a lineage.  Then
$\Lop h(i)=(J_{i+1}-\chi_iJ_i)/q_i$ for $1\le i\le L$, and
$\Lop h(0)=J_1/q_0\le2/\ell$.
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item If $i<L$ is not one of $\ell,\dots,k\ell$, then $i+1$ is in the same
segment, and $J_{i+1}-J_i=-\varrho^j/(10\ell^2)$.
\item If $i=(j+1)\ell$ with $0\le j<k$, then $i$ is the last level of the
segment $j$, the level $i+1$ is in the segment $j+1$, and
$J_{i+1}-2J_i\le\frac{\varrho^j}\ell\big(\frac32-2\cdot\frac9{10}\big)
=-\frac{0.3\,\varrho^j}\ell$.
\item If $i=L$, then $-J_L\le-0.8\,\varrho^k/\ell$, because $L-k\ell<2\ell$.
\item If $i$ is in the segment $j$, then
$h(i)\le1+72\cdot2(1+\varrho+\dots+\varrho^j)\le433\,\varrho^j$.
\end{itemize}
So with $\lambda=1/(4330\,\ell^2)$ we have $\Lop h(i)\le-\lambda h(i)$ for every
$i\ge1$.

Start lineages from all vertices, and let the last one walk on after the last
merger.  Let $K_t$ be the number of lineages at time $t$ and $\Phi_t$ the sum
of $h$ over the vertices that are occupied at time $t$.  A merger lowers $\Phi$
because $h>0$.  At most $2^k$ lineages are at level $0$ at the same time, since
there are only $2^k$ vertices there.  Hence
$\frac d{dt}\E[\Phi_t]\le-\lambda\E[\Phi_t]+2^k(\lambda+\frac2\ell)$, and
because $h\ge1$,
\[
 \E[K_t]\le\E[\Phi_t]\le433\,\varrho^kN\,e^{-\lambda t}
 +2^k\Big(1+\frac2{\lambda\ell}\Big).
\]
For $t\ge t_1:=\frac1\lambda\ln(433\,\varrho^kN)$ this is at most
\begin{equation}\label{eq:stage1}
 K^*:=1+2^k(1+8660\,\ell)\le\Lambda^2,\qquad\text{and}\qquad
 t_1\le C\ell^2\Lambda\le\frac{C\Lambda^3}{(\ln\Lambda)^2},
\end{equation}
since $\ell\le L/(k+1)\le C\Lambda/\ln\Lambda$.

\paragraph{Stage 2: the probability that two walks meet during a time $W_0$.}  Let $w$ be one
of the vertices at level $0$.  Its stationary probability is
$\hat\pi(w)=\frac1{2M}$.  Let $p(t)=\P_w(X_t=w)$ for a walk $X$ that starts
at $w$.
\begin{enumerate}[label=(\roman*),itemsep=2pt,topsep=3pt]
\item \emph{Hitting $w$.}  From any block the mean time to reach $w$ is at most
$M$ times the effective resistance, hence at most $M\cdot72\cdot2L$.  Let $t_0$
be twice the maximum of these times, so that $t_0\le C\,2^k\Lambda^2$.  For
every vertex $x$ and every $t\ge t_0$,
$\P_x(X_t=w)\ge\P_x(w\text{ is hit by time }t)\,\hat\pi(w)\ge\hat\pi(w)/2$.
\item \emph{Returns to $w$.}  We have $p(t)\le10/\sqrt t$ for
$1\le t\le(\ell-1)^2$.  To see this let $g(B)=\P_w(X_t\in B)/q(B)$ for a block
$B$, where $q(B)$ is its measure.  Write $-\mu_j$ and $\phi_j$ for the
eigenvalues and the orthonormal eigenfunctions of the block chain.  Then
\[
 \Dir(g)=\sum_j\mu_je^{-2\mu_jt}\phi_j(w)^2
 \le\frac1{et}\sum_je^{-\mu_jt}\phi_j(w)^2=\frac{g(w)}{et}.
\]
Let $1\le m\le\ell-1$.  The $m+1$ blocks at the levels $0,\dots,m$ above $w$
have a total measure of at least $m/4$, so one of them, say $B'$, has
$g(B')\le4/m$.  The resistance between $w$ and $B'$ is at most $16m$.  Hence
$g(w)\le\frac4m+\sqrt{16m\,\Dir(g)}\le\frac4m+\sqrt{6m\,g(w)/t}$.  Take
$m=\lc\sqrt t\rc\le2\sqrt t$ and put $z=g(w)\sqrt t$.  Then
$z\le4+\sqrt{12z}$, so $z\le20$ and $p(t)=\frac12g(w)\le10/\sqrt t$.

Since $p$ is nonincreasing, it follows that
$\int_0^{\ell^2}p(t)^2\,dt\le C\ln\ell$.
\item \emph{Meeting at $w$.}  Let $X,X'$ be independent walks that start at any
two vertices.  They are both at $w$ at some moment of $[t_0,t_0+\ell^2]$ with
probability at least $\sigma:=c/(4^kk^2\ln\Lambda)$.  Indeed, let $Z$ be the
time during this interval at which both are at $w$.  By (i),
$\E[Z]\ge\ell^2\hat\pi(w)^2/4=\ell^2/(16M^2)$.  By the strong Markov property
at the first such moment, $\E[Z]$ is at most the probability in question times
$\int_0^{\ell^2}p(t)^2\,dt$.  Finally $M\le2^k(L+1)\le2^k(k+2)\ell$.
\end{enumerate}
Put $W_0=t_0+\ell^2$.

\paragraph{Stage 3: conditioning on $Y_t=v$.}  By \eqref{eq:identity} it
remains to bound $\P(\Coal>t\mid Y_t=v)$ for every $v$.

\emph{Mixing.}  There is $t_\infty\le C\,2^k\Lambda^2\ln\Lambda$ such that the
transition probabilities $p_t(x,v)$ of a lineage satisfy
\begin{equation}\label{eq:mixing}
 \tfrac12\,\hat\pi(v)\le p_t(x,v)\le\tfrac32\,\hat\pi(v)\qquad
 \text{for all }t\ge t_\infty\text{ and all vertices }x,v .
\end{equation}
For the block chain, let $\mu_1$ be the spectral gap.  By the eigentime
identity $1/\mu_1$ is at most the largest mean hitting time, so
$1/\mu_1\le C\,2^k\Lambda^2$.  The probability of being in the block $B'$ at
time $t$ differs from the stationary one by a relative error of at most
$e^{-\mu_1t}M/\min q\le18Me^{-\mu_1t}$, which is at most $\frac14$ for
$t\ge C\,2^k\Lambda^2\ln\Lambda$.  Now consider the position inside the block.  A
lineage jumps to each other vertex of its own block $B$ at rate $1/d$, where
$d$ is the degree of the vertices of $B$.  Add empty jumps at rate $1/d$.  Then
at rate $q(B)\ge\frac1{18}$ it is put on a uniformly random vertex of its
block, and whenever it changes the block it is put on a uniformly random vertex
of the new one.  The uniform positions that are drawn in this way do not influence
the sequence of blocks.  So after the first draw the vertex is uniformly distributed
in the current block, given the blocks.  Therefore
$|p_t(x,v)-\P_x(X_t\in B')/|B'||\le e^{-t/18}$ for $v\in B'$.  Since
$\hat\pi(v)=\frac{q(B')}M\cdot\frac1{|B'|}$ and
$1/\hat\pi(v)=Md_v\le N^2$, this error is at most $\frac14\hat\pi(v)$ if
$t\ge18(2\Lambda+2)$.

\emph{Meeting $Y$.}  Let $u+W_0+t_\infty\le t$.  Given $Y_t=v$ and the path of
$Y$ up to time $u$, the law of $Y$ on $[u,u+W_0]$ has, with respect to a free
walk from $Y_u$, the density
\[
 \frac{p_{t-u-W_0}(Y_{u+W_0},v)}{p_{t-u}(Y_u,v)}\ge\frac{1/2}{3/2}=\frac13 .
\]
So by (iii), a walk that is independent of $Y$ meets $Y$ during $[u,u+W_0]$
with probability at least $\sigma/3$, given $Y_t=v$ and any past of both walks
up to time $u$.

\emph{Construction.}  Run coalescing lineages $\zeta(x)$, one from every vertex
$x$, and independently of them a walk $Y$ with initial law $\hat\pi$.  Let
$\xi_s(x)=\zeta_s(x)$ until $\zeta(x)$ meets $Y$, and $\xi_s(x)=Y_s$ from then
on; we say that $x$ is \emph{attached} once $\zeta(x)$ has met $Y$.  We claim
that the $\xi(x)$ together with $Y$ have the law of the lineages in
\eqref{eq:identity}, with $Y$ as the marked one.  Given the past, the labels
$x$ that are not attached and sit at the same vertex $u$ jump together, to each
neighbour $w$ of $u$ at rate $1/d_w$, independently of the labels at the other
vertices and of $Y$; when they meet $Y$, whoever jumps, they are all attached,
and attached labels follow $Y$.  The path $\zeta(x)$ of an attached label runs
on unseen.  If it shares a vertex with labels that are not attached, this does
not change the jump rates of that vertex, and the jumps that move only unseen
paths change nothing for the $\xi(x)$.  This proves the claim.  So all lineages
have coalesced by time $t$ if every path $\zeta(x)$ has met $Y$ by time $t$.

\emph{Conclusion.}  Let $t\ge2\max(t_1,t_\infty)$, and let $K_{t/2}$ be the
number of different $\zeta_{t/2}(x)$.  It is independent of $Y$, and
$\E[K_{t/2}]\le K^*$ by \eqref{eq:stage1}.  Choose for each vertex that is
occupied by the $\zeta$ at time $t/2$ one label $x$ there, depending on the
past only.  Its path is from then on a walk independent of $Y$.  It misses $Y$
during $[t/2,t]$ with probability at most $(1-\sigma/3)^{m(t)}$, where
$m(t)=\lf(t/2-t_\infty)/W_0\rf$ is the number of disjoint intervals of length
$W_0$ that fit between $t/2$ and $t-t_\infty$.  By the union bound
\[
 \P(\Coal>t\mid Y_t=v)\le K^*\Big(1-\frac\sigma3\Big)^{m(t)} .
\]
Integrating the minimum of $1$ and this bound we get
\[
 \int_0^\infty\P(\Coal>t\mid Y_t=v)\,dt\le2t_1+4t_\infty
 +\frac{CW_0}\sigma\,(1+\ln K^*)\le\frac{C\Lambda^3}{(\ln\Lambda)^2},
\]
because $t_\infty$ and $\frac{W_0}\sigma\ln K^*$ are at most
$C\,8^k(\ln\Lambda)^4\Lambda^2\le\Lambda^{2.4}$ for large $N$, as
$8^k\le\Lambda^{3/8}$.  By \eqref{eq:identity} this proves
Theorem~\ref{thm:neutral}(b).\qed

\begin{remark}\label{rem:doubling}
Theorem~\ref{thm:neutral} says nothing about constants.  The graph above has a
doubling level only if $\ln N\ge256$.  In simulations the variant with $k=1$ needs about
$2$ per cent fewer steps than the one with $k=0$ at $N=2^{14}$, and about $7$ per cent fewer at
$N=2^{19}$.
\end{remark}

\subsection{Speed and amplification}\label{sec:speed}

For $u\ne v$ let $m_{uv}$ be the mean time until the lineages from $u$ and $v$
meet, at $r=1$.

\begin{proof}[Proof of Proposition~\ref{prop:speed}]
We first show that
\begin{equation}\label{eq:slope}
 \rho_G'(1)=\frac1{MN}\sum_{(u,v):\,u\sim v}\frac{m_{uv}}{d_ud_v},
\end{equation}
where the sum is over ordered pairs.  This is a special case of a formula of
Allen et al.\ \cite{ASSSKHG21} for the fixation probability under weak
selection; we give the proof because we need its last step.  Let $r=1+s$.  By
the proof of Lemma~\ref{lem:phi} the drift of $\varphi(X_t)$ in continuous time
is $s\,\beta(X_t)$, where $\beta(X)=\sum\frac1{d_ud_v}$ over the edges $uv$ with
$u\in X$ and $v\notin X$.  By optional stopping
\[
 M\,\P_v(\fix)=\frac1{d_v}+s\,\E_v\int_0^\infty\beta(X_t)\,dt .
\]
The generator on the finitely many transient states depends continuously on $s$ and is
invertible at $s=0$, so the expected integral on the right is a continuous function of
$s$ at $s=0$.  So $M\frac d{dr}\P_v(\fix)$ at $r=1$ is $\E_v\int_0^\infty\beta(X_t)dt$
at $r=1$.  Now sum over $v$.  At $r=1$, if the process starts from $\{v\}$,
the event $x\in X_t$ is the event that the lineage from $x$ is at $v$ at time
$t$, when we follow the arrows of $[0,t]$ backwards.  Therefore
$\sum_v\P_v(x\in X_t,\,y\notin X_t)$ is the probability that the lineages from
$x$ and $y$ have not met by time $t$.  Integrating over $t$ and summing over
the ordered pairs of neighbours we get \eqref{eq:slope}.

Let $D_t$ be the set of ordered pairs $(x,y)$ of neighbours whose lineages have
not met by time $t$, in the system of all lineages.  Then \eqref{eq:slope} says
that
\[
 MN\rho_G'(1)=\E\int_0^\infty\sum_{(x,y)\in D_t}\frac1{d_xd_y}\,dt .
\]
The integrand is $0$ for $t>\Coal$.  It is never larger than
$\sum_{(x,y):\,x\sim y}\frac12\big(\frac1{d_x^2}+\frac1{d_y^2}\big)
=\sum_x\frac{d_x}{d_x^2}=M$.  Hence $N\rho_G'(1)\le\E[\Coal]=\Tcon(G,1)/N$.
\end{proof}

For death--Birth updating Correia \cite[Theorem~1.1(iii)]{Cor26c} found a lower bound
of this kind for the neutral absorption time.  I did not find Proposition~\ref{prop:speed}
in the literature.  Together with Theorem~\ref{thm:neutral}(b) it shows that a
suppressor of weak selection can have $\rho_G'(1)$ as small as
$O\big((\ln N)^3/(N(\ln\ln N)^2)\big)$.

\paragraph{Evidence for Conjecture~\ref{conj:speed}.}  Let
$R(G)=\Tcon(G,1)/(2N(N-1)\rho'_G(1))$, so that $R(K_N)=1$.
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item Every connected regular graph has the same fixation probability as $K_N$, so
$\rho'_G(1)=\frac{N-1}{2N}$, and the conjecture holds for regular graphs by
Theorem~\ref{thm:regular}.
\item It holds for complete bipartite graphs, for example stars, and for complete
graphs minus a matching.  We prove this in Appendix~\ref{sec:families}.
\item It holds for all graphs with at most ten vertices, by
Proposition~\ref{prop:ten}.  The smallest value of $R(G)$ for $G\ne K_N$ is
$\frac{105}{64}$ at $N=3$ (the path) and $\frac{10}9$ at $N=4$ (the cycle).  For
$5\le N\le10$ it belongs to $K_N$ minus an edge and is about $1.0708$, $1.0353$,
$1.0200$, $1.0124$, $1.0082$ and $1.0057$.  The program of
Proposition~\ref{prop:ten} proves this too: for each $N$ the upper bound for this
graph is below the value $2$ or $1.05$ at which we stop early, and below the lower
bounds for all other graphs that we followed up to $k=N$.
\item In numerical searches over graphs with up to $200$ vertices that consist of
three, four or five classes of equivalent vertices we found no value below $1$.
(The programs for these searches are not published.)
\end{itemize}
A natural variant of the conjecture is false.  The mean time $\E[\Coal]$ can be
smaller than twice the mean meeting time of two independent lineages with the
law $\hat\pi$; for the path with three vertices the ratio is $175/176$.

The inequality in the conjecture is a special case of a more general one, which also
seems to hold.  Let $(q_{vu})$ be the rates of an irreducible Markov chain
on $n$ states, $\Lambda_q=\sum_{v\ne u}q_{vu}$ the total rate, $\hat\pi$ its
stationary distribution, $m_{uv}$ the mean meeting time of two independent
copies and $\Coal$ the coalescence time of $n$ copies, one from each state.  In all
our numerical minimizations for $n=3,4,5$, over general, over reversible and
over symmetric rates (these programs are not published either),
\begin{equation}\label{eq:general}
 \Lambda_q\,\E[\Coal]\ge2(n-1)\sum_{v\ne u}\hat\pi(v)\,q_{vu}\,m_{uv}
\end{equation}
was satisfied, and within the numerical accuracy there was equality for the
complete graph with equal rates and for some other rates.  With $q_{vu}=1/d_u$ for
$u\sim v$ and $q_{vu}=0$ otherwise this is the inequality of
Conjecture~\ref{conj:speed}.  For symmetric rates the sum on the right is
$\frac{n-1}2$.  So then \eqref{eq:general} says that the mean number of events
until coalescence is at least $(n-1)^2$, where every ring of one of the clocks with
the rates $q_{vu}$ counts, also if no copy is at $v$.  When all edges of a graph have
the same rate, this would follow from the conjecture of Haslegrave and Puljiz
\cite{HP17} that $K_n$ is the fastest graph in their process: take the case without
bias, and let the number of strategies tend to infinity, so that all vertices start
with different ones.

\section{The absorption time}\label{sec:unc}

We prove Theorem~\ref{thm:unc}.  The bound for $K_N$ is \eqref{eq:KNunc}.  For
the lower bound for all graphs start with one mutant at $v$.  In one step the
state changes if $v$ reproduces, or if a neighbour reproduces onto $v$, with
total probability $(r+\tau_v)/F$, where $F=N+r-1\ge N$.  So the first change
takes at least $N/(r+\tau_v)$ steps on average.  The mean of $\tau_v$ over all
vertices is $1$, and $\Tunc(G,r)\ge N/(r+1)$ by Jensen's inequality.

It remains to construct fast graphs.  We first bound the absorption time of any
graph that has a function $h$ of a certain kind, and then we construct graphs with
such functions.  For a function $f$ of the state we call $\Gen f(X)$ the
\emph{drift} of $f$ at $X$.

\subsection{A general bound}

Let $\varphi(S)=\sum_{v\in S}1/d_v$ as in Lemma~\ref{lem:phi}, and $M=\varphi(V)$.

\begin{proposition}\label{prop:root}
Let $G$ be a connected graph with $N\ge2$ vertices and let $r_0\ge1$.  Let $R$ be a
nonempty set of vertices and $h:V\to[1,H]$ a function with $h=H$ on $R$.  Suppose that
there are $\kappa,D>0$ such that
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=3pt]
\item $(\Lop_{r_0}h)(v)\le-\kappa h(v)$ for all $v\notin R$;
\item $h(V\setminus R)\le h(R)$;
\item for every state $X$ that contains a vertex of $R$ but not all of $R$ there are
adjacent vertices $u\in X$ and $v\notin X$ with $d_u,d_v\le D$.
\end{enumerate}
Let $\beta=2r_0/\kappa$.  Then for all $1\le r\le r_0$
\begin{equation}\label{eq:root}
 \Tunc(G,r)\le\beta\sum_{v\in V}\ln(1+h(v))
 +(\beta+1)\,\frac{r_0D^3}2\cdot\frac{M^2}H\,h(V) .
\end{equation}
\end{proposition}

\begin{proof}
For a state $X$ with complement $Y$ let
\[
 S(X)=\min\{h(X),h(Y)\},\qquad
 P(X)=\min\Big\{\frac{M^2}H\,h(X),\;M^2-\varphi(X)^2\Big\},
\]
\[
 f(X)=\beta\ln(1+S(X))+\Gamma P(X),\qquad \Gamma=(\beta+1)\,\frac{r_0D^3}2 .
\]
Then $S\ge0$ and $P\ge0$.  We show that
\begin{equation}\label{eq:drop}
 \Gen f(X)\le-r_0\qquad\text{for every state }X\ne\emptyset,V .
\end{equation}
In one step from $X$ the mean change of $f$ is $\Gen f(X)/F(X)$, and
$F(X)\le r_0N$.  So \eqref{eq:drop} means that $Nf(X)$ decreases by at least $1$ on
average in every step before absorption.  As $f\ge0$, it follows that
$\E_X[T]\le Nf(X)$.  Now $S(\{v\})\le h(v)$ and $P(\{v\})\le M^2h(v)/H$, and
$\Tunc(G,r)$ is the mean of $\E_v[T]$ over the $N$ vertices, so \eqref{eq:root}
follows.

For \eqref{eq:drop} we use three facts.

\emph{(1)}  If $f_1\le f_2$ for all states and $f_1(X)=f_2(X)$, then
$\Gen f_1(X)\le\Gen f_2(X)$.

\emph{(2)}  At a state $X\ne\emptyset,V$ let $Z$ be one of the two sets $X$, $Y$ with
$S(X)=h(Z)$, and read $h(Z)$ as a function of the state, $h(X)$ or $h(Y)$ accordingly.  By
(1), and since
$\ln(1+b)-\ln(1+a)\le\frac{b-a}{1+a}$, the drift of $\ln(1+S)$ is at most the drift of
$h(Z)$ divided by $1+h(Z)$.  By Lemma~\ref{lem:linear} the drift of $h(Z)$ is at most
$\sum_{u\in Z}(\Lop_{r_0}h)(u)$, because $\Lop_rh$ increases with $r$.  Here the terms
with $u\notin R$ are at most $-\kappa h(u)$ by (i), and the terms with $u\in R$ are at
most $r_0H=r_0h(u)$, because $h\le H$.  Since $h(Z)\ge1$, we get
\[
 \Gen[\ln(1+S)](X)\le-\frac\kappa2\ \text{ if }Z\cap R=\emptyset,\qquad
 \Gen[\ln(1+S)](X)\le r_0\ \text{ in any case.}
\]

\emph{(3)}  Let $uv$ be an edge with $u\in X$ and $v\notin X$.  Its contribution to
the drift of $\varphi(X)^2$ is
\[
 \frac r{d_u}\Big[\Big(\varphi+\frac1{d_v}\Big)^2-\varphi^2\Big]
 +\frac1{d_v}\Big[\Big(\varphi-\frac1{d_u}\Big)^2-\varphi^2\Big]
 =\frac{2(r-1)\varphi}{d_ud_v}+\frac r{d_ud_v^2}+\frac1{d_vd_u^2}\ge0 ,
\]
where $\varphi=\varphi(X)$.  So the drift of $M^2-\varphi(X)^2$ is never positive, and it
is at most $-2/D^3$ if there is an edge as in (iii).

Now we go through the states.

\emph{$X$ contains no vertex of $R$.}  Then $h(X)\le h(V\setminus R)\le h(R)\le h(Y)$, so
we can take $Z=X$, and the drift of $\beta\ln(1+S)$ is at most $-\beta\kappa/2=-r_0$.  By
(1) the drift of $P$ is at most that of $M^2h(X)/H$ or at most that of $M^2-\varphi(X)^2$,
whichever of the two functions is smaller at $X$.  The drift of $h(X)$ is at most
$-\kappa h(X)$, as we saw in (2), and the other one is not positive by (3).

\emph{$X$ contains $R$.}  Then $h(Y)\le h(V\setminus R)\le h(R)\le h(X)$, so we can take
$Z=Y$, and the drift of $\beta\ln(1+S)$ is at most $-r_0$ again.  Moreover $h(X)\ge H$,
hence $P(X)=M^2-\varphi(X)^2$, and the drift of $P$ is not positive by (1) and (3).

\emph{$X$ contains some vertices of $R$, but not all.}  The drift of $\beta\ln(1+S)$ is at
most $\beta r_0$ by (2).  Again $h(X)\ge H$ and $P(X)=M^2-\varphi(X)^2$, and by (1), (3)
and (iii) the drift of $\Gamma P$ is at most $-2\Gamma/D^3=-(\beta+1)r_0$.  The sum is at
most $-r_0$.
\end{proof}

With $R=V$, $h=1$, $H=\kappa=1$ and $D=N$ the conditions are satisfied for every connected
graph, and we see that $\Tunc(G,r)$ is bounded by a number that depends only on $N$ and
$r_0$.  So we only need to construct graphs for large $N$.

\subsection{The graph}

We may take $r_0$ to be an integer.  Let
\[
 q=64\,r_0^2,\quad A=q^2,\quad B=Aq=q^3,\quad w=4r_0(A+2),\quad
 \kappa=\frac1{2(A+2)},\quad m_0=(A+3)(r_0w+1) .
\]
Then $w^2\le16r_0^2\cdot4A^2=AB$.  For integers $L\ge2$, $m\ge m_0$ and $z$ with
\begin{equation}\label{eq:sink}
 AB^{L-1}\le z\le(A+2)B^{L-1}
\end{equation}
let $n=q^{L-1}m$, take a set $V_0$ of $z$ vertices and disjoint copies $V_1,\dots,V_L$
of the sets
\[
 \{0,\dots,n-1\}\times\{1,\dots,A^{L-i}\}\qquad(1\le i\le L),
\]
and call $p$ the \emph{position} of a vertex $(p,k)\in V_i$.  The edges are as follows.
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item For $2\le i\le L$ a vertex of $V_i$ with position $p$ and a vertex of $V_{i-1}$ with
position $p'$ are adjacent if $\lf p/q^{L-i}\rf=\lf p'/q^{L-i}\rf$.
\item Every vertex of $V_1$ is adjacent to every vertex of $V_0$.
\item $V_L$ has one vertex for every position.  It is a path: the positions $p$ and $p+1$ are
adjacent.
\end{itemize}
The set $V_L$ is the root, $V_1$ is the bulk, and $V_0$ is the layer beyond the bulk that
Section~\ref{sec:idea} describes; we call it the \emph{sink}.  Let $2\le i\le L$.  Since
$q^{L-i}$ divides $n$, a vertex of $V_i$ has $q^{L-i}A^{L-i+1}=AB^{L-i}$ neighbours in
$V_{i-1}$, and a vertex of $V_{i-1}$ has $q^{L-i}A^{L-i}=B^{L-i}$ neighbours in $V_i$.
In particular every vertex of $V_i$ has a neighbour in $V_{i-1}$.  Every vertex of $V_1$ is
adjacent to all of $V_0$, so the graph is connected.  The degrees are
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item at most $A+2$ in $V_L$,
\item $AB^{L-i}+B^{L-i-1}\le(A+1)B^{L-i}$ in $V_i$ for $2\le i\le L-1$,
\item $z+B^{L-2}\le(A+3)B^{L-1}$ in $V_1$,
\item $|V_1|=nA^{L-1}=mB^{L-1}$ in $V_0$.
\end{itemize}

We apply Proposition~\ref{prop:root} with $R=V_L$, with $h=w^i$ on $V_i$, $H=w^L$ and
$D=A+2$.

\emph{Condition \textup{(i)}.}  Let $v\in V_i$ with $1\le i\le L-1$.  It has $B^{L-i-1}$
neighbours in $V_{i+1}$ and at least $AB^{L-i}$ neighbours in $V_{i-1}$, for $i=1$ by
\eqref{eq:sink}.  So the mean of $h$ over its neighbours is at most
$w^{i-1}+w^{i+1}/(AB)\le2w^{i-1}$, and $r_0$ times this is at most
$2r_0w^i/w=\kappa h(v)$.  The neighbours in $V_{i+1}$ have degrees of at most
$(A+2)B^{L-i-1}$, so they alone contribute at least $\frac1{A+2}=2\kappa$ to $\tau_v$.
Hence $(\Lop_{r_0}h)(v)\le\kappa h(v)-2\kappa h(v)=-\kappa h(v)$.  For $v\in V_0$ all
$mB^{L-1}$ neighbours are in $V_1$, so $\tau_v\ge\frac m{A+3}\ge r_0w+1$, and
$(\Lop_{r_0}h)(v)\le r_0w-(r_0w+1)=-1\le-\kappa h(v)$.

\emph{Condition \textup{(ii)}.}  We have $A/w\le\frac14$, and
$z\le(A+2)B^{L-1}\le mB^{L-1}=nA^{L-1}\le\frac14nw^L$.  So
\[
 h(V\setminus V_L)=z+\sum_{i=1}^{L-1}nA^{L-i}w^i
 \le nw^L\Big(\frac14+\sum_{j\ge1}4^{-j}\Big)\le nw^L=h(V_L).
\]

\emph{Condition \textup{(iii)}} holds because $V_L$ is a path of vertices with degrees of at
most $A+2$.

\emph{The sums in \eqref{eq:root}.}  Since $1+w^i\le(1+w)^i$ for $i\ge1$ and
$|V_i|=A^{1-i}|V_1|$,
\[
 \sum_v\ln(1+h(v))\le\ln(1+w)\Big(|V_0|+|V_1|\sum_{i\ge1}iA^{1-i}\Big)\le4N\ln(1+w).
\]
Furthermore the degrees in $V_i$ are at least $AB^{L-i}$ for $1\le i\le L$, so
\[
 M\le\sum_{i=1}^L\frac{nA^{L-i}}{AB^{L-i}}+\frac z{mB^{L-1}}
 \le\frac nA\sum_{j\ge0}q^{-j}+\frac{A+2}m\le2n ,
\]
and $h(V)\le2nw^L$ by (ii).  Therefore, by the choice $A=q^2$,
\[
 \frac{M^2}H\,h(V)\le8n^3=8m^3q^{3(L-1)}=8m^2\cdot mB^{L-1}=8m^2\,|V_1|\le8m^2N .
\]
With $\beta=4r_0(A+2)$ Proposition~\ref{prop:root} gives for all $1\le r\le r_0$
\begin{equation}\label{eq:CN}
 \Tunc(G,r)\le\Big[16\,r_0(A+2)\ln(1+w)+4\,(4r_0(A+2)+1)\,r_0(A+2)^3\,m^2\Big]N .
\end{equation}

\emph{All large $N$.}  It remains to choose $L$, $m$ and $z$ so that the graph has $N$
vertices and $m$ is bounded.  Let $c=A+2m_0$ and $N\ge cB$, and take $L\ge2$ with
$cB^{L-1}\le N<cB^L$.  There are $mK$ vertices outside $V_0$, where
$K=q^{L-1}\sum_{j=0}^{L-1}A^j$, and $B^{L-1}\le K\le2B^{L-1}$.  Let
\[
 m=\Big\lf\frac{N-AB^{L-1}}K\Big\rf,\qquad z=N-mK .
\]
Then $AB^{L-1}\le z\le AB^{L-1}+K$, which gives \eqref{eq:sink}.  We have $m\ge m_0$, because
$N-AB^{L-1}\ge2m_0B^{L-1}\ge m_0K$, and $m\le N/K<cB$.  So the number in brackets in
\eqref{eq:CN} is bounded by a constant that depends only on $r_0$.  This completes the proof
of Theorem~\ref{thm:unc}.\qed

\begin{remark}\label{rem:allr}
By \eqref{eq:KNunc} and \eqref{eq:CN}, for every $r_0\ge1$ and every $\eps>0$ there is $N_0$
such that for every $N\ge N_0$ one connected graph $G$ on $N$ vertices satisfies
$\Tunc(G,r)<\eps\,\Tunc(K_N,r)$ for all $1\le r\le r_0$ at once.
\end{remark}

\section{The conditional time for \texorpdfstring{$r$}{r} close to
\texorpdfstring{$1$}{1}}\label{sec:near}

We prove Theorem~\ref{thm:near}.  Now $s=r-1>0$ is fixed and small, $A$ is a
large constant, $s\le1/A$, and $N\to\infty$.

\subsection{The graph}

Let $q\ge1024$ be a perfect square, $A\ge4\sqrt q$ an integer, and
\[
 B=Aq,\quad w=A\sqrt q,\quad Q=A^2,\quad\kappa=\frac1{8A},\quad
 \zeta=\frac s4 ,
\]
so that $w^2=AB$, $w\ge32A$ and $Q\ge4w$.  A further integer
$\beta\ge32/\zeta$ will be chosen later, depending on $s$ and $A$ only.  An
even integer $u\ge2$ and an integer $L\ge4$ will grow with $N$.

The root $V_L$ is the graph $K_m\,\square\,K_m$ with $m=1+\frac32Au$ (two
vertices of an $m\times m$ grid are adjacent if they are in the same row or in
the same column).  It has $n:=m^2$ vertices, the degree $k=2(m-1)=3Au$, and
the adjacency eigenvalues $2(m-1)$, $m-2$ and $-2$.  So for $S\subseteq V_L$ the
number of edges between $S$ and $V_L\setminus S$ is at least
\begin{equation}\label{eq:rook}
 \frac{m\,|S|\,|V_L\setminus S|}n\ge\frac k4\min(|S|,|V_L\setminus S|).
\end{equation}
The other layers have the sizes $|V_i|=A^{L-i}n$ for $1\le i\le L-1$ and
$|V_0|=|V_1|/Q$.  Let
\[
 U_{L-1}=u,\ \ U_{L-2}=\beta u,\ \ U_{i-1}=BU_i\ (2\le i\le L-2),\ \
 D_{i+1}=AU_i\ (1\le i\le L-1),\ \ D_1=ABU_1 .
\]
Consecutive layers are joined by bipartite graphs, in which a vertex of $V_i$ has
$U_i$ neighbours in $V_{i+1}$ for $1\le i\le L-1$ and $D_i$ neighbours in $V_{i-1}$
for $1\le i\le L$, and a vertex of $V_0$ has $QD_1$ neighbours in $V_1$.  There are no
other edges.  The numbers of edges match.  Such bipartite graphs exist (for instance
cyclic ones) if no degree is larger than the opposite side.  The strongest condition is
$D_1\le|V_0|$, that is $n\ge A^2\beta uq^{L-2}$, and since
$n\ge\frac94A^2u^2$ it is enough that $u\ge u_0(L):=2\lc\frac29\beta q^{L-2}\rc$.

The degrees are $4Au$ in the root, $A\beta u+u$ in $V_{L-1}$, $(AB+1)U_i$ in
$V_i$ for $1\le i\le L-2$, and $QD_1$ in $V_0$.

\emph{All large $N$.}  The graph has $C_Ln(u)$ vertices, where
$C_L=A^{L-3}+\frac{A^L-1}{A-1}$ and $n(u)=(1+\frac32Au)^2$.  Given $N$, take
the largest $L\ge4$ with $C_Ln(u_0(L))\le N$, then the largest even $u$ with
$C_Ln(u)\le N$.  To reach $N$ vertices we choose as many different vertices of $V_1$ as
are missing and add for each of them a \emph{clone}, a new vertex with the same
neighbours, not joined to the original.  By the choice of $L$ we have
$c\,q^{L}\le u\le C\,q^L$ with constants that depend on $s,A,q,\beta$.  So the
number of clones, at most $C_L(n(u+2)-n(u))=O(C_Ln(u)/u)$, is smaller than
$|V_1|$ for large $N$, and there are enough vertices to choose from.  From now on $V_1$
includes the clones.  Only the degrees in $V_0$ and $V_2$ change, and at most by a
factor $2$.  Moreover $\ln n=2L\ln q+O(1)$ and
$\ln N=L(\ln A+2\ln q)+O(1)$.  Hence, as $N\to\infty$ with $s,A,q,\beta$ fixed,
\begin{equation}\label{eq:gamma}
 \frac{\ln n}{\ln N}\to\gamma:=\frac{2\ln q}{\ln A+2\ln q},
\end{equation}
and for fixed $q$ the number $\gamma$ is small if $A$ is large.

\emph{Temperatures.}  With the actual degrees, a vertex of $V_i$ has a
temperature of at least $\frac1{4A}$ from its neighbours in $V_{i+1}$ alone,
for $1\le i\le L-1$.  Indeed this part of the temperature is at least
$\frac B{2(AB+1)}$ for $i=1$, it is $\frac B{AB+1}$ for $2\le i\le L-3$ and
$\frac\beta{A\beta+1}$ for $i=L-2\ge2$, and it is $\frac u{4Au}$ for $i=L-1$.  A
vertex of the root has the temperature $\frac34+\frac A{A\beta+1}<1$.

\subsection{Drift}

Let $h(v)=w^i$ for $v\in V_i$, $0\le i\le L-1$, and $h(v)=h_L:=w^{L-1}/\zeta$
for $v\in V_L$.

\begin{lemma}\label{lem:drift3}
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=3pt]
\item $(\Lop_{\hat r}h)(v)\le-\kappa h(v)$ for all
$v\in V_0\cup\dots\cup V_{L-1}$ and every $\hat r\in[1,2]$.  Here $\hat r$ is a
separate variable; the graph and $h$ are those that belong to the fixed $s$.
\item Let $Y$ be the set of residents.  If $|Y\cap V_L|\le n/2$ and $s\le1/A$,
then $\Gen[h(Y)]\le-\frac s8h(Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $v\in V_i$ with $1\le i\le L-2$.  It has at least $w^2U_i$ neighbours
in $V_{i-1}$ and $U_i$ in $V_{i+1}$, so $\hat r$ times the mean of $h$ over its
neighbours is at most $2(w^{i-1}+w^{i+1}/w^2)=4w^{i-1}\le w^i/(8A)$.  For
$i=L-1$ it is
\[
 \frac{\hat r(A\beta u\,w^{L-2}+u\,h_L)}{A\beta u+u}
 \le2w^{L-1}\Big(\frac1w+\frac1{\zeta A\beta}\Big)\le\frac{w^{L-1}}{8A} .
\]
In both cases the temperature is at least $\frac1{4A}$.  For $v\in V_0$ the
temperature is at least $QD_1/(D_1+U_1)=Qw^2/(w^2+1)$, and
$2w-Qw^2/(w^2+1)\le-1.9w$.

(b) We use Lemma~\ref{lem:linear}(b).  For the residents outside the root (a)
with $\hat r=1$ gives at most $-\kappa h\le-\frac s8h$.  For $v\in V_L$ the terms
from the neighbours in the root cancel, and
\[
 (\Lop_1h)(v)=\frac{Au\,w^{L-1}}{4Au}-h_L\frac{Au}{A\beta u+u}
 \le\frac{\zeta h_L}4=\frac{s\,h_L}{16} .
\]
By \eqref{eq:rook} the selection term, summed over $Y\cap V_L$, is at least
$s\,h_L\cdot\frac k4|Y\cap V_L|\cdot\frac1{4Au}=\frac{3s}{16}h_L|Y\cap V_L|$.
\end{proof}

\subsection{The number of mutants in the root}

Let $x=|X\cap V_L|$, and let $e$ be the number of edges between $X\cap V_L$ and
$V_L\setminus X$ divided by $4Au$.  By \eqref{eq:rook},
$e\ge\frac3{16}\min(x,n-x)$.  The number $x$ goes up at a rate of at least
$(1+s)e$, and it goes down at a rate of at most
$e+x\frac{Au}{A\beta u+u}\le e+\frac x\beta\le e+\frac{sx}{128}$.  For
$1\le x\le\frac34n$ we have $\min(x,n-x)\ge\frac x3$, so $e\ge\frac x{16}$ and
the down-rate is at most $(1+\frac s8)e$.  Put
$r'=(1+s)/(1+\frac s8)>1$.  It follows that
\begin{equation}\label{eq:rprime}
 (r')^{-x}\text{ is a supermartingale while }1\le x\le\tfrac34n .
\end{equation}
Let $K$ be a large constant that depends on $s$ and $A$ only.  From $x\ge1$ the
number $x$ reaches $K$ before $0$ with probability at least
$p_1:=1-\frac1{r'}=\frac{7s}{8(1+s)}$.  (We say that $x$ reaches $K$ when
$x\ge K$, which includes time zero.)

Let $K_0=\lc20/s\rc$.  Using $\ln(1+z)\ge z-\frac{z^2}2$ and
$\ln(1-z)\ge-z-z^2$ for $0\le z\le\frac12$ we get, for $K_0\le x<\frac34n$,
\[
 \Gen[\ln x]\ge\frac ex\Big[(1+s)\Big(1-\frac1{2x}\Big)
 -\Big(1+\frac s8\Big)\Big(1+\frac1x\Big)\Big]\ge0.79\,s\,\frac ex .
\]
This is at least $\frac s7$ for $x\le\frac n2$, where $\frac ex\ge\frac3{16}$,
and at least $\frac s{21}$ for $\frac n2<x<\frac34n$, where
$\frac ex\ge\frac1{16}$.  Let $f(x)=\ln x$ for $x\le\frac n2$ and
$f(x)=\ln\frac n2+3\ln\frac{2x}n$ for $x>\frac n2$.  As a function of $\ln x$
this is convex with the slopes $1$ and $3$, so $\Gen[f(x)]\ge\frac s7$ for
$K_0\le x<\frac34n$.  Also $f(x)\le\ln n+1$ for $x\le\frac34n+1$.  Let $\theta$
be the first time at which $x\ge\frac34n$ or $x\le K_0$.  From $x\ge K>K_0$ we
get
\begin{equation}\label{eq:theta}
 \E[\theta]\le\frac7s(\ln n+1),\qquad
 \P(x_\theta\le K_0)\le(r')^{-(K-K_0)} .
\end{equation}

\subsection{From an established root to fixation}

In the rest of this section time is continuous.  Let
\[
 \Sigma_K=\sup\{\E_X[\Tc]:|X\cap V_L|\ge K\},\qquad
 \Sigma=\sup_X\E_X[\Tc] .
\]
Both are finite.  Let $\eps'\in(0,1)$, start with $x\ge K$, and suppose that
$x\ge\frac34n$ at time $\theta$.  Count the time from $\theta$ on.

(i) Let $D$ be the first time at which $x\le b:=\lf\frac n2\rf$.  Every
excursion of $x$ below $\frac34n$ begins with a down-step, and these occur at a
rate of at most $n$, since the temperatures in the root are less than $1$.  By
\eqref{eq:rprime} an excursion reaches $b$ with probability at most
$(r')^{2-n/4}$.  So with $H=(\ln N)^2$ we have
$\P(D\le H)\le d_N:=nH(r')^{2-n/4}\to0$.

(ii) At time $0$ we have $h(Y)\le nh_L$.  Indeed the residents in the root
contribute at most $\frac n4h_L$, and all the other vertices together have at
most the weight $\zeta nh_L(2.1A+1)\le\frac34nh_L$, clones included.  Before $D$
the root has fewer than $n/2$ residents, so Lemma~\ref{lem:drift3}(b) gives
$\E[h(Y_t);D>t]\le nh_Le^{-st/8}$.  At $t_1=\frac8s\ln\frac n{\eps'}$ this is at
most $\eps'h_L$, and $t_1<H$ for large $N$.  Let $\tau$ be the first time
$t\ge t_1$ at which the root contains a resident.  Between $t_1$ and $\tau$ the
root contains no resident, so $h(Y)$ is a supermartingale there, and at time
$\tau$ we have $h(Y)\ge h_L$.  Hence $\P(D>t_1,\ \tau<\infty)\le\eps'$.

(iii) As long as the root contains no resident, Lemma~\ref{lem:linear}(b) and
Lemma~\ref{lem:drift3}(a) with $\hat r=1$ give $\Gen[h(Y)]\le-\kappa h(Y)$.  So
with $t_2=\frac1\kappa\ln h_L$ we have
\[
 \E\big[h(Y_{t_1+t_2});\,D>t_1,\ \tau>t_1+t_2\big]\le e^{-\kappa t_2}\,\eps'h_L
 =\eps' .
\]
Since $h\ge1$, the event that $D>t_1$, $\tau>t_1+t_2$ and a resident is left at
time $t_1+t_2$ has a probability of at most $\eps'$.

So with probability at least $1-\eta_N$, where
$\eta_N=(r')^{-(K-K_0)}+2\eps'+d_N$, the process has fixated by time
$\theta+t_1+t_2$.  Otherwise we start again, at time $\theta$ if
$x_\theta\le K_0$ and at time $\theta+t_1+t_2$ in the other cases.  This gives
\begin{equation}\label{eq:SigmaK}
 \Sigma_K\le\frac7s(\ln n+1)+\frac8s\ln\frac n{\eps'}+8A\ln h_L+\eta_N\Sigma .
\end{equation}

To bound $\Sigma$, start anywhere.  While $x=0$, the process $e^{\kappa t}h(X_t)$ is a
supermartingale by Lemma~\ref{lem:linear}(a) and Lemma~\ref{lem:drift3}(a), and
$h(X_t)\ge1$ before extinction.  So this phase, which ends when $x$ becomes positive or
the mutants die out, lasts longer than $t$ with probability at
most $Nh_Le^{-\kappa t}$, and its mean length is at most $t_P:=8A(\ln(Nh_L)+1)$.  From
$1\le x<K$ the mean time
until $x=0$ or $x\ge K$ is at most $t_M:=19K/s$, because the drift of $x$ is at
least $\frac78se\ge\frac{7s}{128}$.  Each time that $x$ becomes positive, it
reaches $K$ before $0$ with probability at least $p_1$.  So
\[
 \Sigma\le(t_P+t_M)\Big(1+\frac1{p_1}\Big)+\Sigma_K .
\]
Now $\ln h_L=(L-1)\ln w+O(1)\le\ln N+O(1)$, so $t_P\le(16A+o(1))\ln N$.  Put
\[
 B_0=16A\Big(1+\frac1{p_1}\Big),\qquad D_0=\frac{15\gamma}s+8A,\qquad
 \alpha=\frac{8A}{B_0+16A} .
\]
Choose $\eps'<\frac\alpha4$ and then $K>K_0$ so large that
$(r')^{-(K-K_0)}<\frac\alpha2$, and let $\eta_0=(r')^{-(K-K_0)}+2\eps'<\alpha$.
These choices depend on $s$ and $A$ only and not on $\beta$, so below we may
still choose $\beta$ depending on $K$.
From \eqref{eq:SigmaK} and \eqref{eq:gamma} we get
\begin{equation}\label{eq:SigmaKlim}
 \limsup_{N\to\infty}\frac{\Sigma_K}{\ln N}\le\frac{D_0+\eta_0B_0}{1-\eta_0}
 \le2D_0 .
\end{equation}
The last step is $\eta_0(B_0+2D_0)\le D_0$, which holds because
$D_0/(B_0+2D_0)$ increases with $D_0$ and $D_0\ge8A$.

\subsection{Before the root is established}

Let $\sigma$ be the first time at which $x\ge K$.

\begin{lemma}\label{lem:before}
There is a constant $C_s$, which does not depend on $N$, such that
$\E_X[\sigma;\sigma<\infty]\le8A\ln N\cdot\P_X(\sigma<\infty)+C_s$ for every
state $X$.
\end{lemma}

\begin{proof}
Let $\varrho=\frac1{2r}$, $g(x)=1-\varrho^x$ and
$W(X)=\sum_{i<L}h(X\cap V_i)$, and let $\Psi=\Gamma g(x)+W/h_L$ with a constant
$\Gamma\ge1$.  Let $x<K$.

First, $\Gen[g]\le-c_K\one\{x\ge1\}+\frac2{A\beta}|X\cap V_{L-1}|$ with
$c_K=(1-\varrho)\varrho^K/32$.  Indeed the edges inside the root contribute
$e(1-\varrho)\varrho^{x-1}(r\varrho-1)=-\frac e2(1-\varrho)\varrho^{x-1}$, and
$e\ge\frac1{16}$ if $1\le x<K$.  A mutant in $V_{L-1}$ replaces a vertex of the
root at a rate of at most $\frac{ru}{A\beta u+u}\le\frac2{A\beta}$, and $g$
grows by at most $1$.  Residents in $V_{L-1}$ can only lower $g$.

Second, $\Gen[W]\le-\kappa W+\frac r4w^{L-1}x$.  This is
Lemma~\ref{lem:linear}(a) for the function that is $h$ outside the root and
$0$ on the root; we use Lemma~\ref{lem:drift3}(a) outside the root, and a mutant
in the root contributes $\frac r{4Au}\cdot Au\,w^{L-1}$.

Now choose $\Gamma=\max(1,\zeta K/c_K)$ and $\beta\ge32\Gamma/\zeta$.  Since
$W/h_L\ge\zeta|X\cap V_{L-1}|$ and $w^{L-1}/h_L=\zeta$,
\[
 \Gen[\Psi]\le-\frac{\Gamma c_K}2\one\{x\ge1\}-\frac\kappa2\,\frac W{h_L}
 \le-\delta\Psi\quad\text{for }x<K,\qquad
 \delta=\tfrac12\min(c_K,\kappa),
\]
and $\Psi\ge\Gamma/2$ when $x\ge K$.  So $e^{\delta t}\Psi(X_t)$, stopped at
$\sigma$, is a supermartingale, and
\begin{equation}\label{eq:expsigma}
 \E_X[e^{\delta\sigma};\sigma<\infty]\le\frac{2\Psi(X)}\Gamma .
\end{equation}
Let $m(t)=\E_X[W(X_t)/h_L;\sigma>t]$.  Then $m(0)\le\zeta N$ and
$m'\le-\kappa m+\frac12\zeta K$, so at $t^*=\frac1\kappa\ln N=8A\ln N$ we have
$m(t^*)\le\zeta+\frac{\zeta K}{2\kappa}$ and
$\E_X[\Psi(X_{t^*});\sigma>t^*]\le\Gamma+\zeta+\frac{\zeta K}{2\kappa}$.  Apply
\eqref{eq:expsigma} from time $t^*$ on, and use $z\le e^{\delta z}/\delta$.
This gives
$\E_X[\sigma-t^*;t^*<\sigma<\infty]\le\frac2{\delta\Gamma}
\big(\Gamma+\zeta+\frac{\zeta K}{2\kappa}\big)=:C_s$.
\end{proof}

Start with one mutant at any vertex $v$, and let $\sigma_1$ be the first time
at which the root contains a mutant.  By Lemma~\ref{lem:drift3}(a) the process
$e^{\kappa t}h(X_t)$, stopped at $\sigma_1$, is a supermartingale, and
$h(X)\ge h_L$ at time $\sigma_1$.  Hence
$\E_v[e^{\kappa\sigma_1};\sigma_1<\infty]\le h(v)/h_L\le1$.  By
Lemma~\ref{lem:phi}(a),
$\P_v(\sigma<\infty)\ge\P_v(\fix)\ge\frac{1/d_v}{\varphi(V)}\ge N^{-2}$.
Jensen's inequality gives
\[
 \E_v[\sigma_1\mid\sigma<\infty]\le\frac1\kappa
 \ln\E_v[e^{\kappa\sigma_1}\mid\sigma<\infty]\le16A\ln N .
\]
At time $\sigma_1$ we have $x\ge1$, so from there $\sigma<\infty$ has a
probability of at least $p_1$.  Lemma~\ref{lem:before} and the strong Markov
property give
$\E_v[\sigma-\sigma_1;\sigma<\infty]\le(8A\ln N+C_s/p_1)\,\P_v(\sigma<\infty)$.
Together
\begin{equation}\label{eq:sigma}
 \E_v[\sigma\mid\sigma<\infty]\le24A\ln N+C_s/p_1 .
\end{equation}

\subsection{Conclusion}

Fixation requires $\sigma<\infty$.  The smallest degree is $4Au$, attained in
the root, so $d_{\min}\varphi(X)\ge K$ at time $\sigma$, and by
Lemma~\ref{lem:phi}(b)
$\P_v(\fix)\ge\P_v(\sigma<\infty)(1-r^{-K})\ge\frac12\P_v(\sigma<\infty)$, since
$K\ge20/s$.  Therefore
\[
 \E_v[\Tc\mid\fix]\le2\big(\E_v[\sigma\mid\sigma<\infty]+\Sigma_K\big).
\]
By \eqref{eq:time}, \eqref{eq:sigma} and \eqref{eq:SigmaKlim}, and since
$r\le2$,
\[
 \limsup_{N\to\infty}\,\max_v\frac{\E_v[T\mid\fix]}{N\ln N}
 \le2r\Big(24A+\frac{30\gamma}s+16A\Big)\le\frac{120\gamma}s+160A .
\]
By \eqref{eq:KNcon}, $\Tcon(K_N,r)=(\frac{2+s}s+o(1))N\ln N$.  So the ratio of
the times is at most $60\gamma+80As+o(1)$.  Given $\eps>0$ let $q=1024$, choose
an integer $A\ge128$ with $60\gamma\le\eps/3$, which is possible by
\eqref{eq:gamma}, and let $r_\eps=1+\min(\frac1A,\frac\eps{240A})$.  Then for
every fixed $r\in(1,r_\eps)$ the ratio is less than $\eps$ for all large $N$.
This proves Theorem~\ref{thm:near}.\qed

\begin{remark}\label{rem:rate}
The proof gives a rate.  Let $r=1+s$ with $0<s\le2^{-14}$, and take $q=1024$ and
$A=\lc s^{-1/2}\rc$.  Then $60\gamma\le240\ln(1024)/\ln\frac1s$ and $80As\le160\sqrt s$, so for all
large $N$ some connected graph on $N$ vertices has
\[
 \max_v\E_v[T\mid\fix]\le\frac{1700}{\ln(1/s)}\,\Tcon(K_N,1+s) .
\]
By Proposition~\ref{prop:lower} the quotient of the two times is at least
$\frac{2s}{(1+s)(2+s)}-o(1)$ as $N\to\infty$, whatever the graphs are.  I do not know the true order
of the best factor as $s\to0$.

The repository named at the end of the paper contains a second proof of Theorem~\ref{thm:near}.  It uses one function
of the state for all starting vertices in place of the phases above, on a graph whose root is
again a rook's graph, and it is the proof that Lean has checked.
\end{remark}

\section{The conditional time at every \texorpdfstring{$r>1$}{r > 1}}
\label{sec:every}

We prove Theorem~\ref{thm:every}.  Let $r>1$ be fixed, $s=r-1$, $L=\ln N$ and
$\Lambda=L/s$.  Constants $c,C$ depend on $r$ and on the parameters chosen in
Section~\ref{sec:const}, and $o(1)$ is for $N\to\infty$, uniformly in everything
that is not mentioned.

\subsection{The idea}

On $K_N$, from one mutant and given fixation, the mutants take over at about
the time $\Lambda$, since their number grows at the rate $s$, and the last
resident dies at about the time $2\Lambda$, since the number of residents falls
at the rate $s$.  Steps are made at the rate $N$ before the takeover and at the
rate $rN$ after it.  So $\Tcon(K_N,r)\approx N\Lambda+rN\Lambda$.

In our graph most vertices are at the end of a chain of small layers, which
acts as a delay line.  A lineage of mutants reproduces at the rate $r$, so it
moves along the chain faster than a lineage of residents, which reproduces at
the rate $1$.  We make the chain slightly longer than the distance that the
mutants cover by the time $\Lambda$.  Then the expected fraction of mutants in the
bulk is still $o(1)$ at the time $(1+\delta_1)\Lambda$, and yet with probability
tending to $1$ the process is over by the time $(2+C_*\eps)\Lambda$.  Here
$\delta_1$, $C_*$ and $\eps$ are constants, and $\eps$ is much smaller than
$\delta_1$.  So the steps are made at the cheap rate $N$ for longer.  In our bound
this saves about $s\delta_1N\Lambda$ steps, more than the possibly later end costs.

\subsection{Parameters}\label{sec:const}

We choose the following numbers in this order; they depend on $r$ only.
\begin{itemize}[itemsep=2pt,topsep=3pt]
\item $a=1-\frac1{4\lc r\rc}$, so that $\frac78\le a<1$ and
$r(1-a)\le\frac14$.
\item An integer $B\ge\max(64,\,8\lc r\rc,\,5r^2,\,16/s)$, and $b=1/B$, so that
$\sqrt b\le\frac18$.
\item $p=1/P$ with a positive integer $P$, such that
$p\le\min\big(\frac s{4r},\frac s{3(r+1)\ln B}\big)$.  Since $3\ln B>12.47$,
this gives $p(1+b)\le\frac s{12(r+1)}\le\min(\frac s{24},\frac1{12})$, and
$rp\le\frac s4$.
\item $q=1-p-pb>0.916$, $\ \nu=rp(1-b)$, $\ b'=b(1-ab)\le b$,
$\ \theta=\frac a{2r}<\frac12$, $\ \kappa=\frac12\ln B$, $\ C_0=\frac3{rp}$,
and $\omega=\frac1a-b$.  We have $1<\omega\le\frac87$, because
$\frac1a>1+\frac1{4\lc r\rc}$ and $b\le\frac1{8\lc r\rc}$.
\item $\gamma\in(0,1]$ with $\gamma\,(\kappa+(s+p)C_0)\le\frac18$, then
$\delta_1=\frac{\gamma^2p}{16r(s+p)}$, and $C_*=8+\frac4s$.
\item $\eps>0$ with $\eps\le\frac1{60}$, $\ \eps\le\frac s4$,
$\ \eps\le\frac{rp}{3s}$, $\ \eps r(\kappa+(s+p)C_0)\le\frac18$ and
$rC_*\eps\le\frac12s\delta_1$.
\item A large integer $B_0$, which Lemma~\ref{lem:growth} asks for, and
$\vartheta=B_0/\nu$.
\end{itemize}

\subsection{The graph}

Let $K=\lc(\nu+\gamma p)\Lambda\rc$, $m=\lc4\ln L/\ln\omega\rc$ and $L_2=\lc L^2\rc$.
From the inside to the outside the layers are the \emph{root} $R$, the
\emph{chain} $V_1,\dots,V_K$, the \emph{horn} $W_0,\dots,W_m$ and the
\emph{sink} $Z$.  We number them by $l=0,1,\dots,K+m+2$ in this order.  The
layer $l$ is $\Z_n\times\{1,\dots,\alpha_l\}$ with $n$ odd, where
\[
 \alpha_R=L_2c_0,\qquad\alpha_{V_j}=c_0,\qquad
 \alpha_{W_i}=w_i:=\frac pa\,\omega^ic_0,\qquad\alpha_Z=\frac{(1-ab)w_m}B .
\]
Since $p,a,b,\omega$ are fixed rational numbers, we can choose
$c_0=e^{O(m)}=L^{O(1)}$ such that all these are positive integers.  All
vertices of the layer $l$ have the degree $D_l=D_0B^l$.  Of the neighbours of a
vertex of the layer $k$ a fraction $f_{kl}$ is in the layer $l$, as follows.
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item $R$: a fraction $p_0:=p/L_2$ in $V_1$ and $1-p_0$ in $R$.
\item $V_j$: $pb$ in the previous layer, $q$ in $V_j$ and $p$ in the next layer.
\item $W_i$: $ab$ in the previous layer and $1-ab$ in the next layer.
\item $Z$: all in $W_m$.
\end{itemize}
Write $|l|$ for the number of vertices of the layer $l$.  The numbers of edges
between the layers match, $|k|D_kf_{kl}=|l|D_lf_{lk}$, because
$L_2p_0=p=B\cdot pb$, $\,pc_0=w_0a$, $\,w_i(1-ab)=w_{i+1}a$ and
$w_m(1-ab)=\alpha_ZB$.  At fitness $1$ a vertex of the layer $l$ is hit from the
layer $k$ at the rate
\[
 \tau_{kl}=f_{lk}\frac{D_l}{D_k}=f_{kl}\frac{|k|}{|l|} .
\]
This is $1-p_0$ from $R$ and $p_0b$ from $V_1$ for a vertex of $R$; it is $p$
from the previous layer, $q$ from $V_j$ and $pb$ from the next layer for a
vertex of $V_j$; $a$ from the previous and $b'$ from the next layer for a
vertex of $W_i$; and $B$ from $W_m$ for a vertex of $Z$.  So the temperatures
are
\[
 \tau_R=1-p_0(1-b),\qquad\tau_{V_j}=1,\qquad\tau_{W_i}=a+b',\qquad\tau_Z=B .
\]
All $\alpha_l$ and their sum $A_0$ are $L^{O(1)}$.  Since
$w_m/c_0\ge\frac paL^4$, the root and the chain together have $O(N/L^2)$
vertices, and the \emph{bulk} $\mathcal B:=W_0\cup\dots\cup W_m\cup Z$ has
$N(1-O(L^{-2}))$.

\emph{The edges.}  For adjacent layers $k<l$ take a set $S=S_{kl}\subset\Z_n$ of
size $f_{kl}D_k/\alpha_l$ and join $(x,i)$ in the layer $k$ to $(x+t,j)$ in the
layer $l$ for all $t\in S$ and all $i,j$.  Inside a layer $k$ with $f_{kk}>0$
take a set $S=S_{kk}\subset\Z_n\setminus\{0\}$ with $S=-S$, of the even size
$f_{kk}D_k/\alpha_k$, and join $(x,i)$ to $(x+t,j)$ for all $t\in S$ and all
$i,j$.  Let $D_0$ be the least number $\ge N^{1/4}$ for which all these sizes
are integers, even ones if $k=l$.  There are only $O(\ln L)$ different numbers
$\alpha_l$, and each of them is $L^{O(1)}$, so $D_0=N^{1/4+o(1)}$.  By the
choice of $p$ we have
$(\nu+\gamma p)\frac{\ln B}s\le\frac{(r+1)p\ln B}s\le\frac13$.  Hence
$B^K\le BN^{1/3}$, and all degrees are at most $N^{7/12+o(1)}$.  Since
$n=N^{1-o(1)}$, all sets $S$ have fewer than $n/2$ elements, and at least
$N^{1/4-o(1)}$.

We choose the sets such that
\begin{equation}\label{eq:chars}
 \Big|\sum_{t\in S}\chi(t)\Big|\le4\sqrt{|S|\ln(8n)}\qquad
 \text{for every nontrivial character $\chi$ of $\Z_n$.}
\end{equation}
This is possible: take a uniformly random set of the given size, or $T\cup-T$
for a uniformly random $T\subset\{1,\dots,\frac{n-1}2\}$ in the symmetric case,
and use Hoeffding's inequality for sampling without replacement \cite{Hoe63}
for the real and the imaginary parts and a union bound over the characters.
(In the symmetric case the mean of $2\cos$ over the population is
$-\frac2{n-1}$, which moves the sum by at most $1$.)

\begin{lemma}\label{lem:mixing}
For $X$ in the layer $k$ and $Y$ in the layer $l$ let
$\hit(X,Y)=\sum_{u\in X,\,v\in Y,\,u\sim v}\frac1{d_u}$.  With
$\delta=N^{-1/10}$ and $N$ large,
\begin{equation}\label{eq:mix}
 \Big|\hit(X,Y)-\tau_{kl}\frac{|X||Y|}{|k|}\Big|\le\delta\sqrt{|X||Y|} .
\end{equation}
\end{lemma}

\begin{proof}
If $f_{kl}=0$, both terms on the left are $0$.  Let $f_{kl}>0$ and let $S=S_{kl}$ if
$k\le l$ and $S=-S_{lk}$ if $k>l$.  In both cases $|S|=f_{kl}D_k/\alpha_l$, because the
numbers of edges match.  Let $\xi(x)$ be the
number of $i$ with $(x,i)\in X$, and $\eta(x)$ the number of
$j$ with $(x,j)\in Y$.  The number of pairs $u\sim v$ in question is
$\sum_x\sum_{t\in S}\xi(x)\eta(x+t)$.  Expand this in characters.  The trivial
character gives $|S||X||Y|/n$.  By \eqref{eq:chars} the others give at most
$4\sqrt{|S|\ln(8n)}\,\|\xi\|_2\|\eta\|_2
\le4\sqrt{|S|\ln(8n)}\sqrt{\alpha_k|X|\,\alpha_l|Y|}$.  Divide by
$D_k=|S|\alpha_l/f_{kl}$.  The main term becomes
$f_{kl}|X||Y|/|l|=\tau_{kl}|X||Y|/|k|$ and the error is at most
$4\sqrt{\ln(8n)/|S|}\sqrt{\alpha_k/\alpha_l}\sqrt{|X||Y|}
\le N^{-1/8+o(1)}\sqrt{|X||Y|}$.
\end{proof}

The graph is connected.  Every vertex outside $R$ has a neighbour in the
previous layer.  The graph on $R$ is regular, and the eigenvalues of its
adjacency matrix, except the one of the constant vector, are $0$ or
$\alpha_R\sum_{t\in S}\chi(t)$ with $\chi$ nontrivial, which is smaller than the
degree by \eqref{eq:chars}.  So $R$ is connected.

\emph{All $N$.}  Given $N$, compute $A_0$ and let $n$ be the largest odd number
with $nA_0\le N$.  Fewer than $2A_0=L^{O(1)}$ vertices are missing.  We add them
to the layer $Z$ as clones of different vertices of $Z$, with the same
neighbours.  This changes only degrees in $W_m$, by factors
$1+O(N^{-1/4+o(1)})$, and $|Z|$, by a factor $1+O(N^{-1+o(1)})$.  In the new
graph the fraction of the neighbours of a vertex $u$ of the layer $k$ that are
in the layer $l$, and the rate at which a vertex $v$ of the layer $l$ is hit
from the layer $k$ at fitness $1$, can depend on $u$ and on $v$.  But they
differ from $f_{kl}$ and $\tau_{kl}$ by at most $O(N^{-1/4+o(1)})$, because a
vertex has at most $L^{O(1)}$ clones among its neighbours and all degrees are at
least $N^{1/4}$.  We keep $f_{kl}$, $\tau_{kl}$ and $\tau_l$ for the old values,
while $X_l$, $Y_l$ and $\hit$ refer to the new graph.  Then \eqref{eq:driftX}
and \eqref{eq:driftY} below hold up to an error of at most $O(N^{-1/4+o(1)})$
times the sum of $|X_l|$ and of all $|X_k|$ with $f_{kl}>0$, or of $|Y_l|$ and of
these $|Y_k|$.  This is far below the tolerances $\delta$, $N^{-1/11}$ and
$N^{-1/12}$ that we use.  In the same way the values of $\Lop_rh$ below change
by at most $O(N^{-1/4+o(1)})h$.  Finally \eqref{eq:mix} remains true for large $N$,
with the same $\delta=N^{-1/10}$.  To see this, consider for the layers $k,l$ the
matrix with the entries $\one_{u\sim v}/\sqrt{D_kD_l}$ minus its mean part.  By the
proof of Lemma~\ref{lem:mixing} its operator norm is at most
$4\sqrt{\ln(8n)/|S|}\le N^{-1/8+o(1)}$.  Copying some rows or columns once multiplies
the norm by at most $\sqrt2$; the changed degrees change the matrix by
$O(N^{-1/4+o(1)})$ in norm, as the norm of the whole block is at most $2$; the mean
part for the new $|Z|$ differs by $N^{-1+o(1)}$; and the step from the weights
$1/\sqrt{D_kD_l}$ to the weights $1/d_u$ costs a factor of at most
$(1+o(1))\sqrt B$.  So the error in \eqref{eq:mix} is still at most
$N^{-1/8+o(1)}\sqrt{|X||Y|}$.  We do not mention the clones again.

\subsection{Drift, comparison and growth}

Let $X_l$ and $Y_l$ be the mutants and the residents in the layer $l$,
$x_l=|X_l|/|l|$ and $y_l=|Y_l|/|l|=1-x_l$.  The number $|X_l|$ goes up at the
rate $r\sum_k\hit(X_k,Y_l)$ and down at the rate $\sum_k\hit(Y_k,X_l)$, where
$k$ runs over the layers with $f_{kl}>0$.  Before the clones are added,
$\hit(X_k,Y_l)=f_{kl}|X_k|-\hit(X_k,X_l)$ and
$\sum_k\hit(Y_k,X_l)\le\tau_l|X_l|$.  So for every set $Q$ of layers, up to the errors
that we have just described,
\begin{align}
 \text{drift of }|X_l|&\ge r\sum_{k\in Q}\big[f_{kl}|X_k|-\hit(X_k,X_l)\big]
 -\tau_l|X_l|,\label{eq:driftX}\\
 \text{drift of }|Y_l|&=\sum_kf_{kl}|Y_k|-r\tau_l|Y_l|
 +s\sum_k\hit(Y_k,Y_l).\label{eq:driftY}
\end{align}
For the sizes $|k|,|l|$ before the clones are added we have
$f_{kl}|k|=\tau_{kl}|l|$.  So by \eqref{eq:mix} and the bound for the errors that the
clones cause, the drift of $y_l$ differs by at most $N^{-1/11}$ from
\begin{equation}\label{eq:g}
 g_l(y):=\sum_k\tau_{kl}\big[y_k(1+sy_l)-ry_l\big] .
\end{equation}
This function is nondecreasing in every $y_k$ with $k\ne l$ and Lipschitz with
a constant $C$ on $[0,1]^{\text{layers}}$.  In terms of $x=1-y$ the drift of
$x_l$ is, up to the same error,
\[
 G_l(x):=-g_l(1-x)=\sum_k\tau_{kl}\big[rx_k(1-x_l)-x_l(1-x_k)\big] .
\]

\begin{lemma}[comparison]\label{lem:compare}
Let $0<t_1\le N$, and for each layer $l$ let $\bar y_l:[0,t_1]\to[0,1]$ be
Lipschitz with constant at most $N$ such that
\[
 \bar y_l'(t)\ge g_l(\bar y(t))+N^{-1/12}\qquad
 \text{for almost every $t$ with }\bar y_l(t)<1 .
\]
If $y_l(0)\le\bar y_l(0)$ for all $l$, then, for $N\ge N_0$ with $N_0$ not
depending on the functions, with probability at least $1-e^{-\sqrt N}$ we have
$y_l(t)\le\bar y_l(t)+N^{-1/6}$ for all $l$ and all $t\le t_1$.
\end{lemma}

\begin{proof}
Let $\Delta_l=y_l-\bar y_l$, and let $t_0$ be the first time at which some
$\Delta_l\ge N^{-1/6}$.  Consider a time before $t_0$ with $\Delta_l\ge0$ and
$\bar y_l<1$.  By the monotonicity and the Lipschitz property,
$g_l(y)\le g_l(\bar y)+CN^{-1/6}$.  So the drift of $\Delta_l$ is at most
$CN^{-1/6}+N^{-1/11}-N^{-1/12}\le-\frac12N^{-1/12}$.  If $\bar y_l=1$, then
$\Delta_l\le0$, and $\bar y_l'=0$ at almost every such time.  The jumps of $y_l$
are $\pm1/|l|$ and have the total rate at most $C|l|$.  Let
$\zeta=N^{-1/12}/(2C)$ and $\Xi_l=\max(1,\exp(\zeta|l|\Delta_l))$.  When
$\Delta_l\ge1/|l|$, the generator applied to $\Xi_l$ is at most
$\Xi_l\big(-\frac12\zeta|l|N^{-1/12}+C\zeta^2|l|\big)=0$.  When
$\Delta_l<1/|l|$, it is at most $N^3$.  So
$\E[\Xi_l(t_1\wedge t_0)]\le1+N^4$.  But if $\Delta_l(t_0)\ge N^{-1/6}$, then
$\Xi_l(t_0)\ge\exp(\zeta|l|N^{-1/6})\ge\exp(N^{3/4-o(1)})$, since $|l|\ge n$.  Use
Markov's inequality and sum over $l$.
\end{proof}

We use Lemma~\ref{lem:compare} on successive time intervals.  The loss
$N^{-1/6}$ is paid once at the end of each application, and the next
application starts from the value after the loss.  By symmetry the lemma also
gives lower bounds for the $x_l$: if $\bar x_l'\le G_l(\bar x)-N^{-1/12}$
whenever $\bar x_l>0$, and $x_l(0)\ge\bar x_l(0)$, then
$x_l\ge\bar x_l-N^{-1/6}$.

\begin{lemma}[growth of small numbers]\label{lem:growth}
If $B_0$ is large enough, depending on $\eps$ and $r$, then for large $N$, for
every state and every real $M$ the following holds.  Here $C$ may depend on
$B_0$.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=3pt]
\item If $1\le M\le N^{1-\eps}$ and $|X_R|\ge M$, then after the time
$\vartheta$ we have $|X_R|\ge e^{(s-\eps)\vartheta}M$, with probability at least
$1-C(\frac1M+N^{-\eps/2})$.
\item If $1\le M\le N^{1-\eps}$, $j\ge1$, $j+2B_0\le K$ and $|X_{V_j}|\ge M$,
then after the time $\vartheta$ we have
$|X_{V_{j+B_0}}|\ge e^{(s-\eps)\vartheta}M$, with probability at least
$1-C(\frac1M+N^{-\eps/2})$.
\item If $N^\eps\le M\le N^{1-\eps}$ and $|X_R|\ge M$, then after the time $1$
we have $|X_{V_1}|\ge M/L^3$, with probability at least $1-CN^{-\eps/2}$.
\item Under the same assumption, after the time $1$ we have $|X_R|\ge M/2$,
with probability at least $1-CN^{-\eps/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By monotonicity we may delete mutants and start with exactly $\lc M\rc$
mutants, all in the layer named.  Let $Q$ be a set of layers, $t_e$ the length
of the time interval and $\psi_k(t)\ge0$, for $k\in Q$ and $0\le t\le t_e$, bounded
functions with
\begin{equation}\label{eq:adjoint}
 -\psi_k'\le r\sum_{l\in Q}f_{kl}\psi_l-\tau_k\psi_k .
\end{equation}
Let $H(t)=\sum_{k\in Q}\psi_k(t)|X_k(t)|$.  By \eqref{eq:driftX} and \eqref{eq:mix}
the drift of $H$ is at least $-r\sum_{k,l\in Q}\psi_l\hit(X_k,X_l)$, and this is at least
$-C(\frac{|X|^2}n+\delta|X|)$.  The number
$|X|$ is dominated by a Yule process with the rate $r$, so $\E|X_t|\le CM$ and
$\E|X_t|^2\le CM^2$ for $t\le t_e$.  The martingale part of $H$ has a second
moment of at most $C\,\E\int|X_t|\,dt\le CM$.  Let $\psi_*$ be the value of $\psi$ at
time $0$ on the starting layer.  By the inequalities of Chebyshev and Markov,
\[
 H(t_e)\ge\frac{\psi_*M}2\quad\text{except with probability at most }\
 C\Big[\frac1{\psi_*^2M}+\frac1{\psi_*}\Big(\frac Mn+\delta\Big)\Big].
\]
If $\psi_*\ge1$, this is at most $C(\frac1M+N^{-\eps/2})$.

(a), (d) Let $Q=\{R\}$ and
$\psi_R(t)=\exp\big((r(1-p_0)-\tau_R)(t_e-t)\big)$.  Then
$\psi_*=e^{st_e-O(p_0)}$.  For $t_e=\vartheta$ the factor $\frac12$ is absorbed by
$e^{\eps\vartheta}$ if $B_0$ is large.  For $t_e=1$ we get (d).

(b) Let $Q=\{V_1,\dots,V_K\}$ and let $\psi$ solve \eqref{eq:adjoint} with equality
on $[0,\vartheta]$, with $\psi_k(\vartheta)=1$ for $k=j+B_0$ and $0$ for the other
$k$.  Since $r(p+q+pb)-1=s$, the number $\psi_*$ is $e^{s\vartheta}$ times the
probability that a walk with steps $+1$ at rate $rp$ and $-1$ at rate $rpb$
goes from $j$ to $j+B_0$ in the time $\vartheta$ without leaving $[1,K]$.  Let
$k_2=\lf rpb\vartheta\rf$ and $k_1=B_0+k_2=\lf rp\vartheta\rf$.  By Stirling's
formula the walk makes exactly $k_1$ steps up and $k_2$ steps down with
probability at least $\frac c{1+B_0}$.  Given this, by the ballot theorem it is
above $j$ after each of its jumps with probability
$\frac{k_1-k_2}{k_1+k_2}\ge0.9$.  It never exceeds $j+k_1\le j+2B_0\le K$.  So
$\psi_*\ge ce^{s\vartheta}/(1+B_0)$, and $\frac12\psi_*\ge e^{(s-\eps)\vartheta}$ if
$B_0$ is large.

(c) Let $Q=\{R,V_1\}$, $t_e=1$, $\psi_{V_1}=1$ and $\psi_R(t)=rp_0(1-t)$.  Then
\eqref{eq:adjoint} holds, because $rq-1=s-rp(1+b)>0$ and
$r(1-p_0)-\tau_R>0$.  We have $H(1)=|X_{V_1}(1)|$ and $\psi_*=rp/L_2$.  The error is
at most $C\big(\frac{L^4}M+(\frac Mn+\delta)L^2\big)\le CN^{-\eps/2}$, and
$\frac12\psi_*M\ge M/L^3$.
\end{proof}

\subsection{The bulk turns late}

\begin{lemma}\label{lem:late}
Let $t_B=(1+\delta_1)\Lambda$ and $\kappa_1=\frac{\gamma^2p}{16rs}$.  If the
process starts with one mutant in $R$ and $N$ is large, then
$\E|X_t\cap\mathcal B|\le N^{1-\kappa_1}$ for all $t\le t_B$.
\end{lemma}

\begin{proof}
Let $\mu=\frac\gamma{4r}$ and
\[
 h=1\text{ on }R,\qquad h=e^{\mu j}\text{ on }V_j,\qquad
 h=e^{\mu K}\theta^{i+1}\text{ on }W_i,\qquad h=e^{\mu K}\theta^{m+2}\text{ on }Z .
\]
We claim that $\Lop_rh\le(\lambda+o(\frac1L))h$ everywhere, where
$\lambda=s+rp(e^\mu-1)-rpb(1-e^{-\mu})>s$.  On $V_j$ with $j<K$ we have
$\Lop_rh=h\,[r(pbe^{-\mu}+q+pe^\mu)-1]=\lambda h$, and on $V_K$ it is less,
because $\theta<e^\mu$.  On $R$ the factor is
$r[1-p_0+p_0e^\mu]-\tau_R=s+O(p_0)$.  On $W_i$ it is
\begin{equation}\label{eq:horn}
 r\Big(\frac{ab}\theta+(1-ab)\theta\Big)-a-b'\le2r^2b+\frac a2-a
 \le\frac25-\frac a2\le-0.037 ,
\end{equation}
and on $Z$ it is $\frac r\theta-B=\frac{2r^2}a-B<-1$.

By Lemma~\ref{lem:linear}(a) and Gronwall's inequality,
$\E[h(X_t)]\le e^{(\lambda+o(1/L))t}$.  On $\mathcal B$ we have
$h\ge e^{\mu K}\theta^{m+2}=e^{\mu K}L^{-O(1)}$.  Since $\mu\le\frac14$,
$\lambda\le s+\nu\mu+rp\mu^2$.  So for $t\le t_B$
\[
 \E|X_t\cap\mathcal B|\le\exp\Big(\Lambda\big[(1+\delta_1)(s+\nu\mu+rp\mu^2)
 -\mu(\nu+\gamma p)+o(1)\big]\Big).
\]
Here $rp\mu^2-\mu\gamma p=-\frac{3\gamma^2p}{16r}$, and
$\delta_1(s+\nu\mu+rp\mu^2)\le\delta_1(s+p)=\frac{\gamma^2p}{16r}$.  So the
bracket is at most $s-\frac{\gamma^2p}{8r}+o(1)$.
\end{proof}

\subsection{From the root to the end}

\begin{proposition}\label{prop:fast}
Let the process start with one mutant at a vertex $v\in R$, and let
$t_f=(2+C_*\eps)\Lambda$.  Then $\P_v(\Tc\le t_f)\to1$ and
$\P_v(\fix)\ge1-\frac1r-o(1)$ as $N\to\infty$, uniformly in $v$.
\end{proposition}

The proof has five steps.

\paragraph{Step 1: the first mutants.}  Let $k_0=\lc\sqrt L\rc$, and let
$\sigma$ be the first time at which $|X_R|$ is $0$ or at least $k_0$.  While
$1\le|X_R|<k_0$, this number goes up at a rate of at least $r\hit(X_R,Y_R)$ and
down at a rate of at most $\hit(X_R,Y_R)+p_0b|X_R|$, and
$\hit(X_R,Y_R)=(1-p_0)|X_R|-\hit(X_R,X_R)\ge(1-o(1))|X_R|$ by \eqref{eq:mix}.
So the ratio of the rates is at least $r(1-o(1))$, and $|X_R|$ reaches $k_0$
before $0$ with probability at least $1-\frac1r-o(1)$.  The drift of $|X_R|$ is
at least $\frac s2|X_R|$.  Hence $\E\int_0^\sigma|X_R|\,dt\le2k_0/s$ and
$\E[\sigma]\le2k_0/s$.  So $\P(\sigma>L^{3/4})\to0$, and the expected number of
offspring that mutants in $R$ place outside $R$ before $\sigma$ is at most
$rp_0\cdot2k_0/s\to0$.  (Residents in $R$ place many more there, but as long as
there are no mutants outside $R$ these change nothing.)  Therefore, with probability tending to $1$, we have
$\sigma\le L^{3/4}$, and at the time $\sigma$ either there are no mutants left or
$|X_R|\ge k_0$.  We continue in the second case and show that everything that
follows has a probability tending to $1$.

\paragraph{Step 2: exponential growth in the root and along the chain.}  Let
$I=\big\lceil\frac L{(s-\eps)\vartheta}\big\rceil$ and
$M_i=\min(N^{1-\eps},k_0e^{(s-\eps)i\vartheta})$.  By
Lemma~\ref{lem:growth}(a), applied $I$ times, $|X_R|\ge M_i$ at the time
$\sigma+i\vartheta$ for all $i\le I$, except with probability at most
$C(\frac1{k_0}+LN^{-\eps/2})$.

Let $i_*=\lf(1-\eps)\Lambda/\vartheta\rf-1$ and $J=1+i_*B_0$, so that
$(1-\eps)\nu\Lambda-2B_0\le J\le(1-\eps)\nu\Lambda$.  For each
$i\in\{0,\dots,i_*\}$ follow this route: stay in the root until the time
$\sigma+(I-i)\vartheta$, go to $V_1$ in one unit of time by
Lemma~\ref{lem:growth}(c), and then to $V_{1+iB_0}$ in $i$ blocks of
Lemma~\ref{lem:growth}(b).  Every route ends at the time
$t_1:=\sigma+I\vartheta+1$.  We can use part (c), because
$(s-\eps)(I-i_*)\vartheta\ge L\big(1-(1-\eps)(1-\frac\eps s)\big)\ge\eps L$ and so
$M_{I-i}\ge N^\eps$; and part (b), because
$1+(i_*+1)B_0\le1+(1-\eps)\nu\Lambda<K$.  Where necessary we cap the numbers at
$N^{1-\eps}$.  The route gives
$|X_{V_{1+iB_0}}|\ge N^{1-\eps}/L^3\ge N^{1-2\eps}$ at the time $t_1$.  There are
$O(L^2)$ blocks in all, and each fails with probability at most $CN^{-\eps/2}$,
since the numbers are never below $N^\eps/L^3$.  By Lemma~\ref{lem:growth}(d) we
also have $|X_R|\ge N^{1-2\eps}$ at the time $t_1$.  Finally
$t_1\le\sigma+(1+\frac{2\eps}s)\Lambda+\vartheta+1$, because $\eps\le\frac s4$.

\paragraph{Step 3: constant density in $R,V_1,\dots,V_J$.}  First we follow the
mutants, with one application of Lemma~\ref{lem:compare} from the time $t_1$
on.  The lower path $\bar x$ has two parts.  The first has the length
$7\eps\Lambda$.  In it $\bar x=u(t)$ on $R$ and on $V_{1+iB_0}$ for all
$i\le i_*$, and $\bar x=0$ on the other layers, where $u(t_1)=N^{-2\eps}$ and
$u'=0.3\,su$ until $u=\frac14$, and $u=\frac14$ from then on.  The rise takes at
most $\frac{2\eps}{0.3}\Lambda<7\eps\Lambda$.  On $V_j$ we have, whatever the
neighbouring layers are,
\[
 G\ge qsu(1-u)-p(1+b)u\ge su\big(0.916\cdot0.75-\tfrac1{24}\big)>0.6\,su
 \ge0.3\,su+N^{-1/12},
\]
because $u\ge N^{-2\eps}\ge N^{-1/30}$, and on $R$ the bound is better.  So these
layers may also stay at $\frac14$.  In the second part they do so, and the gaps
between them are filled, all at the same time.  In the $k$th of $B_0-1$
intervals of the length $\frac2{pr}$ the layers $V_{1+iB_0+k}$, $0\le i<i_*$,
rise linearly from $0$ to $\frac14$, and then they stay there.  While a layer
rises, with the density $u$, the previous layer is at $\frac14$, and
\[
 G\ge p\Big[\frac r4(1-u)-\frac34u\Big]-pbu+qsu(1-u).
\]
This is concave in $u$, it is $\frac{pr}4$ at $u=0$ and at least
$0.17\,s\ge\frac{3pr}{16}$ at $u=\frac14$, and the slope that we need is only
$\frac{pr}8$.  So Lemma~\ref{lem:compare} gives
$x_l\ge\frac14-N^{-1/6}\ge0.24$ on $R,V_1,\dots,V_J$ at the time
$t_1'=t_1+7\eps\Lambda+\frac{2(B_0-1)}{pr}$.

Next we follow the residents from $t_1'$ on.  Let $\bar y=y(t)$ on
$R,V_1,\dots,V_J$ and $\bar y=1$ on the other layers, where $y(t)$ goes from
$0.76$ to $0.24$ with the slope $-0.05\,s$.  On $R$ and on $V_j$ with $j<J$ we
have $g=-s\tau_ly(1-y)\le-0.18\,s$.  On $V_J$ the next layer adds
$pb(1-y)(1+sy)\le pbr\le\frac s{256}$.  So the condition of
Lemma~\ref{lem:compare} holds.  At the time $t_1''=t_1+7\eps\Lambda+C$ we have
$y_l\le0.24+N^{-1/6}\le\frac14$ for the layers $R,V_1,\dots,V_J$.

\paragraph{Step 4: the front, and the decay behind it.}  Now apply
Lemma~\ref{lem:compare} from the time $t_1''$ on to the following functions.
There are $n_f:=K-J+m+2$ later layers $V_{J+1},\dots,V_K,W_0,\dots,W_m,Z$.  Let
$\bar y$ go down on them in this order, on one layer after the other, linearly
from $1$ to $\frac14$ in the time $C_0=\frac3{rp}$, that is with the slope
$-\frac{rp}4$, and then stay at $\frac14$.  While a layer moves, with the
density $y\in[\frac14,1]$, the previous layer is at $\frac14$ and the next one
at $1$.
\begin{itemize}[itemsep=2pt,topsep=3pt]
\item In the chain $g=(\frac p4+qy+pb)(1+sy)-ry$.  This is convex in $y$, equal
to $-\frac34rp$ at $y=1$ and to
$-\frac3{16}s+\frac34pb(1+\frac s4)\le-0.18\,s$ at $y=\frac14$.  So it is at most
$-0.7\,rp$.
\item In the horn
$g=a\big[\frac{1+sy}4-ry\big]+b'\big[1+sy-ry\big]$.  This is affine in $y$,
equal to $-\frac34ar$ at $y=1$ and to
$-\frac3{16}as+\frac34b'\le-0.164\,s+0.047\,s=-0.117\,s$ at $y=\frac14$.
\item In the sink $g=B\big[\frac{1+sy}4-ry\big]\le-\frac3{16}Bs$.
\end{itemize}
All of these are at most $-\frac{rp}4-N^{-1/12}$, since
$\frac{rp}4\le\frac s{16}$.  Since $g_l$ is monotone, the values at
$y=\frac14$ also show that a layer may stay at $\frac14$ when the previous layer
is at most at $\frac14$.

On $V_J$ let $\bar y=\frac14$.  For $l<J$, where $l=0$ stands for $R$ and
$l=j\ge1$ for $V_j$, let
\[
 \bar y_l(t)=\min\Big(\frac14,\,A(t)+\frac14b^{(J-l)/2}\Big),\qquad
 A(t_1'')=\frac14,\qquad A'=-s(1-p_0)A(1-A)+2N^{-1/12}.
\]
If the minimum is $\frac14$, then
$g_l\le\tau_l\big(\frac14(1+\frac s4)-\frac r4\big)<0$.  Otherwise let
$e=\frac14b^{(J-l)/2}$ and $z=A+e<\frac14$.  For $1\le l<J$ the previous layer
is at most at $A+\sqrt b\,e$ and the next one at most at $A+e/\sqrt b$, so
\[
 g_l\le(1+sz)\big[A+e(q+2p\sqrt b)\big]-rz\le(1+sz)z-rz=-sz(1-z)\le-sA(1-A),
\]
because $q+2p\sqrt b=1-p(1-\sqrt b)^2\le1$.  For $R$, since
$z(1-z)\ge A(1-A)+\frac e2$,
\[
 g_0\le-(1-p_0)sz(1-z)+p_0b(1+sz)\frac e{\sqrt b}
 \le-(1-p_0)sA(1-A)-(1-p_0)\frac{se}2+p_0r\sqrt b\,e,
\]
and the last two terms together are negative for large $N$.  So the condition
of Lemma~\ref{lem:compare} holds on all layers.

The front has passed all layers at the time $t_2:=t_1''+C_0n_f$, and
$t_2-t_1''=O(L)$.  Since $A\le\frac14$ decays exponentially down to the order
$N^{-1/12}$, we have $\int_{t_1''}^{t_2}A\,dt\le C$ and therefore
$A(t)\le C\big(e^{-s(t-t_1'')}+N^{-1/12}\big)$ up to the time $t_2$; note that
$p_0L\to0$.  Let
$\eta_2=C_0n_f/\Lambda$.  Then
\begin{equation}\label{eq:eta}
 \eta_2\le C_0(\gamma p+\eps\nu)+o(1)\le\tfrac1{100}+3\eps+o(1)\le\tfrac1{12},
\end{equation}
because $C_0\gamma p\le\frac p{8(s+p)}\le\frac1{24(r+1)\ln B}<\frac1{100}$.  So at
the time $t_2$
\begin{equation}\label{eq:attwo}
 y_l\le CN^{-\eta_2}+\tfrac14b^{(J-l)/2}\ \text{ for }l\le J,
 \qquad y_l\le0.26\ \text{ for all }l .
\end{equation}

\paragraph{Step 5: the last residents.}  First let $\bar y_l=y(t)$ be the same
for all layers, with $y(t_2)=0.26$ and $y'=-\frac12sy+2N^{-1/12}$.  Then
$g_l=-s\tau_ly(1-y)\le-\frac78\cdot0.74\,sy$, and Lemma~\ref{lem:compare} gives,
with probability tending to $1$,
\begin{equation}\label{eq:crude}
 y_l(t)<\hat y(t):=0.26\,e^{-s(t-t_2)/2}+N^{-1/13}\qquad
 \text{for all $l$ and }t_2\le t\le t_2+2\Lambda ,
\end{equation}
since $\frac4sN^{-1/12}+N^{-1/6}<N^{-1/13}$ for large $N$.  Stop the process at the
first time at which $y_l\ge\hat y$ for some $l$, let $\mathcal J(t)$ be the event
that this has not happened by the time $t$, and
let $u_l(t)=\E[|Y_l(t)|;\mathcal J(t)]/|l|$, conditionally on the state at the
time $t_2$, which satisfies \eqref{eq:attwo}.  (The bound $\hat y(t)|l|$ falls
with time, so the process can also be stopped at a fixed time, when this number
reaches an integer.  At these finitely many times $u_l$ can only jump down.)
On $\mathcal J(t)$ we have
$\hit(Y_k,Y_l)\le\tau_{kl}\hat y|Y_l|+\delta\sqrt{|Y_k||Y_l|}$ by
\eqref{eq:mix}.  Since the sizes of the layers differ by factors $L^{O(1)}$
only and all $\tau_{kl}$ in the sum are at least $L^{-O(1)}$, \eqref{eq:driftY} gives with
$\delta'=N^{-1/11}$
\[
 du_l\le\Big[(1+\delta')\sum_k\tau_{kl}u_k-(r\tau_l-\delta')u_l
 +s\tau_l\hat y(t)u_l\Big]dt .
\]
We have $\int_{t_2}^{t_2+2\Lambda}\hat y\,dt\le C$ and $\tau_l\le B$, and the right side is
nondecreasing in $u_k$ for $k\ne l$.  So $u\le C\bar u$ for every function
$\bar u$ with $\bar u(t_2)\ge u(t_2)$ and
\begin{equation}\label{eq:ubar}
 \bar u_l'\ge(1+\delta')\sum_k\tau_{kl}\bar u_k-(r\tau_l-\delta')\bar u_l .
\end{equation}
We take
\[
 \bar u=A_1e^{-(s-\eps)(t-t_2)}\,\Phi+e^{-(s+\frac34p)(t-t_2)}\,\Psi,\qquad
 A_1=C'N^{-\eta_2},
\]
with a large constant $C'$ and the following functions of the layer:
\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
 & $R$ & $V_j$ & $W_i$ & $Z$\\
\midrule
$\Phi$ & $1$ & $1+3b\cdot b^{(K-j)/2}$ & $2^{i+1}$ & $2^{m+2}$\\
$\Psi$ & $0$ & $B^{(j-J)/2}$ & $B^{(K-J)/2}\,8^{i+1}$ & $B^{(K-J)/2}\,8^{m+2}$\\
\bottomrule
\end{tabular}
\end{center}
We claim that
\begin{equation}\label{eq:Jclaim}
 B^{-J/2}\le N^{-\eta_2}\quad\text{for large }N .
\end{equation}
Indeed $B^{-J/2}=e^{-\kappa J}\le Ce^{-\kappa(1-\eps)\nu\Lambda}$ with
$\kappa(1-\eps)\nu\ge\frac{\ln64}2\cdot\frac{59}{60}\cdot\frac{63}{64}\,rp>2rp$.
And $N^{-\eta_2}=e^{-s\eta_2\Lambda}$, where by \eqref{eq:eta}
$s\eta_2\le\frac p8+3\eps s+o(1)\le\frac p8+rp+o(1)<2rp$.  By \eqref{eq:attwo}
and \eqref{eq:Jclaim} we have $\bar u(t_2)\ge u(t_2)$; note that $\Psi\ge1$ on
the layers after $V_J$.

To check \eqref{eq:ubar}, let
$(\mathcal Au)_l=\sum_k\tau_{kl}u_k-r\tau_lu_l$.  We show that
\[
 \mathcal A\Phi\le-(s-\tfrac\eps2)\Phi,\qquad\text{and}\qquad
 \mathcal A\Psi\le-(s+0.76\,p)\Psi\ \text{ outside }R .
\]
For $\Phi$:
\begin{itemize}[itemsep=2pt,topsep=3pt]
\item $V_j$, $j<K$.  The constant $1$ contributes $-s$.  The term
$E_j=3b\cdot b^{(K-j)/2}$ contributes at most $E_j(q+2p\sqrt b-r)\le-sE_j$.
\item $V_K$.  The next value is $2$, and
$\mathcal A\Phi+s\Phi=pb\,[3\sqrt b-2-3b]<0$.
\item $W_i$.  $\mathcal A\Phi=2^{i+1}\big[\frac a2+2b'-r(a+b')\big]$, and
$r(a+b')-\frac a2-2b'-s=1-\frac a2-r(1-a)+(r-2)b'\ge\frac14-\frac1{64}$.  For
$W_0$ the previous value is $1+3b$ instead of $1$, which adds
$3ab\le\frac3{64}$ only.
\item $Z$.  $\mathcal A\Phi=B\,2^{m+1}(1-2r)\le-s\,2^{m+2}$.
\item $R$.  $\mathcal A\Phi=-s+p_0\big[s(1-b)+b(\Phi_{V_1}-1)\big]
\le-s+\frac\eps2$ for large $N$.
\end{itemize}
For $\Psi$:
\begin{itemize}[itemsep=2pt,topsep=3pt]
\item $V_j$.  The factor is at most
$q+2p\sqrt b-r=-s-p(1-\sqrt b)^2$, and $(1-\sqrt b)^2\ge\frac{49}{64}>0.76$.  For
$V_1$ the previous value is $0$, and for $V_K$ the next one is $8\le\sqrt B$
times its own.
\item $W_i$.  The factor is
$\frac a8+8b'-r(a+b')=-s-\big[1-\frac a8-r(1-a)+(r-8)b'\big]<-s-0.5$.
\item $Z$.  The factor is $B(\frac18-r)<-s-1$.
\end{itemize}
On $R$, where $\Psi=0$, there is an inflow
$p_0b\,B^{(1-J)/2}e^{-(s+\frac34p)(t-t_2)}$ from $V_1$.  By \eqref{eq:Jclaim} and
$p_0\to0$ it is covered by a part of the slack
$\frac\eps2A_1e^{-(s-\eps)(t-t_2)}$.  The terms with $\delta'$ in
\eqref{eq:ubar} are covered by the rest of this slack and by $0.01\,p\,\Psi$,
because neighbouring values of $\Phi$, and of $\Psi$ outside $R$, have bounded
ratios.  So \eqref{eq:ubar} holds.

Let $t_3=t_2+(1+\frac{2\eps}s-\eta_2)\Lambda$.  The expected number of
residents at the time $t_3$ on $\mathcal J(t_3)$ is at most
$CN\max_l\bar u_l(t_3)$.  In the first part of $\bar u$ we have
$\Phi\le L^{O(1)}$.  So $N$ times this part is at most $L^{O(1)}$ times a power of $N$
with the exponent
\[
 1-\eta_2-\Big(1-\frac\eps s\Big)\Big(1+\frac{2\eps}s-\eta_2\Big)
 \le-\frac\eps s+\frac{2\eps^2}{s^2}\le-\frac\eps{2s} .
\]
In the second part $\Psi\le L^{O(1)}e^{\kappa(K-J)}$ and
$K-J\le(\gamma p+\eps\nu)\Lambda+C$.  By \eqref{eq:eta}, $N$ times this part is
at most
\[
 \exp\Big(\Lambda\Big[s+\kappa(\gamma p+\eps\nu)
 -\Big(s+\frac{3p}4\Big)\Big(1+\frac{2\eps}s-\eta_2\Big)+o(1)\Big]\Big)
 \le\exp\Big(\Lambda\Big[(\gamma p+\eps\nu)\big(\kappa+(s+p)C_0\big)
 -\frac{3p}4+o(1)\Big]\Big),
\]
and by the choice of $\gamma$ and $\eps$ the bracket is at most
$\frac p8+\frac p8-\frac{3p}4+o(1)$.  So $N$ times either part tends to $0$.  Hence, in
the second case of Step 1 with which we have
continued, there is no resident left at the time $t_3$ with probability tending to
$1$.  Finally
\[
 t_3\le L^{3/4}+\Big(1+\frac{2\eps}s\Big)\Lambda+7\eps\Lambda+\eta_2\Lambda
 +\Big(1+\frac{2\eps}s-\eta_2\Big)\Lambda+C\le(2+C_*\eps)\Lambda=t_f .
\]
This proves Proposition~\ref{prop:fast}.\qed

\subsection{No state lasts long}

\begin{lemma}\label{lem:allstates}
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=3pt]
\item There is a constant $C_1$ with $\sup_X\E_X[\Tc]\le C_1\Lambda$.
\item Let $h=\theta^{i+1}$ on $W_i$ and $h=\theta^{m+2}$ on $Z$.  Then
$\E_v[\Tc;\fix]\le C\Lambda h(v)$ for every $v\in\mathcal B$, and
$\sum_{v\in\mathcal B}h(v)\le C|R|/L_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) It is enough to find constants $C,c>0$ such that
$\P_X(\Tc\le C\Lambda)\ge c$ for every state $X$ and all large $N$.

\emph{$X$ meets $R$.}  By Proposition~\ref{prop:fast} and monotonicity all
vertices are mutants at the time $3\Lambda$ with probability at least
$\frac12(1-\frac1r)$.

\emph{$X$ meets $V_j$.}  Let $k=|X_{V_j}|$.  If $k\ge\frac14|V_j|$, go on to the
second part of the argument.  For $0<k<\frac14|V_j|$ we have by
\eqref{eq:mix}
$\hit(X_{V_j},Y_{V_j})=qk-\hit(X_{V_j},X_{V_j})\ge(\frac34q-\delta)k\ge0.68\,k$.
So $k$ goes up at a rate of at least $r\hit(X_{V_j},Y_{V_j})$ and down at a rate
of at most
$\hit(X_{V_j},Y_{V_j})+p(1+b)k\le(1+\frac s{16})\hit(X_{V_j},Y_{V_j})$.  It
reaches $\lc\frac14|V_j|\rc$ before $0$ with probability at least
$1-\frac1r(1+\frac s{16})=\frac{15s}{16r}$.  This takes a mean time of at most
$CL$ before one of the two happens, because the function
$\sum_{i\le k}\frac1{i+i_0}$ with a large constant $i_0$ has a drift of at least
$c$.

After that, when $k\ge\frac14|V_j|$, apply Lemma~\ref{lem:compare} once, with a lower
path as in Step 3 above.  On the lower path the layer $V_j$ stays at $\frac14$, and the
other layers of the chain rise linearly from $0$ to $\frac14$, one after the other in
both directions, each in a constant time, and then stay at $\frac14$.  Outwards
we have seen that this is possible.  Inwards
\[
 G\ge pb\Big[\frac r4(1-u)-\frac34u\Big]-pu+qsu(1-u),
\]
which is concave in $u$, equal to $\frac{pbr}4$ at $u=0$ and at least $0.16\,s$ at
$u=\frac14$.  When the whole chain is at $\frac14$, after a time of at most
$C\Lambda$, let the root rise with $\bar x'=0.09\,p_0br+\frac12s\bar x$.  It
reaches $\frac14$ in the time $O(\ln L)$.  The margin $G-\bar x'$ is concave in
$\bar x$, equal to $0.16\,p_0br$ at $\bar x=0$ and about $\frac s{16}$ at
$\bar x=\frac14$, so it is larger than $N^{-1/12}$.  At the end $x_l\ge0.24$ on
$R$ and on the whole chain.  From there continue with the residents' part of
Step 3 and with Steps 4 and 5, for $J=K$ and $n_f=m+2$.  So from every state with
$k\ge\frac14|V_j|$ fixation follows within a time of at most $C\Lambda$, with
probability tending to $1$.

\emph{$X\subseteq\mathcal B$.}  Let $h=1$ on $V_K$ and $h=0$ on the other layers
outside $\mathcal B$.  By \eqref{eq:horn} and the estimate for $Z$ after it,
$\Lop_rh\le-c_4h$ on $\mathcal B$ with $c_4=0.037$.  Let $\sigma_K$ be the first
time at which $V_K$ contains a mutant.  Until then $h(X_t)e^{c_4t}$ is a
supermartingale.  Before $\sigma_K$ all mutants are in $\mathcal B$, because $V_K$ is
the only layer outside $\mathcal B$ with neighbours in $\mathcal B$.  So
$h(X_t)\ge L^{-O(1)}$ for $t<\sigma_K$ whenever $X_t\ne\emptyset$.  Since also
$h(X_0)\le N$, the probability that $\sigma_K>\frac2{c_4}L$ and that there are
mutants at the time $\frac2{c_4}L$ tends to $0$.  If $V_K$ is hit, we are in the
previous case.

(b) Fixation requires $\sigma_K<\infty$.  By the supermartingale,
$\E_v[e^{c_4\sigma_K};\sigma_K<\infty]\le h(v)$.  So
$\P_v(\sigma_K<\infty)\le h(v)$ and
$\E_v[\sigma_K;\sigma_K<\infty]\le h(v)/c_4$, and (a) bounds the rest.  Finally
$\sum_i|W_i|\theta^{i+1}=|W_0|\sum_i\omega^i\theta^{i+1}\le|W_0|\,\theta/(1-\frac47)$,
the term for $Z$ is smaller, and $|W_0|=\frac pa|R|/L_2$.
\end{proof}

\subsection{Counting steps}

Let $v\in R$.  We have $F(X_t)\le N+s|X_t\cap\mathcal B|+O(N/L^2)$, and always
$F\le rN$.  Use the first bound for $t\le t_B$ and the second one after $t_B$.
By \eqref{eq:time}, Lemma~\ref{lem:late}, Proposition~\ref{prop:fast} and
Lemma~\ref{lem:allstates}(a), with the Markov property at the time $t_f$,
\begin{align*}
 \E_v[T;\fix]&\le Nt_B\P_v(\fix)+st_BN^{1-\kappa_1}+O(N\Lambda/L^2)\\
 &\qquad+rN(t_f-t_B)\P_v(\fix)+rN\,\P_v(\Tc>t_f)\,C_1\Lambda\\
 &=\P_v(\fix)\,N\Lambda\big[1+\delta_1+r(1+C_*\eps-\delta_1)\big]+o(N\Lambda).
\end{align*}
The other starting vertices contribute little to the average $\Tcon$.  The
chain has $K|R|/L_2=o(|R|)$ vertices, each with
$\E_v[T;\fix]\le rNC_1\Lambda$.  By Lemma~\ref{lem:allstates}(b) all vertices of
the bulk together contribute at most $CN\Lambda|R|/L_2$ to
$\sum_v\E_v[T;\fix]$.  And
$\sum_v\P_v(\fix)\ge\sum_{v\in R}\P_v(\fix)\ge(1-\frac1r-o(1))|R|$ by
Proposition~\ref{prop:fast}.  Therefore
\[
 \Tcon(G,r)\le N\Lambda\big[1+r-s\delta_1+rC_*\eps+o(1)\big]
 \le(1+r)N\Lambda\Big[1-\frac{s\delta_1}{2(r+1)}+o(1)\Big],
\]
while $\Tcon(K_N,r)=(1+r)N\Lambda+O(N)$ by \eqref{eq:KNcon}.  This proves
Theorem~\ref{thm:every} with $c(r)=\frac{s\delta_1}{4(r+1)}$.\qed

\begin{remark}
The proof uses that $\Tcon$ weights the starting vertices by their fixation
probabilities.  Nearly all vertices are in the bulk, but together they carry
only a vanishing part of $\sum_v\P_v(\fix)$.  A mutant that starts in the bulk
and is conditioned on fixation first has to reach the root against the
current, so nothing follows for $\Teq$.
\end{remark}

\begin{remark}\label{rem:gain}
The constant $c(r)$ of the proof is tiny, about $3\cdot10^{-10}$ at $r=2$, because
all parameters were taken small.  How much can such a graph really gain?  The following
answer is a heuristic computation and not a proof.  Let $b$, $p$ and $K/\Lambda$ be
free, with $p(1+b)\le1$ and $B^K\le N$, and give the horn a smaller $b$ and a larger $a$ of its
own, so that lineages of mutants still die out there and residents do not last longer there
than on the chain.  To leading order in $\ln N$ the bulk turns
at a time $(1+\delta)\Lambda$ and the last resident dies at a time
$(2+\eta)\Lambda$, where $\delta$ and $\eta$ follow from the rate functions of the
two walks along the chain.  As in the count above, the graph then needs fewer steps than
$K_N$ by the fraction $(s\delta-r\eta)/(r+1)$.  The largest values that we found
are about $0.4$, $1.1$, $1.3$, $1.2$, $0.9$ and $0.5$ per cent at $r=1.1$, $1.5$, $2$, $3$,
$5$ and $10$.  So with layers of equal size the gain seems to be about one per cent at best, even as
$N\to\infty$.

If $r$ is close to $1$, much more can be gained when the layers grow in size as well.  Let the root
have only $N^\alpha$ vertices with $\alpha<1$, and let the sizes of the layers grow by a factor
$g$ from one layer to the next, up to about $N$ vertices, while the degrees grow by the factor
$1/b$.  Then the slow takeover of the root is shorter, and most of the population is conquered while
the mutants spread outwards along the chain.  The same kind of heuristic computation gives a limit of
$\Tcon(G,r)/\Tcon(K_N,r)$ for each admissible choice of $\alpha$, $g$, $b$ and $p$.  There are choices
with a limit of about $0.54$ at $r=1.01$, $0.67$ at $r=1.03$, $0.74$ at $r=1.05$, $0.84$ at $r=1.1$ and
$0.96$ at $r=1.3$; our search was coarse, and we do not claim that these are the smallest ones.
Table~\ref{tab:larger} has simulations of explicit graphs of a similar kind, vertex by vertex, with up
to two million vertices.
\end{remark}

\section{Small examples}\label{sec:small}

\subsection{A graph with 59 vertices}

For positive integers $n_1,\dots,n_c$ let $G(n_1,\dots,n_c)$ be the graph whose
vertices are divided into $c$ layers of these sizes, such that consecutive
layers are completely joined, the last layer is a clique, and there are no other
edges.  So $G_{59}=G(1,4,7,15,32)$; its degrees are $4$, $8$, $19$, $39$ and
$46$.  The numbers of mutants in the layers form a Markov chain, which for
$G_{59}$ has $2\cdot5\cdot8\cdot16\cdot33=42\,240$ states.

\begin{proof}[Proof of Theorem~\ref{thm:small}]
Let $P$ be the transition matrix of this chain, where one step is one step of
the Birth--death process.  The functions $h(x)=\P_x(\fix)$, $t(x)=\E_x[T;\fix]$
and $u(x)=\E_x[T]$ of the state $x$ satisfy $(I-P)h=0$, $(I-P)t=h$ and
$(I-P)u=1$ on the states that are not absorbing.  On the absorbing states $t$
and $u$ are $0$, and $h$ is $1$ for fixation and $0$ for extinction.  Suppose
that functions $h^-,h^+,t^+,u^+$ with the same values on the absorbing states
satisfy
\begin{equation}\label{eq:cert}
 (I-P)h^-\le0,\qquad(I-P)h^+\ge0,\qquad(I-P)t^+\ge h^+,\qquad(I-P)u^+\ge1
\end{equation}
on all the other states.  By the maximum principle $h^-\le h\le h^+$, $t\le t^+$
and $u\le u^+$.  If $h^-$ is positive at every state with one mutant, this gives
upper bounds for $\Tcon$, $\Teq$ and $\Tunc$.

\emph{Four values of $r$.}  We computed $h,t,u$ numerically, changed them slightly in
the directions that \eqref{eq:cert} asks for, and rounded the values to multiples of
$2^{-40}$.  For a rational $r$, \eqref{eq:cert} is then a finite list of
inequalities between integers.  We checked all of them in exact integer
arithmetic for the four values of $r$ in Table~\ref{tab:59}, which has the upper bounds
that follow.  The values for $K_{59}$ are computed in exact rational arithmetic from the
formulas of Section~\ref{sec:complete}.

\emph{All $r$ from $1$ to $1.01$.}  Let $r=1+y/100$ with $0\le y\le1$.  Now we take for
$h^-,h^+,t^+$ and $u^+$ at every state polynomials in $y$ of degree at most two.  At a
state with $k$ mutants we multiply \eqref{eq:cert} by the total fitness $59+(r-1)k$.
The products of the transition probabilities with the total fitness are affine in $r$.
So each inequality now says that a polynomial in $y$ of degree at most three is
non-negative on $[0,1]$.  This is true if the polynomial is a combination of
$y^j(1-y)^{3-j}$, $0\le j\le3$, with non-negative coefficients.  For polynomials with
rational coefficients this is again a finite list of inequalities between integers.
For $K_{59}$ we use cubic polynomials, for $h^-$ and $h^+$ and for lower bounds of $t$ and
$u$, and the one-step inequalities then have degree at most four.  For $\Teq(G_{59},r)$ we
first bound the conditional time from a vertex of each layer by an affine function of $y$.
After multiplication by the positive denominators, the comparison of the two graphs is a
polynomial inequality of degree five for $\Tcon$, four for $\Teq$ and three for $\Tunc$,
and it follows in the same way from the signs of the coefficients.  All these inequalities have been checked in
Lean, together with the rest of the argument, from the definition of the process to the
statement of the theorem; see the section on programs at the end.
\end{proof}

In the same way a function $t^-$ with $(I-P)t^-\le h^-$ and the value $0$ on the
absorbing states is a lower bound for $t$.  So for every state $x$ that is not
absorbing and has $h^-(x)>0$, in particular for every state with one mutant,
\[
 \frac{t^-(x)}{h^+(x)}\le\E_x[T\mid\fix]\le\frac{t^+(x)}{h^-(x)} .
\]
With these bounds we certified for the four values of $r$ in Table~\ref{tab:59} that
the conditional time from a single starting vertex is smaller than on $K_{59}$ for
the vertices in the first three layers and larger for all others.  At $r=1$ it is
about $3011$, $3092$, $3207$, $3369$ and $3432$ from a vertex of the five layers.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccccc@{}}
\toprule
 & \multicolumn{3}{c}{conditional time} & \multicolumn{2}{c}{absorption time}\\
\cmidrule(lr){2-4}\cmidrule(l){5-6}
$r$ & $\Tcon(G_{59},r)\le$ & $\Teq(G_{59},r)\le$ & $K_{59}$ &
 $\Tunc(G_{59},r)\le$ & $K_{59}$\\
\midrule
$1$ & $3258.1197$ & $3358.9857$ & $3364$ & $266.9678$ & $269.4827$\\
$1.001$ & $3257.2266$ & $3357.8273$ & $3363.8350$ & $268.1979$ & $270.9507$\\
$1.005$ & $3252.7007$ & $3352.1937$ & $3359.9009$ & $273.1444$ & $276.7840$\\
$1.01$ & $3244.9307$ & $3342.9380$ & $3347.7824$ & $279.3767$ & $283.9549$\\
\bottomrule
\end{tabular}
\caption{Certified upper bounds for $G_{59}$, rounded up, and the values for
$K_{59}$, rounded down.}\label{tab:59}
\end{table}

In each row the quotients of the two values for $\Tcon$ and of the two values for
$\Tunc$ are smaller than $1/r$.  So by the inequality after \eqref{eq:time} the graph
$G_{59}$ is also faster than $K_{59}$ in these two senses if we measure the real
duration of the process \cite{KT25} and not the number of steps.

As a check that does not use the equations above we simulated the process directly
from its definition, vertex by vertex, with a separate program.  At $r=1$, with
$1.6\cdot10^8$ runs on each graph, this gave $\Tcon=3259.0(11)$ for $G_{59}$ and
$3363.1(11)$ for $K_{59}$, and $\Tunc=266.91(6)$ and $269.51(6)$.  At $r=1.01$, with
$8\cdot10^7$ runs, it gave $\Tcon=3245.2(14)$ and $3349.0(14)$, and $\Tunc=279.25(8)$
and $284.02(9)$.  The numbers in parentheses are standard errors of the last digits.

As $r$ grows, the three advantages disappear at different points.  By the same kind of
certificate $\Tcon$ is still smaller than for $K_{59}$ at $r=1.02$ and $r=1.03$,
and $\Tunc$ at $r=1.02$, $1.03$ and $1.05$.  We also computed the times numerically
for $r=1,1.005,1.01,\dots,1.08$ (Figure~\ref{fig:main}).  At these values $G_{59}$
has the smaller $\Teq$ up to $r=1.010$, the smaller $\Tcon$ up to $r=1.035$ and the
smaller $\Tunc$ up to $r=1.055$, and the larger one from the next value on.

\subsection{Other graphs}

At $r=1$ the following graphs are smaller than $G_{59}$ and beat the complete
graph in at least one of the three senses.  These bounds are certified in the same way.
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item $\Tcon(G(1,4,7,12,27),1)\le2493.7304$, while $\Tcon(K_{51},1)=2500$.
\item $\Tunc(G(1,4,7,14,29),1)\le246.7954$, while
$\Tunc(K_{55},1)\ge247.0732$.
\end{itemize}
These are the smallest numbers of vertices for which we found an example.  We
searched layered graphs, and also graphs made of at most five classes of
vertices in which each class is a clique or an independent set and any two
classes are completely joined or not joined at all.  The class sizes were
optimized locally only, so smaller examples may exist.  By
Proposition~\ref{prop:ten} the smallest $N$ for which $K_N$ does not minimize
$\Tcon$ at $r=1$ lies between $11$ and $51$.

Certificates of the same kind confirm the result of Wu and Peng \cite{WP26} at
$r=1.0001$ and $r=1.005$.  They also show that at $r=1$ the graph of Wu and Peng
has a smaller $\Tcon$, $\Teq$ and $\Tunc$ than $K_{160}$, by at least $776$,
$206$ and $0.39$ steps.  For $\Teq$ a numerical value is already in the figure of
\cite{WP26}.

\subsection{Larger \texorpdfstring{$r$}{r}}\label{sec:larger}

All these examples have $r$ close to $1$.  In our own ones consecutive layers are completely joined.
For $\Tunc$ such graphs can win at somewhat larger $r$: we solved the linear equations for $G(3,9,11,34,63)$
numerically, and $\Tunc$ is smaller than for $K_{120}$ by $4.8$ per cent at $r=1.05$ and by $0.4$ per cent
at $r=1.07$.  At $r=1.1$ we found no graph of this kind that is clearly faster than $K_N$, in $\Tcon$ or
in $\Tunc$.  This search used simulations, went up to about $2500$ vertices and was not exhaustive.

Layers that are joined sparsely do better.  Each graph in Table~\ref{tab:larger} has seven layers
$V_0,\dots,V_6$.  Every vertex of $V_j$ has the given number of neighbours in $V_{j+1}$, all vertices of
$V_{j+1}$ have equally many neighbours in $V_j$, and the last two layers are completely joined.  In the
first four graphs every vertex of $V_0$ also has neighbours in $V_0$, namely $20$, $12$, $28$ and $54$;
there are no other edges inside layers and none between layers that are not consecutive.  Subject to
this the edges are random.  Where the degrees are
large they are drawn in blocks: the two layers are divided into groups of equal size, and two groups are
completely joined or not joined at all.  The sizes of the groups are in the input files of the program.
As in Sections~\ref{sec:unc}--\ref{sec:every} the first layers
have small degrees and the last ones large degrees, and the mutants spread from the first layers to the
last ones.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrllll@{}}
\toprule
 & & & & \multicolumn{2}{c}{ratio to $K_N$}\\
\cmidrule(l){5-6}
$r$ & $N$ & sizes of $V_0,\dots,V_6$ in thousands & neighbours in the next layer & $\Tcon$ & $\Tunc$\\
\midrule
$1.03$ & $100\,000$ & $3.2$, $0.6$, $0.8$, $2.4$, $8$, $48$, $37$ & $3$, $12$, $96$, $600$, $4800$, all & $0.843(3)$ & $0.277(1)$\\
$1.05$ & $50\,000$ & $3.5$, $0.7$, $0.6$, $1.6$, $5$, $22$, $16.6$ & $2$, $6$, $40$, $225$, $1980$, all & $0.949(5)$ & $0.341(1)$\\
$1.05$ & $339\,200$ & $12.8$, $1.6$, $3.2$, $9.6$, $32$, $160$, $120$ & $2$, $32$, $192$, $1280$, $12\,800$, all & $0.909(4)$ & $0.268(1)$\\
$1.1$ & $1\,991\,200$ & $200$, $16$, $40$, $100$, $256$, $819.2$, $560$ & $2$, $120$, $720$, $6400$, $64\,000$, all & $0.977(3)$ & $0.309(4)$\\
$1.5$ & $164\,400$ & $1.2$, $4.8$, $9.6$, $16$, $40$, $80$, $12.8$ & $8$, $6$, $5$, $20$, $400$, all & $1.792(2)$ & $0.532(2)$\\
$2$ & $165\,600$ & $0.8$, $3.2$, $11.2$, $22.4$, $39.2$, $84$, $4.8$ & $8$, $7$, $6$, $7$, $120$, all & $1.996(2)$ & $0.782(3)$\\
\bottomrule
\end{tabular}
\caption{Explicit graphs at larger $r$: times from simulations, divided by the exact times of $K_N$.
In parentheses the standard error of the last digit.  Each row is the mean over four random graphs with the
given numbers, at $r=1.1$ over six.}\label{tab:larger}
\end{table}

We simulated the process on these graphs vertex by vertex.  At $r=1.03$, $1.05$ and $1.1$ they beat
$K_N$ both in $\Tcon$ and in $\Tunc$.  At $r=1.5$ and $r=2$ they were built for $\Tunc$ and
beat $K_N$ only there.  The differences from $1$ are many times larger than the standard errors, but these
are simulations and not proofs.  The absorption time falls so much because fixation is much rarer on
these graphs than on $K_N$.  This outweighs that a lineage which is lost takes longer to die out on
average and, in the last two rows, that fixation takes longer.

A quotient below $1/r$ means that the graph is also faster in real duration, see \eqref{eq:time}.  This
is the case for $\Tunc$ in all rows but the last.  For $\Tcon$ a quotient below $\frac2{1+r}$ is enough.
Indeed, given fixation, the process on $K_N$ spends on average as much time with $i$ mutants as with
$N-i$, so $\Tcon(K_N,r)$ is exactly $\frac{1+r}2N$ times the mean duration given fixation, while on every
graph $\Tcon$ is at least $N$ times this duration.  So the graphs at $r=1.03$ and $r=1.05$ are faster
than $K_N$ in this sense, too.  We did not estimate $\Teq$ for these graphs.

\subsection{The graphs \texorpdfstring{$H_N$}{HN} at \texorpdfstring{$r=1$}{r=1}}

Table~\ref{tab:HN} shows simulation results for the graphs $H_N$ of
Section~\ref{sec:HN} at $r=1$.  At these four sizes the estimated conditional time
falls quickly in comparison with $K_N$, and the estimates of $\Tunc(H_N,1)/N$ are
between $5.3$ and $5.6$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrcrc@{}}
\toprule
 & \multicolumn{2}{c}{$\Tcon(H_N,1)$} & \multicolumn{2}{c}{$\Tunc(H_N,1)$}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
$N$ & divided by $N$ & ratio to $K_N$ & divided by $N$ & ratio to $K_N$\\
\midrule
$127$ & $121.7\,(2)$ & $0.97$ & $5.397\,(4)$ & $1.004$\\
$1023$ & $428\,(1)$ & $0.42$ & $5.522\,(3)$ & $0.74$\\
$65\,535$ & $2079\,(18)$ & $0.032$ & $5.341\,(2)$ & $0.46$\\
$1\,048\,575$ & $4225\,(121)$ & $0.0040$ & $5.315\,(1)$ & $0.37$\\
\bottomrule
\end{tabular}
\caption{The graphs $H_N$ at $r=1$, from simulations of the coalescing lineages.
The absorption time is the mean of the integral of the number of lineages up to the
time at which one is left \cite[(E79)]{Cho26}.  In parentheses the standard error
of the last digits.}\label{tab:HN}
\end{table}

\section{Open problems}\label{sec:open}

\begin{enumerate}[itemsep=3pt,topsep=3pt]
\item Prove Conjecture~\ref{conj:speed}, or the more general inequality
\eqref{eq:general} together with the uniqueness of $K_N$ among graphs.  For which rates
does equality hold in \eqref{eq:general}?
\item What is the smallest possible conditional time at a fixed $r>1$?  For large
$N$ the smallest value of $\Tcon/(N\ln N)$ lies between $\frac2r-o(1)$
(\cite{Cor26a} and Proposition~\ref{prop:lower}) and
$(1-c(r))\frac{r+1}{r-1}+o(1)$.  Does it converge as $N\to\infty$, and to which
limit?  I expect that both bounds can be improved.  For $r$ close to $1$ the heuristic values in
Remark~\ref{rem:gain} are far below the upper bound.
\item Does Theorem~\ref{thm:every} hold for $\Teq$, or even for every starting
vertex?  By Theorem~\ref{thm:near} this is true for $r$ close to $1$.  For general
fixed $r>1$ I do not know the answer.
\item Can an amplifier of selection be faster than the complete graph?  That is, are
there a graph $G$ on $N$ vertices and a number $r>1$ such that both
$\rho_G(r)>\rho_{K_N}(r)$ and $\Tcon(G,r)<\Tcon(K_N,r)$?  This is a question of
Tkadlec et al.~\cite{TPCN19}.  Correia \cite{Cor26a} proved that there is no such
graph with at most five vertices.  We have found no such example.  At $r=1.001$, $1.005$
and $1.01$ the fixation probability of $G_{59}$ is smaller than that of $K_{59}$, by a
numerical computation, and the graphs of Sections~\ref{sec:unc}--\ref{sec:every} have a
fixation probability that tends to $0$ at the fitness for which they are built.  In the
simulations it is also much smaller than that of $K_N$ for the graphs in Table~\ref{tab:larger}.
\item For a given $r\ge1$ and each of the three times, what is the smallest $N$, if
there is one, for which some connected graph on $N$ vertices has a smaller mean than
$K_N$?  For $\Tcon$ at $r=1$ it is between $11$ and $51$.
\item Haslegrave and Puljiz \cite{HP17} conjecture that in their process, in which
each step picks a uniformly random edge, $K_N$ reaches consensus the fastest among all
connected graphs.  Without bias and with different types at all vertices at the
start this would follow from \eqref{eq:general}.  Our comparisons do not settle this
conjecture: under neutral Birth--death updating a type is copied along the edge $uv$ at
the rate $1/d_u$ in one direction and $1/d_v$ in the other, while in the process of
\cite{HP17} without bias these two rates are equal.
\end{enumerate}

\appendix

\section{Two families that satisfy Conjecture~\ref{conj:speed}}\label{sec:families}

\begin{proposition}\label{prop:families}
Let $n\ge3$, and let $G$ be a complete bipartite graph with $n$ vertices (for
example a star) or a graph that arises from $K_n$ by deleting a nonempty
matching.  Then $\Tcon(G,1)>2n(n-1)\,\rho'_G(1)$.
\end{proposition}

We work with the lineages of Section~\ref{sec:dual} at $r=1$.  Let $A_t$ be the
set of occupied vertices at time $t$, so $A_0=V$, and let $\mathcal A$ be the
generator of this Markov chain.  If a function $U$ on the nonempty subsets of
$V$ is $0$ on all singletons and $-\mathcal AU\le1$ on all other sets, then
\begin{equation}\label{eq:testU}
 \E[\Coal]=\E\int_0^{\Coal}1\,dt\ge-\E\int_0^{\Coal}\mathcal AU(A_t)\,dt=U(V).
\end{equation}
Let $S=n\rho'_G(1)$.  Since $\Tcon(G,1)=n\,\E[\Coal]$, we have to show that
$\E[\Coal]>2(n-1)S/n$.  By \eqref{eq:slope}, $S$ is $\frac1M$ times the sum of
$m_{uv}/(d_ud_v)$ over the ordered pairs of neighbours.

\begin{proof}[Proof for complete bipartite graphs]
Let the parts $V_1$ and $V_2$ have $a$ and $b$ vertices, and put $H=a^2+b^2$.
A lineage in $V_1$ jumps to each vertex of $V_2$ at rate $\frac1a$, and a lineage
in $V_2$ jumps to each vertex of $V_1$ at rate $\frac1b$.  Let $t$ be the mean
meeting time of two lineages in different parts.  Two lineages in $V_1$ are in
different parts after the first jump, so their mean meeting time is
$t+\frac a{2b}$, and for two lineages in $V_2$ it is $t+\frac b{2a}$.  The first
jump from two vertices in different parts gives
\[
 1=\frac ta+\frac tb-\frac{b-1}a\cdot\frac b{2a}-\frac{a-1}b\cdot\frac a{2b},
 \qquad\text{so}\qquad t=\frac{H^2-a^3-b^3}{2abn} .
\]
Moreover $M=\frac ab+\frac ba=\frac H{ab}$, hence $S=\frac{2ab}H\,t\le t$.

For a set $A$ with $k\ge2$ elements let $B_k=\frac{k(k-1)}2$, let $P(A)$ be the
sum of $m_{xy}$ over the $B_k$ pairs of elements of $A$, and put
\[
 U(A)=\frac{P(A)}{B_k}+S\Big(1-\frac2k\Big),
\]
and $U=0$ on singletons.  Since $n\ge3$, some pairs have a mean meeting time
larger than $t$, so that
$U(V)>t+S(1-\frac2n)\ge2S(1-\frac1n)=2(n-1)S/n$.  By \eqref{eq:testU} it remains
to show that $-\mathcal AU(A)\le1$ for $k\ge2$.  For $k=2$ we have
$U(A)=m_{xy}$, and $-\mathcal AU(A)=1$.  Let $k\ge3$.  Suppose for a moment that
a lineage that jumps from $i\in A$ to $j\in A$ does not merge with the lineage
at $j$, and that the weight $B_k$ and the second term stay as they are.  Then
every pair would contribute $-\frac1{B_k}$ to the drift, and the drift would be
$-1$.  In fact such a jump leads to $A\setminus i$ with $k-1$ elements.  Since
$\frac1{B_{k-1}}-\frac1{B_k}=\frac1{B_k}\cdot\frac2{k-2}$ and
$\frac2{k-1}-\frac2k=\frac1{B_k}$, the difference is
\[
 \mathcal AU(A)+1=\frac1{B_k}\sum_{\substack{i,j\in A\\ i\sim j}}
 \frac1{d_j}\,(D_{ij}-S),\qquad
 D_{ij}=\frac{2P(A\setminus i)}{k-2}-\sum_{l\in A\setminus\{i,j\}}m_{jl},
\]
where the sum is over ordered pairs.  So we need that the sum is not negative.
This is clear if $A$ lies in one part, because then the sum is empty.  Let $A$
have $x+1$ vertices in $V_1$ and $y+1$ in $V_2$, and put $w=x+y=k-2\ge1$ and
$Q=\frac{ax}{2b}-\frac{by}{2a}$.  Inserting the meeting times we find
\[
 D_{ij}=t+\frac{(x-1)Q}w\quad(i\in V_1,\,j\in V_2),\qquad
 D_{ij}=t+\frac{(1-y)Q}w\quad(i\in V_2,\,j\in V_1).
\]
There are equally many pairs of both kinds, and $\frac1{d_j}$ is $\frac1a$ for
the first and $\frac1b$ for the second.  So the mean of $D_{ij}$ with these
weights is
\[
 \bar D=t+\frac{\big(b(x-1)+a(1-y)\big)Q}{nw}
 =t+\frac{(a^2x-b^2y)(bx-ay+a-b)}{2abnw} .
\]
Put $\Delta=a-b$ and $J=a^2+ab+b^2$, and insert $y=w-x$.  The product in the
numerator is then the quadratic polynomial $(Hx-b^2w)(nx-aw+\Delta)$ in $x$,
whose zeros differ by $|\Delta|(Jw-H)/(Hn)$.  So it is at least
$-\Delta^2(Jw-H)^2/(4Hn)$.  On the other hand
$t-S=\frac{\Delta^2}Ht=\frac{\Delta^2}{2abnH}(H^2-a^3-b^3)$.  Therefore
$\bar D\ge S$ follows from
\[
 (Jw-H)^2\le4nw\,(H^2-a^3-b^3).
\]
This is true: since $ab\le H/2$, we have $0\le Jw-H\le\frac32Hw$, and $w\le n$,
so the left side is at most $\frac94H^2nw$; and
$a^3+b^3\le\max(a,b)\,H\le\frac25H^2$, because the larger of $a$ and $b$ is at
least $2$, so the right side is at least $\frac{12}5H^2nw$.
\end{proof}

\begin{proof}[Proof for $K_n$ minus a matching]
Let $u\ge2$ be the number of vertices that are covered by the matching; we call
them \emph{paired}.  Put $m=n-2$ and $v=n-u\le m$.  Paired vertices have degree
$m$, the others $m+1$.  For a set $A$ with $k$ elements that contains $e$ of the
deleted edges let
\[
 U(A)=(n-1)\Big(1-\frac1k\Big)+\frac e{k(k-1)}\quad(k\ge2),
\]
and $U=0$ on singletons.  We show that $-\mathcal AU\le1$ for $k\ge2$.  Then by
\eqref{eq:testU}, with $k=n$ and $e=\frac u2$,
\begin{equation}\label{eq:matchlower}
 \E[\Coal]\ge\frac{(n-1)^2}n+\frac u{2n(n-1)} .
\end{equation}

Let $z$ be the number of paired vertices in $A$.  Then $2e$ of them have their
partner in $A$ and $z-2e$ have not.  First let $k\ge3$.  If a lineage jumps from
$i\in A$ to $j\in A$, then $k(k-1)U$ changes to $k(k-1)U(A\setminus i)$, that
is, by $-(n-1)+\frac{2e}{k-2}-\frac k{k-2}\eta_i$, where $\eta_i$ is $1$ if the
partner of $i$ is in $A$ and $0$ otherwise.  If it jumps to $j\notin A$, then
$k(k-1)U$ changes by $-\eta_i$, and by a further $+1$ if the partner of $j$ is in
$A$.  Let $Q$ be the sum of $\frac1{d_j}$ over all ordered pairs of neighbours
$i,j\in A$, and let $Q'$ be the part of this sum with $\eta_i=1$.  We need the
following facts.
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item An unpaired $j\in A$ has $k-1$ neighbours in $A$, a paired one $k-1$ or
$k-2$.  So $(n-1)Q=k(k-1)+(z-2e)\frac{k-1}m+2e\big(\frac{k-2}m-1\big)$.
\item A paired vertex is left at the total rate
$\frac v{m+1}+\frac{u-2}m=1-\frac v{m(m+1)}$.
\item A vertex $j\notin A$ whose partner is in $A$ has $k-1$ neighbours in $A$, and
there are $z-2e$ such vertices.
\end{itemize}
Hence
\begin{align*}
 -k(k-1)\,\mathcal AU(A)
 &=(n-1)Q-\frac{2eQ}{k-2}+\frac{2Q'}{k-2}
 +2e\Big(1-\frac v{m(m+1)}\Big)-(z-2e)\frac{k-1}m\\
 &=k(k-1)+2e\,\frac{k-2}m-\frac{2ev}{m(m+1)}-\frac{2(eQ-Q')}{k-2}.
\end{align*}
Let $W=\sum_{j\in A}\frac1{d_j}=\frac km-\frac{k-z}{m(m+1)}$.  Then
$Q=(k-1)W-\frac{2e}m$ and $Q'=2e(W-\frac2m)$, so
$eQ-Q'=e\big((k-3)W-\frac{2e-4}m\big)$, and since $k(k-3)=(k-1)(k-2)-2$,
\[
 \frac{eQ-Q'}{e(k-2)}=\frac{k-1}m-\frac{2e-2}{m(k-2)}
 -\frac{(k-3)(k-z)}{(k-2)m(m+1)}
 \ge\frac{k-2}m-\frac v{m(m+1)}
\]
for $e\ge1$, because $2e\le k$ and $k-z\le v$.  This shows that
$-k(k-1)\mathcal AU(A)\le k(k-1)$.  For $k=2$ and $e=0$ the same count gives
$-\mathcal AU(A)=\frac{n-1}2Q-\frac z{2m}=1$, and for $k=2$, $e=1$ it gives
$-\mathcal AU(A)=1-\frac v{m(m+1)}\le1$.

It remains to compute $S$.  There are four kinds of pairs of vertices, according
to how many of the two are paired and whether they are partners.  Let $p=\frac1m$ and
$q=\frac1{m+1}$, and let $\mathsf a$, $\mathsf b$, $\mathsf c$ and $\mathsf e$ be the
mean meeting times for two partners, for two paired vertices that are not partners,
for a paired and an unpaired vertex, and for two unpaired vertices.  The first jump
from each kind of pair gives
\begin{align*}
 2\big[(u-2)p\,(\mathsf a-\mathsf b)+vq\,(\mathsf a-\mathsf c)\big]&=1,\\
 2\big[p\,\mathsf b+p\,(\mathsf b-\mathsf a)+vq\,(\mathsf b-\mathsf c)\big]&=1,\\
 q\,\mathsf c+(v-1)q\,(\mathsf c-\mathsf e)+p\,\mathsf c+p\,(\mathsf c-\mathsf a)
 +(u-2)p\,(\mathsf c-\mathsf b)&=1,\\
 2\big[q\,\mathsf e+up\,(\mathsf e-\mathsf c)\big]&=1,
\end{align*}
and by \eqref{eq:slope}
\[
 S=\frac{u(u-2)p^2\,\mathsf b+2uv\,pq\,\mathsf c+v(v-1)q^2\,\mathsf e}{up+vq} .
\]
If $u=2$ there is no pair of the second kind, for $v=0$ there are none of the third
and of the fourth, and for $v=1$ none of the fourth; then the corresponding equation
is omitted, and the time that it would determine occurs with the factor $0$ only.
Solving these linear equations we get
\[
 S=\frac{n-1}2+\frac{uv^2}{2D},\qquad
 D=m^2(m^3+5m^2+7m+2)+2h(m^3+2m^2+3m+1)+h^2(2m+1),
\]
with $h=u-2$.  If $v=0$, then the second term of $S$ is $0$; if $v>0$, then
$D>2m^2(m+1)^2\ge2v^2(n-1)^2$.  In both cases
$\frac{2(n-1)S}n=\frac{(n-1)^2}n+\frac{(n-1)uv^2}{nD}
<\frac{(n-1)^2}n+\frac u{2n(n-1)}$, and \eqref{eq:matchlower} finishes the
proof.
\end{proof}

\section*{Programs and formal proofs}

The public repository
\begin{center}
\url{https://github.com/ZackaryLoevseth/fastest-fixation} \quad(tag \texttt{v1})
\end{center}
contains the programs for
Section~\ref{sec:exhaustive}, Remarks~\ref{rem:db}, \ref{rem:doubling} and~\ref{rem:gain} and
Section~\ref{sec:small} with their recorded output.  The programs for Proposition~\ref{prop:ten} and
Table~\ref{tab:59} verify their bounds in exact integer arithmetic, and the four
exceptions in Remark~\ref{rem:db} are checked in rational arithmetic.  The other
programs are simulations, searches and floating-point computations, and no proof
depends on them.  One of them tests the statements of Section~\ref{sec:prelim} on small
random graphs and evaluates the inequalities in the proofs of
Sections~\ref{sec:neutral}--\ref{sec:every} numerically, with the constants as printed,
for a range of parameters.

The repository also contains, in its folder \texttt{lean}, formal proofs in Lean~4, with the library Mathlib
\cite{Mat20}, of six results.  The first is Theorem~\ref{thm:unc}, together with
Proposition~\ref{prop:root} and Remark~\ref{rem:allr}; the formal proof uses the same
function and the same graphs as Section~\ref{sec:unc} and differs from it only in a few
intermediate steps.  The second is Theorem~\ref{thm:near}, by the second proof mentioned in
Remark~\ref{rem:rate}.  The third is Theorem~\ref{thm:small}; there Lean also
checks the tables of integers on which the proof rests.  The fourth is
Theorem~\ref{thm:regular}, by the second proof mentioned in Section~\ref{sec:regular}.  Both
second proofs are written out in that folder.  The fifth is
Proposition~\ref{prop:speed}.  The
sixth is Theorem~\ref{thm:HN}, for $N\ge12$ with the constants $4800$ for a uniformly random
starting vertex and $9600$ for every single one.  From these bounds and
continuity in $r$ it is also derived that for every $N\ge2^{35}$ the graph
$H_N$ has a smaller $\Tcon$ than $K_N$ for all $r$ in an interval $[1,r_0)$, where
$r_0>1$ depends on $N$.  All six proofs start from the definition of the process and use
only the three standard axioms of Lean.

\section*{Use of AI tools}
I did this work with an AI workflow that I designed and run.  In it, Anthropic's
Claude found the graphs of
Theorems~\ref{thm:neutral}--\ref{thm:small} and wrote the proofs, including the
formal ones, the programs and the text; OpenAI's GPT found the proofs of
Appendix~\ref{sec:families} and the short proof of Proposition~\ref{prop:lower}.
Each proof in the text was checked by the model that did not write it, and the proofs of
all theorems and propositions also by Google's Gemini;
the formal proofs were checked by Lean, and the numerical statements were tested by the
computations described above.  For two rows of Table~\ref{tab:larger} GPT repeated the
simulation with its own program.


\begin{thebibliography}{99}

\bibitem{AM24}
B. Allen and A. McAvoy, The coalescent in finite populations with arbitrary, fixed
structure, \emph{Theor. Popul. Biol.} \textbf{158} (2024), 150--169.

\bibitem{ASSSKHG21}
B. Allen, C. Sample, P. Steinhagen, J. Shapiro, M. King, T. Hedspeth and
M. Goncalves, Fixation probabilities in graph-structured populations under weak
selection, \emph{PLoS Comput. Biol.} \textbf{17} (2021), no.~2, e1008695.

\bibitem{BSRCTN25}
D. A. Brewster, J. Svoboda, D. Roscow, K. Chatterjee, J. Tkadlec and
M. A. Nowak, Maintaining diversity in structured populations, \emph{PNAS Nexus}
\textbf{4} (2025), no.~8, pgaf252.

\bibitem{Cho26}
A. Chowdhury, The resource cost of cooperative invasion,
\href{https://arxiv.org/abs/2610.26235}{arXiv:2610.26235} (2026).

\bibitem{CEOR13}
C. Cooper, R. Els\"asser, H. Ono and T. Radzik, Coalescing random walks and
voting on connected graphs, \emph{SIAM J. Discrete Math.} \textbf{27} (2013),
1748--1758.

\bibitem{Cor26a}
T. Correia, Temperature amplification, worst starting sites, and conditional
fixation time in the Moran birth--death process, preprint (2026),
\href{https://doi.org/10.5281/zenodo.25288343}{doi:10.5281/zenodo.25288343}.

\bibitem{Cor26b}
T. Correia, Sharp asymptotics of minimum fixation probability and optimal
amplification speed in evolutionary graph theory, preprint (2026),
\href{https://doi.org/10.5281/zenodo.25260294}{doi:10.5281/zenodo.25260294}.

\bibitem{Cor26c}
T. Correia, Selection and absorption in the death--birth Moran process, preprint
(2026),
\href{https://doi.org/10.5281/zenodo.25261092}{doi:10.5281/zenodo.25261092}.

\bibitem{Cox89}
J. T. Cox, Coalescing random walks and voter model consensus times on the torus
in $\Z^d$, \emph{Ann. Probab.} \textbf{17} (1989), 1333--1366.

\bibitem{DGMRSS14}
J. D\'iaz, L. A. Goldberg, G. B. Mertzios, D. Richerby, M. Serna and
P. G. Spirakis, Approximating fixation probabilities in the generalized Moran
process, \emph{Algorithmica} \textbf{69} (2014), 78--91.

\bibitem{DGRS16}
J. D\'iaz, L. A. Goldberg, D. Richerby and M. Serna, Absorption time of the Moran
process, \emph{Random Structures Algorithms} \textbf{49} (2016), 137--159.

\bibitem{DW83}
P. Donnelly and D. Welsh, Finite particle systems and infection models,
\emph{Math. Proc. Cambridge Philos. Soc.} \textbf{94} (1983), 167--182.

\bibitem{GLW24}
S. Gao, Y. Liu and B. Wu, The speed of neutral evolution on graphs,
\emph{J. R. Soc. Interface} \textbf{21} (2024), no.~214, 20230594.

\bibitem{Gia16}
G. Giakkoupis, Amplifiers and suppressors of selection for the Moran process on
undirected graphs,
\href{https://arxiv.org/abs/1611.01585}{arXiv:1611.01585} (2016).

\bibitem{GLR20}
L. A. Goldberg, J. Lapinskas and D. Richerby, Phase transitions of the Moran
process and algorithmic consequences, \emph{Random Structures Algorithms}
\textbf{56} (2020), 597--647.

\bibitem{HP17}
J. Haslegrave and M. Puljiz, Reaching consensus on a connected graph,
\emph{J. Appl. Probab.} \textbf{54} (2017), 181--198.

\bibitem{Hin13}
L. Hindersin, \emph{Fixation times in graph-structured populations}
(Fixierungszeiten in Populationen mit Graphenstruktur), Master's thesis,
Universit\"at zu L\"ubeck, 2013,
\href{https://pure.mpg.de/rest/items/item_1859290/component/file_1859398/content}{pure.mpg.de, item 1859290}.

\bibitem{HT14}
L. Hindersin and A. Traulsen, Counterintuitive properties of the fixation time in
network-structured populations, \emph{J. R. Soc. Interface} \textbf{11} (2014),
20140606.

\bibitem{Hoe63}
W. Hoeffding, Probability inequalities for sums of bounded random variables,
\emph{J. Amer. Statist. Assoc.} \textbf{58} (1963), 13--30.

\bibitem{HL75}
R. A. Holley and T. M. Liggett, Ergodic theorems for weakly interacting infinite
systems and the voter model, \emph{Ann. Probab.} \textbf{3} (1975), 643--663.

\bibitem{KMS23}
V. Kanade, F. Mallmann-Trenn and T. Sauerwald, On coalescence time in graphs:
when is coalescing as fast as meeting?, \emph{ACM Trans. Algorithms} \textbf{19}
(2023), no.~2, 1--46.

\bibitem{KT25}
L. Kopfov\'a and J. Tkadlec, Colonization times in Moran process on graphs,
\emph{PLoS Comput. Biol.} \textbf{21} (2025), no.~5, e1012868.

\bibitem{LP17}
D. A. Levin and Y. Peres, \emph{Markov chains and mixing times}, second edition,
American Mathematical Society, Providence, RI, 2017.

\bibitem{LHN05}
E. Lieberman, C. Hauert and M. A. Nowak, Evolutionary dynamics on graphs,
\emph{Nature} \textbf{433} (2005), 312--316.

\bibitem{Mat20}
The mathlib Community, The Lean mathematical library, in \emph{Proceedings of the
9th ACM SIGPLAN International Conference on Certified Programs and Proofs} (2020),
367--381.

\bibitem{MP14}
B. D. McKay and A. Piperno, Practical graph isomorphism, II, \emph{J. Symbolic
Comput.} \textbf{60} (2014), 94--112.

\bibitem{MHT19}
M. M\"oller, L. Hindersin and A. Traulsen, Exploring and mapping the universe of
evolutionary graphs identifies structural properties affecting fixation
probability and time, \emph{Commun. Biol.} \textbf{2} (2019), 137.

\bibitem{Oli12}
R. I. Oliveira, On the coalescence time of reversible random walks, \emph{Trans.
Amer. Math. Soc.} \textbf{364} (2012), 2109--2128.

\bibitem{Sch26}
S. Schubr, Diversity times of the double star and the barbell under birth-death
and death-birth updating, preprint, edition 4 (2026),
\href{https://doi.org/10.5281/zenodo.25818693}{doi:10.5281/zenodo.25818693}.

\bibitem{Sen26}
S. Senge, Neutral drift: networks that lose their diversity faster than the
well-mixed population, preprint (2026),
\href{https://hexagonmath.org/abs/2612.08785}{Hexagon 2612.08785}.

\bibitem{TPCN19}
J. Tkadlec, A. Pavlogiannis, K. Chatterjee and M. A. Nowak, Population structure
determines the tradeoff between fixation probability and fixation time,
\emph{Commun. Biol.} \textbf{2} (2019), 138.

\bibitem{TPCN21}
J. Tkadlec, A. Pavlogiannis, K. Chatterjee and M. A. Nowak, Fast and strong
amplifiers of natural selection, \emph{Nat. Commun.} \textbf{12} (2021), 4009.

\bibitem{WP26}
P. Wu and Q. Peng, An undirected population graph fixes advantageous mutants
faster than the complete graph, preprint (2026),
\href{https://doi.org/10.5281/zenodo.24710320}{doi:10.5281/zenodo.24710320}.

\end{thebibliography}
\end{document}